\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[american]{babel}
\usepackage{amsthm,mathtools,amssymb,dsfont}
\usepackage{mathalpha,mathrsfs}
\usepackage[margin=25mm,footskip=24pt]{geometry}
\usepackage{needspace,enumitem}
\usepackage{microtype}
\usepackage[unicode,hidelinks,hypertexnames=false]{hyperref}
\usepackage{bookmark}
\hypersetup{bookmarksdepth=2,
 pdftitle={Galois Averages of Special Subvarieties over Varying Fields},
 pdfsubject={Equidistribution, quantitative bounds and weak limits},
 pdfauthor={Anonymous}}
\theoremstyle{plain}
\newtheorem{lem}{Lemma}[section]
\newtheorem{cor}[lem]{Corollary}
\newtheorem{thm}[lem]{Theorem}
\newtheorem{prop}[lem]{Proposition}
\newlist{parts}{enumerate}{1}
\setlist[parts]{label=\textup{(\roman*)},ref=\roman*,leftmargin=2.8em,
 labelsep=.65em,align=right,topsep=4pt,itemsep=3pt,parsep=0pt}
\newcommand{\pfpart}[1]{\par\needspace{4\baselineskip}\smallskip\noindent\textup{(#1)}\enspace\ignorespaces}
\allowdisplaybreaks[1]
\makeatletter
\def\ps@articleheads{%
  \def\@oddhead{\small\scshape Galois averages of special subvarieties\hfil\normalfont\small\thepage}%
  \def\@evenhead{\normalfont\small\thepage\hfil\scshape Galois averages over varying fields}%
  \let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother
\newcommand{\A}{\mathbb A}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Qb}{\overline{\Q}}
\newcommand{\Zhat}{\widehat{\Z}}
\newcommand{\lieg}{\mathfrak g}
\newcommand{\W}{\mathcal W}
\newcommand{\cL}{\mathcal L}
\newcommand{\cB}{\mathcal B}
\newcommand{\cP}{\mathcal P}
\newcommand{\cA}{\mathcal A}
\newcommand{\cO}{\mathcal O}
\newcommand{\der}{\mathrm{der}}
\newcommand{\scv}{\mathrm{sc}}
\newcommand{\ad}{\mathrm{ad}}
\newcommand{\eps}{\epsilon}
\newcommand{\one}{\mathds{1}}
\newcommand{\bp}{\boldsymbol p}
\newcommand{\LD}{\Lambda_\Delta}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\step}[1]{\par\needspace{4\baselineskip}\medskip\noindent\emph{#1.}\enspace\ignorespaces}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\nrd}{nrd}

\DeclareMathOperator{\im}{im}

\makeatletter
\newcommand{\headingroom}[1]{\par\if@nobreak\else\needspace{#1\baselineskip}\fi}
\makeatother
\AddToHook{cmd/part/before}{\headingroom{12}}
\AddToHook{cmd/section/before}{\headingroom{5}}
\AddToHook{cmd/subsection/before}{\headingroom{4}}
\AddToHook{env/thm/before}{\headingroom{6}}
\AddToHook{env/lem/before}{\headingroom{5}}
\AddToHook{env/prop/before}{\headingroom{5}}
\AddToHook{env/cor/before}{\headingroom{5}}
\newcommand{\bbS}{\mathbb S}
\newcommand{\MT}{\operatorname{MT}}
\newcommand{\Sh}{\operatorname{Sh}}
\newcommand{\PP}{\mathbf P}
\newcommand{\KK}{\mathbf K}
\newcommand{\XX}{\mathcal X}

\makeatletter
\renewcommand{\author@andify}{%
  \nxandlist{\unskip,\space}{\unskip,\space}{\unskip,\space}}
\makeatother
\newcommand{\Qcm}{\Q^{\mathrm{cm}}}
\newcommand{\Uc}{\mathcal U}
\newcommand{\Ga}[1]{\Gamma_{#1}}
\newcommand{\mbar}{\overline m}
\newcommand{\nS}{n_S}
\newcommand{\pJ}{\mathfrak p}
\newcommand{\eff}{\mathcal E}
\title[The Equidistribution Conjecture for Special Subvarieties of Shimura Varieties]{The Equidistribution Conjecture for Special Subvarieties of Shimura Varieties}
\author{Ruida Di}
\address{\textnormal{Ruida Di}, Morningside Center of Mathematics and Chinese Academy of Sciences, 55 Zhongguancun E Rd, Beijing 100190, China}
\email{drdmath@amss.ac.cn}
\author{Jie Yang}
\address{\textnormal{Jie Yang}, Qiuzhen College, Tsinghua University, Beijing 100084, China}
\email{yangjie23@mails.tsinghua.edu.cn}
\date{December 15, 2026, version 5}

\begin{document}
\clubpenalty=9000
\widowpenalty=9000
\displaywidowpenalty=9000
\begin{abstract}
We prove Ullmo’s equidistribution conjecture for special subvarieties of arbitrary dimension in general pure Shimura varieties.

We show that the Galois averages of the canonical probability measures associated with a sequence of special subvarieties equidistribute in the ambient connected Shimura variety if and only if the sequence is strict. We also establish the compactness of the space of Galois averages, characterize all possible weak limits, and prove the eventual containment of supports under weak convergence.

Our results admit both quantitative and arithmetic refinements. We obtain a uniform discrepancy bound in terms of a height defined by integral Hodge tensors, with an exponent depending only on the complex dimension of the ambient variety. We also allow the fields of averaging to vary in families satisfying a uniform power condition, including certain infinite extensions containing all CM fields.

The proof rests on a quantitative equidistribution theorem for toral packets, established by combining a geometric construction of intermediate algebraic groups with expansion in finite groups, entropy methods and spectral estimates.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{intro}
A special point gives a finite Galois orbit. A positive-dimensional
special subvariety gives a finite collection of conjugate subvarieties,
each carrying a canonical probability. How small can the Galois group
be while the average of these probabilities still detects the ambient
invariant volume?

For instance, on the modular curve the compositum of all CM fields
leaves precisely a coset of squares in the class group of an imaginary
quadratic order (Section~\ref{examples}). The proof below uses a
uniform power map inside the remaining orbit. Its construction also
works over much larger fields because certain nonabelian extensions
leave the abelian reciprocity image unchanged. We then pass from
points to subvarieties without changing the constant in the ambient estimate.

Zhang formulated the equidistribution conjecture for CM points
in \cite[Conjecture~2.2]{Zhang}. For special subvarieties of arbitrary
dimension, Ullmo \cite[Conjecture~3.14, p.~26]{Ullmo} conjectured
compactness of the set of Galois averages and eventual containment
of supports under weak convergence. Theorem~\ref{limits} proves
Ullmo's conjecture for connected components of pure Shimura varieties
and extends it to varying fields. Theorem~\ref{main} characterizes
convergence to the ambient invariant probability and gives a
quantitative estimate.

For individual subvarieties, Ullmo and Yafaev
\cite[Theorem~3.8]{UY} fix a torus $T$ with compact real points.
In their setting every sequence of $T$-special subvarieties has a
subsequence whose measures converge to the measure of a $T$-special
subvariety containing all sufficiently late terms of that subsequence.
Here we average over Galois conjugates and allow the connected centers
to vary. We impose no bound on the degree of the union of conjugates.

\raggedbottom
\subsection{Main results}\label{results}
Let $(\PP,\XX)$ be a pure Shimura datum in the sense of Deligne,
$\KK\subset\PP(\A_f)$ a compact open subgroup and $E$ the reflex
field. Fix an embedding $\Qb\hookrightarrow\C$. Let $S$ be a geometric
connected component of the canonical model of $\Sh_\KK(\PP,\XX)$,
and let $k\subset\Qb$ be any fixed number field containing $E$ over
which $S$ is defined. Write $m_S$ for the invariant probability on
$S(\C)$ obtained from its Hermitian symmetric domain. A sequence
$(z_i)$ of special points in $S$ is \emph{strict} if for every
fixed proper special subvariety $Z\subsetneq S$ there are only
finitely many $i$ with $z_i\in Z$. Set
\[
  \mathcal O_k(z)=\Gal(\Qb/k)\cdot z,\qquad
  \mu_{z,k}=\frac{1}{|\mathcal O_k(z)|}
      \sum_{y\in\mathcal O_k(z)}\delta_y .
\]

For both the ambient datum and the subdata defining special
subvarieties we use Deligne's condition on \emph{rational} simple
factors. More precisely, we use the three conditions of Deligne
\cite[nos.~2.1.1.1--2.1.1.3]{Deligne79}, including the third one
on the projections of $h$ to $\PP^{\ad}$. A rational simple factor
can have compact real factors. We allow non-neat levels throughout. We always take
special subvarieties to be geometrically irreducible and closed. More
precisely we take the image of a connected component for a Shimura
subdatum followed by finite adelic translation and passage to level
$\KK$. This agrees with the definition by irreducible components of
Hecke images, by the description in Orr
\cite[proof of Corollary~5.3]{OrrGalois} and
Lemma~\ref{finitepresentation} below. In particular $S$ itself is allowed.
Put $\nS=\dim_\C S$. Weak convergence means convergence against
all bounded continuous functions.

Write $\Qcm\subset\Qb$ for the compositum of all CM fields.
Let $\Uc$ be the compositum, inside $\Qb$, of all finite Galois
extensions of $\Qcm$ whose Galois groups have no abelian composition
factor. Include $\Qcm$ itself. In particular $\Uc$ contains the
splitting field of $X^r-X-1$ for every $r\ge5$,
as we verify in Section~\ref{largeexample}.

Fix an integer $b_0\ge1$. For $B\subseteq\Qb$ write
$\Ga{B}=\Gal(\Qb/B)$. We consider fields $k\subseteq K\subseteq\Qb$
satisfying
\begin{equation}\tag{A}\label{allowed}
  \gamma^{b_0}\in\Ga{K}\qquad\text{for every }\gamma\in\Ga{k\Uc}.
\end{equation}
The field $K$ can be infinite and need not be normal over $k$.
All intermediate fields of $k\Uc/k$ satisfy \eqref{allowed} with
$b_0=1$. If $[K\Uc:k\Uc]\le d$, the action on at most $d$ embeddings
over $k\Uc$ shows that $b_0=d!$ works. This includes all families
with $[K\Qcm:k\Qcm]\le d$. More generally a common power condition
on $\Ga{k\Qcm}$ implies \eqref{allowed}, since $\Ga{k\Uc}$ is smaller.
For a special subvariety $Y$ let $m_Y$ denote its canonical
probability, viewed on $S(\C)$. Define
\begin{equation}\label{avgdef}
  \cO_K(Y)=\Ga{K}Y,\qquad
  \mbar_{Y,K}=\frac{1}{|\cO_K(Y)|}\sum_{Z\in\cO_K(Y)}m_Z .
\end{equation}
Every conjugate here is special by Orr
\cite[Corollary~5.3]{OrrGalois}, since $K$ contains the reflex field.
For $Y=\{z\}$ this is $\mu_{z,K}$. The action in \eqref{avgdef} is
on algebraic subvarieties. The measures are formed on their complex
points using the fixed embedding.

A sequence $Y_i$ is \emph{strict} if each proper special subvariety
of $S$ contains only finitely many $Y_i$. For $\nS>0$ the point
height $\Delta_k(z)$ of Section~\ref{Hodge} is the least norm of
an extra integral Hodge tensor, minimized over presentations of all
$k$-conjugates of $z$. Still assuming $\nS>0$, put, for $t>e$,
\begin{equation}\label{cycleht}
 \Delta_k(Y)=\sup_{z\in Y\ {\rm special}}\Delta_k(z),\qquad
 \Lambda_Y=\log\log(2+\Delta_k(Y)),\qquad
 \eff(t)=\left(\frac{\log t}{t}\right)^{1/(2\nS)}
.
\end{equation}
For $Y=S$ we have $\Delta_k(S)=\Lambda_S=+\infty$ and set
$\eff(+\infty)=0$. For proper $Y$ the supremum is a generic
value by Proposition~\ref{genericheight}.

\begin{thm}[{\hyperref[proofcycles]{Galois averages}}]\label{main}
Fix the ambient datum, connected component, level, $k$ and $b_0$.
For $\nS>0$ also fix the presentation $(\XX^+,h_0,a)$, faithful
representation, lattices and auxiliary level $N$ of
Section~\ref{packetintro}. In particular the finite adelic coordinate
$a$ used to define the height is fixed independently of $Y$ and $K$.
Let all the fields below satisfy \eqref{allowed} with this same $b_0$.
\begin{parts}
\item For any sequence of pairs $(Y_i,K_i)$,
\[
      \mbar_{Y_i,K_i}\ \Longrightarrow\ m_S
      \quad\Longleftrightarrow\quad (Y_i)\text{ is strict}.
\]
If $\nS>0$, both are equivalent to $\Delta_k(Y_i)\to\infty$.
\item If $\nS>0$ and $f\in C_c^\infty(S(\C))$, then, uniformly in
$Y$ and $K$, for $\Delta_k(Y)$ sufficiently large,
\begin{equation}\label{cyclebound}
    |\mbar_{Y,K}(f)-m_S(f)|\ll_f\eff(\Lambda_Y).
\end{equation}
Smoothness at finite quotient singularities is understood in
uniformizing charts.
\end{parts}
\end{thm}

\begin{thm}[{\hyperref[closure]{All limits and their supports}}]\label{limits}
Let $\mathscr F$ be any nonempty family of fields satisfying
\eqref{allowed} with a common $b_0$. In the weak topology on
probabilities on $S(\C)$ one has
\begin{equation}\label{alllimits}
 \overline{\{\mu_{z,K}:z\ {\rm special},\ K\in\mathscr F\}}
 =\{\mbar_{Y,K}:Y\ {\rm special},\ K\in\mathscr F\}.
\end{equation}
The set on the right is compact. If $\lambda_i$ in this set converge
to $\lambda$, then $\operatorname{supp}\lambda_i\subseteq
\operatorname{supp}\lambda$ for all sufficiently large $i$.
For a single fixed field, distinct measures in the set are mutually
singular.
\end{thm}

\needspace{10\baselineskip}
\pdfbookmark[2]{Ullmo's equidistribution conjecture}{ullmo-conjecture}
\step{Ullmo's equidistribution conjecture}
Let $k$ be as above, so that $E\subseteq k$ and $S$ is defined
over $k$. In the notation of Ullmo
\cite[\S3.1, p.~17, preceding Conjecture~3.8]{Ullmo}, $\mu_Y$ is
the canonical probability $m_Y$ on $Y$ and $\Delta_Y$ is the
average $\mbar_{Y,k}$ in \eqref{avgdef}. Take $\mathscr F=\{k\}$
and $b_0=1$. Condition \eqref{allowed} holds because
$\Ga{k\Uc}\subseteq\Ga{k}$. Thus the right side of
\eqref{alllimits} is precisely Ullmo's set
\[
 \mathcal Q(S)=\{\mbar_{Y,k}:Y\subseteq S\text{ special}\}.
\]
Theorem~\ref{limits} gives its compactness. If
$\mbar_{Y_i,k}\Longrightarrow\lambda$, then for all sufficiently
large $i$ we have
\[
 Y_i(\C)\ \subseteq\
 \operatorname{supp}\mbar_{Y_i,k}
 =\bigcup_{Z\in\cO_k(Y_i)} Z(\C)
 \ \subseteq\ \operatorname{supp}\lambda .
\]
Indeed, each $m_Z$ has full support on $Z(\C)$ by
Lemma~\ref{finitepresentation}, and each weight in the finite
average is positive. In particular, when
$\lambda=m_Y$, we obtain $Y_i\subseteq Y$ for all sufficiently
large $i$. This proves both assertions of
\cite[Conjecture~3.14, p.~26]{Ullmo}.

More generally, Theorem~\ref{limits} gives compactness and eventual
containment for the entire union of the sets of averages as $K$
ranges over any family satisfying \eqref{allowed} with a common
$b_0$. Such a family can include all intermediate fields of
$k\Uc/k$. Every measure in this union is a weak limit of Galois
orbit measures of CM points by \eqref{alllimits}.

To see the connection with strictness, take $K_i\in\mathscr F$
and a strict sequence $(Y_i)$. By compactness, each subsequence of
$(\mbar_{Y_i,K_i})$ has a further subsequence converging to some
$\mbar_{Y,K}$ in the same family.
If $Y$ were proper, the support of the limit would be a finite union
of proper special subvarieties. Eventual containment and irreducibility
would then force one of them to contain infinitely many $Y_i$,
contrary to strictness. Hence the only possible limit is $m_S$,
and compactness gives convergence. Theorem~\ref{main} also proves
the converse and, in positive dimension, bounds the discrepancy
in \eqref{cyclebound} uniformly in the subvariety and the field.

\subsection{The analytic input}\label{scope}
The prime selection in the proof of the packet estimate requires
a uniform statement as the splitting field varies. Let $F/\Q$ be
Galois of degree $n$ and put $Y\ge\log|d_F|$. We use the bound
\eqref{SP} of Lemma~\ref{split}, which gives at least $P/(12n\log P)$
completely split primes in $(P,2P)$ when $P^{1/8}\ge8192(n+Y)$.
For bounded $n$ this includes all $P\ge Y^{128}$ once $Y$ is large
enough. The dependence on the field in this assertion matters
because the comparison groups, and hence the fields, are selected
after the height is given.

The only zero-free region we need is the half-plane $\Re s>7/8$
for the Dedekind zeta function of each number field, with the pole
at $s=1$ allowed. Boyang Hu \cite[Theorem~1.2]{Hu} gives this region for
the trivial unitary Hecke character. Baiying Liu \cite[Theorem~17.1]{Liu}
also gives it, with the stronger boundary $B_\flat<7/8$, for the
trivial finite-order character. Either theorem suffices for
Lemma~\ref{critical}. In Appendix~\ref{splitprimes} we derive
\eqref{SP} using only the common bound $\Re\rho\le 7/8$ on
nontrivial zeros and keep the dependence on $n$ and $d_F$ explicit.

The deduction of the cycle bound from the point bound
in Section~\ref{cycles} takes a limit on one fixed subvariety at a
time. It needs no uniformity in the analytic estimates for its
subdata. Likewise the classification in Section~\ref{closure}
uses only qualitative equidistribution on the subdata.
For papers listed with a preprint identifier, all theorem and page
references in this article follow the indicated version.

\subsection{A quantitative estimate for toral packets}\label{packetintro}
The main estimate takes place on the simply connected cover of
the derived group. Its parameter measures the size of the shortest
integral tensor fixed by a torus and moved by the ambient group.
All statements involving the packet parameters, including the orbit
bound in Section~\ref{proofs}, are made for $\dim S>0$.
The zero-dimensional case of Theorem~\ref{main} is treated separately.
Write
\[
 G=(\PP^\der)^\scv,\qquad \iota:G\longrightarrow\PP,\qquad
 \lieg=\Lie G=\Lie\PP^\ad,\qquad d_G=\dim G .
\]

Fix $h_0$ in a component $\XX^+$ of
$\XX$ and $a\in\PP(\A_f)$ with
$S(\C)=\{[h,a]_\KK:h\in\XX^+\}$. The adjoint action of $h_0(i)$
is a Cartan involution $\theta_0$ of $\lieg_\R$.
Use the Killing form $B$ and the positive inner product
\[
                  (X,Y)_0=-B(X,\theta_0 Y).
\]
For $b_\infty\in G(\R)$ let $h=\iota(b_\infty)h_0$ (the action
on homomorphisms is conjugation) and write $\theta_b$ for
$\Ad(b_\infty)\theta_0\Ad(b_\infty)^{-1}$.

Choose a faithful rational representation $V$ of $G$ of dimension
$d_V$ and an integral lattice $V_\Z$ in it. Use this embedding in
$\SL(V)$ for matrices. Take
$\lieg_\Z=\lieg\cap\operatorname{End}(V_\Z)$ and
\[
 K(N)=\{u\in G(\A_f):u V_{\Zhat}=V_{\Zhat},\
               u\equiv1\bmod N\},\qquad
 \Gamma(N)=G(\Q)\cap K(N),
\]
where the intersection uses the finite coordinates. Enlarge $N$
so $\iota(K(N))\subset a\KK a^{-1}$. For algebraic groups $J$ write $[J]=J(\Q)\backslash J(\A)$ and use
normalized invariant probabilities when the volume is finite.
Let $m_G$ denote this probability for $G$.

Put
\[
 \W_\Z=\bigoplus_{j=1}^{d_G}\bigwedge^j\lieg_\Z,\qquad
 \W=\W_\Z\otimes\Q.
\]
Let $\rho$ denote this representation or a summand, equipped with
the induced norms from $(\, ,\, )_0$. In the packet theorem we require
$h$ to be special and use precisely the torus
\[
 T=T_h=\big(\pi^{-1}\im(\MT(h)\to\PP^\ad)\big)^\circ,\qquad
       \pi:G\longrightarrow\PP^\ad .
\]
These tori belong to finitely many geometric conjugacy classes, contain
a lift of the Cartan element and project nontrivially to every rational
simple adjoint factor, by Lemmas~\ref{adtorus} and~\ref{recip}.
Define
\begin{equation}\label{delta}
 \Delta(T,b_\infty)=\min\{\|\rho(b_\infty^{-1})v\|:
              v\in\W_\Z\cap\W^T,\ v\notin\W^G\}.
\end{equation}

For a fixed $m\ge1$ and a coset $D$ of $[T]^m$ in $[T]$,
write $\nu_T$ for the image of translated Haar probability on $D$
under $t\mapsto[t b_\infty]$. Lemma~\ref{packetwell} justifies these
definitions.

\begin{thm}[{\hyperref[prooftorus]{Packet estimate}}]\label{torus}
For every smooth compactly supported $f$ on
$[G]/K(N)$, writing $\LD=\log\log(2+\Delta)$, for large $\Delta$ we have
\begin{equation}\label{discrep}
  |\nu_T(f)-m_G(f)|\ll_f
       \left(\frac{\log\LD}{\LD}\right)^{1/(2\nS)} .
\end{equation}
Here $h$ is a special presentation and $T=T_h$ as above.
The estimate is uniform in the choice of the coset and the presentation
with the datum, $h_0$, representations, lattices, $N$ and $m$ fixed.
Lemma~\ref{tangent} uses the minimality of the Mumford--Tate group
in addition to the finite list of torus types.
\end{thm}

\begin{lem}[Existence of the two packet parameters]\label{packetwell}\leavevmode
\begin{parts}
\item The group $[T]$ is compact, and the coset $D$ carries a
canonical translated probability.
\item The minimum in \eqref{delta} exists and is positive.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} The real points of $T$ commute with the Cartan involution in
the adjoint representation. Its fixed point group is compact in the
adjoint real group. The adjoint projection is finite, so $T(\R)$ is
compact. The class number theorem of Borel \cite[Theorem~5.1]{Borel} gives a finite set of double
cosets modulo $T(\Q)$ and the product of the maximal compact subgroups
at finite places. Therefore $[T]$ is a finite union of compact images.
The power map is a continuous homomorphism and sends Haar probability
to Haar probability on its compact image, regardless of index.

\pfpart{ii} The Lie algebra of $T$ is nonzero by its projections. The top
exterior line of this rational subspace contains a primitive integral
generator. It is fixed by $T$. If $G$ preserved its line, the entire
subspace would be invariant, since a decomposable line determines
its subspace by the vanishing of the next wedge. This would give a
nonzero abelian ideal in a semisimple Lie algebra. The admissible
set is therefore nonempty. Its image by the invertible real matrix
$\rho(b_\infty^{-1})$ lies in a discrete lattice, excludes zero
and has finite intersection with any bounded ball.
\end{proof}

\subsection{Strategy of the proof}
The orbit calculation starts with a lift of a reciprocity element.
Its commutator with complex conjugation acts through the square of
that element on the adjoint torus. Lemma~\ref{abelian} preserves
the resulting abelian image over $\Uc$. Taking a further power
as in \eqref{allowed} therefore gives one exponent valid for all
the fields of averaging.

The exponent in \eqref{cyclebound} comes from a geometric restriction
on chains of comparison groups. The Hermitian tangent spaces in
such a chain are nested complex subspaces of a space of dimension
$\nS$. At two scales where these spaces agree, the stabilizers may
still differ on compact ideals. We bound the heights of those ideals
and eliminate the difference at an intermediate scale. This allows
the choice of scales to depend on $\nS$ in place of the dimension
of the ambient group.

Part~\ref{part:packets} gives the orbit partition, the scale selection
and the escape estimate. The cusp estimate uses only the input group
$L$ and precedes the proof of the scale selection.
Part~\ref{part:finite} passes to a finite group at a further prime.
The transition matrices on the original space need not be independent.
We construct an auxiliary probability on paths for which they are
independent after conditioning on a sequence of labels.
Sections~\ref{finitegroups} and~\ref{products} give mixing for these
products, and Section~\ref{entropy} bounds the relative entropy
needed to return to the original law.

Part~\ref{part:global} converts this information bound into an
estimate for the difference between two successive averages.
For $r$ distinct primes we use all $2^r$ subsets, with the same
local coordinate at a prime in every subset containing it.
The spherical estimate in Section~\ref{spectral} gives a bound for
the resulting joint exponential moment. Section~\ref{moment}
completes the comparison. In Section~\ref{proofs} we deduce the
\hyperref[prooftorus]{packet estimate}, the
\hyperref[proofmain]{point theorem} and the bound for cycles in
Part~\ref{part:cycles}. Corollary~\ref{components} treats fields
that permute components. The classification in Section~\ref{closure}
uses the point theorem on subdata and finiteness of the conjugates
of one fixed special subvariety.

\part{Galois orbits and comparison groups}\label{part:packets}

\section{From the adjoint variation to a single orbit}\label{Hodge}
\subsection{The connected uniformization}

\begin{prop}[Uniformization and the effective action]\label{uniformization}\leavevmode
\begin{parts}
\item Every rational almost simple factor of $G$ is noncompact at
infinity.
\item The kernel of the action of $\PP(\Q)_+$ on $\XX^+$ acts
trivially on $\lieg$. Here the subscript denotes preservation of $\XX^+$.
\item The formula
\[
  \Phi([u])=[\iota(u_\infty)h_0,\iota(u_f)a]_\KK
\]
defines a proper surjection $[G]/K(N)\to S(\C)$ with
$\Phi_*m_G=m_S$.
\end{parts}
\end{prop}
\begin{proof}
\pfpart{i} The adjoint projection of $h_0$ to each rational simple factor
is nontrivial by the Shimura axioms. On a compact real simple factor a
Cartan involution is the identity. The only allowed types on its Lie
algebra are $(-1,1),(0,0),(1,-1)$ and the two outer types have eigenvalue
$-1$ for $h_0(i)$. Thus the compact factor sees only $(0,0)$ and the
adjoint homomorphism there is trivial. Some noncompact real factor is
therefore present in each rational factor.

\pfpart{ii} An element acting trivially on the domain has trivial projection to each
noncompact real adjoint factor. Indeed the kernel in that factor is
normal, contained in the compact point stabilizer and hence discrete
by simplicity. It is central in the identity component and is trivial
in the adjoint group. More generally an element of the full real group
in the kernel centralizes the effective identity component by conjugation,
and centralizing that Zariski dense group forces triviality in the
adjoint factor. A rational element with this property projects trivially
on every absolute factor in the same Galois orbit. These orbits are the
rational simple factors. The kernel in $\PP(\Q)_+$ is therefore central
and acts trivially also on the exterior representations.

\pfpart{iii} The rational left action is absorbed by $\iota(G(\Q))$
and the right level by $\iota(K(N))\subset a\KK a^{-1}$.
Write $G=\prod_j\Res_{F_j/\Q}G_j$ with $G_j$ absolutely almost
simple and simply connected. By (i) each $G_j$ has a noncompact
archimedean factor. Apply Rapinchuk \cite[Theorem~2.3]{Rap}
over $F_j$ with all archimedean places omitted and take the product.
The resulting density of $G(\Q)$ in $G(\A_f)$ identifies the source
with $\Gamma(N)\backslash G(\R)$. This quotient has finite volume
by Borel \cite[Theorem~5.8]{Borel}, since the semisimple group $G$
has no nontrivial rational characters.

Equating the finite coordinates of two representatives $(h,a)$ and
$(h',a)$ shows that they define the same point precisely when
$h'=\gamma h$ for some $\gamma\in\Gamma_a:=\PP(\Q)_+\cap a\KK a^{-1}$.
Write $D$ for the group induced on $\XX^+$ by the real adjoint group
preserving this component. In the description of the domain in
Deligne \cite[Corollary~1.1.17]{Deligne79}, this amounts to projecting
away the compact real factors. The group $D$ has finitely many
components. The central isogeny and connectedness of $G(\R)$ give a
surjection $G(\R)\to D^\circ$ with compact kernel. In particular
$G(\R)$ acts transitively on $\XX^+$ with compact stabilizer $K_\infty$.

Denote the images of $\iota(\Gamma(N))$ and $\Gamma_a$ in $D$ by
$\Delta_N\subseteq\Delta_a$. To prove discreteness, fix a rational
basis of $\lieg$. The entries of $\Ad(\Gamma_a)$ have a common bounded
denominator, since their finite components lie in the compact set
$\Ad(a\KK a^{-1})$. If the effective image ranges over a compact
subset of $D$, the noncompact real factors are bounded, and the
remaining factors are compact. All entries of the full rational
matrices are therefore bounded at infinity as well. Only finitely
many matrices occur, which proves discreteness of $\Delta_a$.

Quotienting by the compact kernel above gives finite covolume for
$\Delta_N$ in $D^\circ$, hence in $D$. Take a relatively compact
open neighborhood $U$ of the identity with
$UU^{-1}\cap\Delta_a=\{1\}$. For representatives $\delta$ of
$\Delta_N\backslash\Delta_a$, the sets $\delta U$ project injectively
to disjoint sets of the same positive volume in $\Delta_N\backslash D$.
Consequently $[\Delta_a:\Delta_N]$ is finite. We have factored $\Phi$ as
\[
 \Gamma(N)\backslash G(\R)
 \longrightarrow \Delta_N\backslash\XX^+
 \longrightarrow \Delta_a\backslash\XX^+=S(\C).
\]
The first map is the quotient by the compact group $K_\infty$.
For the second, cover a compact set downstairs by images of finitely
many relatively compact domain charts. The finitely many coset
representatives applied to their closures give a compact set covering
its inverse image. This proves properness, including at points with
finite stabilizer. Both arrows are surjective. Integration along
$K_\infty$ gives invariant domain volume up to scale. Off the fixed
loci of nonidentity elements of $\Delta_a$, the second arrow has
$[\Delta_a:\Delta_N]$ sheets of equal local volume. The omitted loci
are a countable union of proper analytic subsets and have measure zero.
Normalization gives $\Phi_*m_G=m_S$.
\end{proof}

\begin{lem}[The torus of a special presentation]\label{adtorus}
For $z=[h,a]_\KK$ special in this component take
$h=\iota(b_\infty)h_0$. Let $M=\MT(h)\subset\PP$ be its
Mumford--Tate torus. Let $\pi:G\to\PP^\ad$ be the composite of
$\iota$ with adjoint projection. Write $M_{\rm proj}$ for the \emph{image}
of $M$ in $\PP^\ad$ and put
\begin{equation}\label{toruschoice}
                     T=(\pi^{-1}M_{\rm proj})^\circ .
\end{equation}
\begin{parts}
\item $T$ is a rational torus mapping isogenously to $M_{\rm proj}$.
\item An element of $T(\R)$ induces the Cartan involution $\theta_b$.
\item The projection of $T$ to each rational simple factor of $G^\ad$
is nontrivial.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} The preimage of a maximal torus under a central isogeny of
connected semisimple groups is a maximal torus, as seen after passing
to an algebraic closure. Inside it the inverse image of a subtorus
has a torus as identity component. The finite kernel preserves
dimension, so the connected image equals the given subtorus.
The identity component descends to $\Q$.
Then $T\to M_{\rm proj}$ is an isogeny of tori.

\pfpart{ii} The connected
image of $h:\bbS(\R)\to\PP(\R)$ in the adjoint group lifts
elementwise to $T(\R)$, because an isogeny is open on real points
near the identity. Thus $\theta_b$ is induced by an element of
$T(\R)$.

\pfpart{iii} By the Shimura axioms the projection of $h$ to each
rational simple adjoint factor is nontrivial. Its image lies in the
projection of $M_{\rm proj}$, and the latter is also the projection
of $T$ by (i). We do not require $\iota(T)\subset M$.
This distinction matters when applying reciprocity at the fixed level.
\end{proof}

\subsection{A finite exceptional locus}

\begin{lem}[Bounded classes and all conjugates]\label{bounded}\leavevmode
\begin{parts}
\item For each $B_0>0$ there is a finite union of proper special
subvarieties of $S$ whose special points are exactly those admitting a
presentation $[h,a]_\KK$ with $\Delta(T,b_\infty)\le B_0$.
\item For a strict sequence $z_i$ the infimum of $\Delta$ over
\emph{all} these presentations of all points of
$\mathcal O_k(z_i)$ tends to infinity.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} Take an open subgroup $\KK_1\subseteq\KK$ such that
$\Ad(a\KK_1a^{-1})$ preserves $\lieg_\Z\otimes\Zhat$ and acts
trivially modulo an odd prime $\ell$ on the $\ell$-adic lattice.
These are open conditions containing the identity. Work
on the component $S_1$ defined by $(\XX^+,a)$ at that level.
It is smooth algebraic and maps finitely onto $S$. To justify
descent let $\Gamma_1=\PP(\Q)_+\cap a\KK_1a^{-1}$.
By Proposition~\ref{uniformization}(ii) its domain kernel acts trivially
on the lattice and on $\W$. The effective arithmetic group is discrete
and its point stabilizers are finite. A finite-order matrix
congruent to one modulo $\ell$ has zero $\ell$-adic logarithm
and hence equals one, since the exponential and logarithm are
inverse there. The effective stabilizers on $S_1$ are therefore trivial. The adjoint
local system on $S_1$ has integral lattice $\lieg_\Z$ in the
domain marking. Its Hodge decomposition at $h$ is given by
$\Ad h$. This is a variation of weight zero. Indeed the
filtration is the restriction of the homogeneous filtration on
the compact dual, and the derivative of the period map is induced
by the $(-1,1)$ part of the Lie algebra, giving transversality.
The form $-B$ is invariant and polarizes the variation, since
$-B(X,\theta_b X)$ is positive on nonzero real vectors. One
can multiply the polarization by a fixed positive integer for
integrality. Use the exterior variations and their direct sum,
with induced polarizations, scaling by one common integer if needed.

For a special $h$ the rational classes of type $(0,0)$ in $\W$
are exactly $\W^T$. Indeed the rational stabilizer of a tensor
containing $h$ contains its Mumford--Tate group, and the action
factors through the adjoint group. The Hodge norm of such a class
$v$ is $\|\rho(b_\infty^{-1})v\|$ in the unscaled metric. On the
$j$-th summand the rational form is the determinant pairing
induced by $-B$. Applying the Weil operator on one side gives the
determinant of the Cartan inner products. On a class of type $(0,0)$
the Weil operator fixes the class. Thus if $d_0$ clears denominators
of the direct sum of the rational forms, the integer cutoff in the
theorem of Cattani, Deligne and Kaplan \cite[Theorem~1.1]{CDK} is $\lfloor d_0 B_0^2\rfloor$. The space of
integral Hodge classes with the indicated norm bound is algebraic
and finite over $S_1$.
The $G$-fixed integral classes in this range give finitely many
constant sheets. They are open and closed in local flat charts, so
are unions of connected components of the finite algebraic space.
Remove these components. The remaining image $Z$ is closed algebraic.

We show that $Z$ is a finite union of proper special
subvarieties. For a point of $Z$ choose $h$ and its extra rational
tensor $v$. This time $h$ need not be special. Its Mumford--Tate group
$M_h$ is contained in the rational stabilizer of $v$ in $\PP$.
The pair consisting of $M_h$ and the $M_h(\R)$-class of $h$
is a Shimura subdatum. Here are details for the group conditions.
The image Lie algebra in $\lieg_\R$ is stable under $\theta_b$,
so its adjoint action on $\lieg_\C$ is closed under Hermitian
adjoints for the Cartan metric. The action is completely reducible.
The unipotent radical therefore acts trivially, since in each
irreducible summand its fixed space is nonzero and stable under the
whole group. The kernel in $\PP$ is central of multiplicative type,
so $M_h$ is reductive. The Hodge types restrict, the Cartan involution
restricts to its semisimple Lie algebra, and a rational adjoint
factor on which $h$ were trivial would contradict minimality of
$M_h$. Thus its domain gives a special subvariety through the point.

The subdomain through the chosen point lies in $Z$. Indeed $v$
remains fixed by each Hodge homomorphism on it. Its squared Hodge
norm there is the polarization evaluated on $(v,v)$, so is constant.
The connected source image is already closed by the finite
presentation argument in Lemma~\ref{finitepresentation}, applied
at level $\KK_1$. That argument uses only the geometry of subdata.
Thus the covering subvarieties can all be chosen inside $Z$.

This subvariety is proper. Otherwise its domain would have full
dimension and the tensor would be fixed by all $h'$ in an open set
of $\XX^+$. Real analytic continuation gives the same on $\XX^+$.
The subgroup generated by the adjoint images of these homomorphisms
is normalized by $G(\R)$, by transitivity. Its rational Zariski
closure in $\PP^\ad$ is normal. To see this, first take the
real algebraic closure, a connected normal subgroup, then take the
smallest rational subgroup containing it. On Lie algebras this
amounts to including the Galois orbits of its absolute simple ideals.
Every rational simple factor is met, so the rational stabilizer
would contain the entire adjoint group, contrary to $v\notin\W^G$.
This argument does not require every real factor to be noncompact.

Countability of the special subvarieties follows from three facts.
There are countably many rational subgroups. Homomorphisms of the Deligne torus up to
real conjugacy within each reductive group have countably many
choices by maximal tori and cocharacters. The finite adelic
cosets at fixed level are countable. The smooth locus of each
irreducible component of $Z$ is a Baire space covered by the
intersections with the subvarieties constructed inside $Z$. One
intersection has relative interior, so its closure contains the
whole component. By maximality of that component, equality holds.
There are finitely many components. Project to $S$, using finiteness
and preservation of special subvarieties. Every presentation under
consideration lifts at the same $a$. Conversely a special point in
this image has a lift in $Z$, presented at $a$, and the defining
extra integral class gives $\Delta\le B_0$ in that presentation.

\pfpart{ii} Each of the resulting proper special subvarieties is defined over
a number field, and all its $k$-conjugates are proper special
subvarieties by Orr \cite[Corollary~5.3]{OrrGalois}. Adjoin their
finitely many conjugates to the exceptional union. All conjugates
of $z_i$ are special by Orr \cite[Theorem~5.1]{OrrGalois}. If even one
of them had such a presentation, $z_i$ would be in this enlarged
union. Strictness eventually excludes it for each $B_0$.
\end{proof}

\step{A direct check of finiteness before taking conjugates}
We give a second proof of the geometric assertion in
Lemma~\ref{bounded}(i). It also bounds the size of a covering family
before adjoining $k$-conjugates. With $d=\dim_\Q\W$ one can use
at most $O((1+B_0^2)^d)$ proper special subvarieties. The constant
depends on the fixed presentation and lattices.

First fix $v\in\W_\Z\setminus\W^G$. Let $D_v$ consist of the
$h\in\XX^+$ for which $h$ fixes $v$. We show that, if nonempty, it is
a single connected special subdomain. Given $x,y\in D_v$, write
$y=\exp(X)x$ with $X$ in the negative Cartan space at $x$, using
the Cartan decomposition. In the adjoint group the product of the
images of $y(i)$ and $x(i)^{-1}$ is $\exp(2X)$, since the involution
at $x$ sends $X$ to $-X$. It fixes $v$. The operator $d\rho(X)$
is self-adjoint for the Cartan metric at $x$ by invariance of $B$
on $\lieg$ and passage to exterior powers. On its real eigenvalues
$e^{2t}=1$ forces $t=0$. Hence $\exp(tX)$ fixes $v$ for all real $t$,
so the entire geodesic from $x$ to $y$ lies in $D_v$.

For each rational algebraic subgroup $J$ of $\PP$ the condition
that a homomorphism take values in $J_\R$ is closed on $D_v$.
If it has relative interior, join any point of that interior to
any other point of $D_v$ by the preceding geodesic. For every
$z\in\C^\times$, the equations of $J$ evaluated on the moving
homomorphism at $z$ are real analytic and vanish on an initial
interval. Thus the condition holds everywhere. Since $D_v$ is closed
in the domain, it is a Baire space. There are countably many such
$J$, so we can choose $x$ for which $M_x=\MT(x)$ contains every
homomorphism in $D_v$. Its connected real orbit lies in $D_v$ by
the rationality of $v$. Conversely the midpoint $x'=\exp(X/2)x$
belongs to $D_v$, and $x'(i)x(i)^{-1}$ belongs to $M_x(\R)^\circ$
and has adjoint image $\exp(X)$. This element carries $x$ to $y$.
The subdatum and properness arguments above now apply to $D_v$.

It remains to count how many $v$ suffice. Reduce $g$ with $h=g h_0$
by $\Gamma(N)$, transporting $v$ by the same integral action. With
the compact subgroup fixing $h_0$, the Siegel set construction of Orr
\cite[Lemma~2.1 and Theorem~2.2]{OrrReduction} gives
\[
             g=c\,n\,a'\,g_0 .
\]
Here $c$ ranges over a fixed finite rational set, $n$ is bounded in
the unipotent radical of a minimal rational parabolic, and $a'$ is
in its positive rational split torus $A$ with simple root values
bounded below by a positive constant. The elements $g_0$ range in a
compact set and the Cartan involution at $g_0h_0$ inverts $A$.
Indeed write the Cartan-stable Siegel torus as $n_0 A n_0^{-1}$
with $n_0$ in the real unipotent radical. The Cartan involution
inverts this split torus, since its fixed subgroup is compact.
Writing the Siegel representative as $c u m(n_0 a'n_0^{-1})k$
with $m$ centralizing the Siegel torus, take $n=u n_0$ and
$g_0=n_0^{-1}mk$.

In a fixed rational weight basis let $v'=\rho(c^{-1})v$ and
$w=\rho((a')^{-1}n^{-1})v'$. Then $v'$ has bounded denominator
and $\|w\|\ll B_0$, since $\rho(g^{-1})v$ has norm at most $B_0$.
For a weight $\chi$ put $t_\chi=\chi(a')$. Order weights by
nonnegative integral sums of positive relative roots. The matrices
of $n$ and $n^{-1}$ send weight $\chi$ only to weights $\nu\ge\chi$,
by the root-space action. For these pairs $t_\chi\ll t_\nu$ by the
chamber inequalities and finiteness of the weight set. Thus
$v'=\rho(n a')w$ gives
\[
       v'_\nu\ne0\ \Longrightarrow\
       1\ll \|v'_\nu\|\ll B_0 t_\nu .
\]
If $w_\chi\ne0$, then some $v'_\nu\ne0$ with $\nu\le\chi$ occurs
in $\rho(n^{-1})v'$. Hence $t_\chi\gg B_0^{-1}$. The Weil
operator at $g_0h_0$ fixes $w$ and interchanges the $\chi$ and
$-\chi$ spaces. Applying the same bound to $-\chi$ gives
$t_\chi\ll B_0$. Consequently $\|v\|\ll B_0^2$. This counts the
required integral vectors in a fixed box, including in rational
rank zero. For each such $v$ its Hodge norm is constant on $D_v$,
so keeping only the domains with norm at most $B_0$ gives the
exact locus. This count makes no assertion on the sizes of their
Galois orbits.

\subsection{A geometric criterion for strictness}
Let
\[
 \Delta_k(z)=
 \inf_{\substack{y\in\mathcal O_k(z)\\ y=[h,a]_\KK,\ h=\iota(b_\infty)h_0}}
           \Delta(T_h,b_\infty),\qquad
 T_h=(\pi^{-1}\operatorname{im}(\MT(h)\to\PP^\ad))^\circ .
\]

The infimum is attained. In the chosen normalization the polarization
on $\W$ is rational, and the fixed integer $d_0\ge1$ above makes it integral
on $\W_\Z$. On a class of type $(0,0)$ it gives the squared Hodge norm.
Thus $d_0\Delta^2$ belongs to $\Z_{>0}$ for every presentation.
The same is true of $d_0\Delta_k(z)^2$. Denote by $E_B$ the union of
the $k$-conjugates of the image in Lemma~\ref{bounded}(i) at bound $B$.
Allow $E_0=\varnothing$. The two directions of that construction give
\begin{equation}\label{levelset}
    z\in E_B\ \Longleftrightarrow\ \Delta_k(z)\le B
             \qquad (z\text{ special}).
\end{equation}

\begin{lem}[The minimum detects strictness]\label{strict}
Let $(z_i)$ be a sequence of special points in $S$.
\begin{parts}
\item If the sequence is strict, then $\Delta_k(z_i)\to\infty$.
\item If $\Delta_k(z_i)\to\infty$, then the sequence is strict.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} Here $a$ and the integral lattice remain fixed.
If $\Delta_k(z_i)\le B_0$ on an infinite subsequence, choose for each
such index a minimizing presentation of an orbit point with
$\Delta\le B_0$. Lemma~\ref{bounded}(i)
and the finite union of conjugates in its part (ii) then put infinitely
many original terms in a fixed proper special subvariety. This
contradicts strictness.

\pfpart{ii} Fix a proper special subvariety $Z$ of $S$.
Choose one connected source domain and one finite translate whose
image is $Z$, as in Lemma~\ref{finitepresentation}. Write $a'$ for
the fixed finite coordinate. At one point of the image choose
$\gamma\in\PP(\Q)$ taking the domain point into $\XX^+$ and satisfying
$\gamma a'\in a\KK$. The finite condition is independent of the
domain point and connectedness puts the whole translated domain
in $\XX^+$. Let $J\subset\PP^\ad$ be the connected image of this
conjugate of the defining group. It is
proper, since otherwise its real identity component acts transitively
on $\XX^+$. Every rational simple factor sees $J$ through the
projection of the Hodge homomorphism. Thus $\Lie J$ cannot be an
ideal. A primitive exterior generator of its Lie algebra in $\W_\Z$
is fixed by $J$ since a reductive group acts with determinant one
on its Lie algebra. It is outside $\W^G$ and is a Hodge tensor
at every point of the subdomain. Its Hodge norm is constant there,
being given on such tensors by the fixed polarization.
Denote this norm by $B_0$. Every special $z$ in $Z$ has a lift to this domain,
including at intersections of branches. The tensor in this lift is an
extra integral Hodge class at the fixed coordinate $a$. Consequently
$\Delta_k(z)\le B_0$. No field of definition of the lift enters this
inequality.
\end{proof}

\subsection{Uniform powers and the center}

\begin{lem}[Uniform power in the reciprocity image]\label{recip}\leavevmode
\begin{parts}
\item The tori in \eqref{toruschoice} have finitely many $G(\Qb)$-conjugacy
classes.
\item There is one integer $m\ge1$, independent of the special
point and its presentation, such that
\begin{equation}\label{containment}
       [h,\iota(t_f)^m a]_\KK\ \in\ \mathcal O_k([h,a]_\KK)
                       \qquad(t_f\in T(\A_f)).
\end{equation}
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} Let $\mu_h$ be the Hodge cocharacter of $h$ and choose a faithful
rational representation of $\PP$. The distinct weights of $M$
in it generate the character lattice, and Galois permutes these
weights. Thus the splitting field of $M$ is normal of bounded
degree. The compositum $D_h$ with the normal closure of $k$
also has bounded degree and contains the reflex field of $(M,h)$.
All values of the weights on $\mu_h$ belong to a fixed finite set
since the ambient conjugacy class of $\mu_h$ is fixed. The same
holds on its Galois conjugates. Those cocharacters span
$X_*(M)_\Q$ by minimality of $M$. Indeed the subtorus defined by their
span contains $h$ over $\R$ because it contains both complex
cocharacters defining $h$.

For clarity, put $M_{\rm proj}$ in a fixed maximal torus of $\PP^\ad_{\Qb}$
by conjugation. In the adjoint representation the coordinates
of the projected conjugate cocharacters in the root characters
belong to $\{-1,0,1\}$ by the Hodge types, since Galois permutes
the weights of $M_{\rm proj}$ in this rational representation. These roots
generate the character group of the ambient adjoint maximal torus.
The spans therefore give only finitely many connected subtori.
Taking connected preimages in the simply connected cover gives the
assertion for $T$, since the isogeny is surjective over $\Qb$.

\pfpart{ii} Let $r:\Res_{D_h/\Q}\Gm\to M$ be the norm to the reflex field
of $(M,h)$ followed by the reciprocity morphism. Up to a common
sign its cocharacter columns are the conjugates of $\mu_h$,
with repetitions. Its composite $r_{\rm proj}$ with projection to $M_{\rm proj}$
is surjective. There is a rational homomorphism
$s:T\to\Res_{D_h/\Q}\Gm$ and a bounded positive integer $m_1$ with
\[
                   r_{\rm proj}s(t)=\pi(t)^{m_1}.
\]
Indeed, in the fixed adjoint maximal torus the target span and the
ordered columns above have only finitely many possibilities. The
cocharacter lattice of $T$ is the saturated lattice of its span
in the covering maximal torus. Lift a lattice basis rationally
through the columns, clear denominators, and sum the conjugates of
the lift under $\Gal(D_h/\Q)$. This field splits $T$ because $T$
is isogenous to $M_{\rm proj}$. The sum multiplies the right side on
cocharacter lattices by the bounded degree, so a common multiple
works in every case.

Consequently
\[
                  c(t)=r s(t)\,\iota(t)^{-m_1}
                       \in Z(\PP)^\circ=:Z_0 .
\]
The two images agree in the adjoint quotient, so the ratio takes
values in the center. Centrality makes the ratio multiplicative.
Connectedness of $T$ places its image in $Z_0$. Let $e$ be the exponent of the finite group
\[
       Z_0(\Q)\backslash Z_0(\A_f)/(Z_0(\A_f)\cap\KK).
\]
For the maximal compact of $Z_0(\A_f)$, finiteness follows from
Borel \cite[Theorem~5.1]{Borel}. The indicated intersection is
a compact open subgroup and has finite index in the maximal compact,
which gives finiteness at this level. The exponent is independent of $h$. At the
fixed level, multiplying $a$ on the left by $c(t_f)^e$ has no
effect since a rational central factor fixes $h$ and the integral
level factor commutes with $a$. Put $E_h=E(M,h)$ and let $u$ be
the idele of $D_h$ with finite component $s(t_f)^e$ and infinite
component one. Choose $\sigma\in\Gal(\Qb/D_h)$ lifting
$\operatorname{Art}_{D_h}(u)$. Since $E_h\subset D_h$, norm
compatibility gives
\[
 \sigma|_{E_h^{\rm ab}}
   =\operatorname{Art}_{E_h}\big(N_{D_h/E_h}u\big).
\]
By Deligne's definition of the reciprocity morphism and of
a canonical model \cite[nos.~2.2.3--2.2.5]{Deligne79},
the action on the torus datum is translation by the reflex norm
of the finite idele, and its map into the ambient variety is
defined over $E_h$. Equivariance for right translation by $a$
therefore gives
\[
 \sigma[h,a]_\KK=[h,r(s(t_f))^e a]_\KK
      =[h,\iota(t_f)^{e m_1} a]_\KK.
\]
Here the convention for the Artin map is paired with the convention
for $r$. With the inverse convention replace $u$ by $u^{-1}$.
This proves \eqref{containment} since $\sigma$ fixes $D_h\supset k$,
whether or not $k/\Q$ is Galois. Here $m_1$ denotes the common
multiple, so $m=e m_1$ is independent of the choice of $D_h$.

\end{proof}

\subsection{A uniform power over the varying field}
Fix complex conjugation $\kappa$ for the chosen embedding of $\Qb$.
Its restriction to $\Qcm$ is central in $\Gal(\Qcm/\Q)$.
In fact complex conjugation on a CM field is independent of its
embedding. Applying this to every conjugate field proves the assertion
on their compositum.

\begin{lem}[Restriction to the abelian extension]\label{abelian}
For every finite Galois extension $D/\Q$ the images of
$\Ga{D\Uc}$ and $\Ga{D\Qcm}$ in $\Gal(D^{\rm ab}/D)$ are equal.
Equivalently,
\begin{equation}\label{abelidentity}
   D\Uc\cap D^{\rm ab}=D\Qcm\cap D^{\rm ab}.
\end{equation}
\end{lem}
\begin{proof}
The class of finite groups with no abelian composition factor
is closed under normal subgroups, quotients and extensions by
the Jordan--H\"older theorem. A finite compositum of the extensions
of $\Qcm$ defining $\Uc$ has group in this class. Indeed for
two extensions the group projects onto the first group, with
kernel isomorphic to a normal subgroup of the second group.
Induction gives the general case. Every finite group in this class
is perfect, since its abelianization must be trivial.

Put $N=\Ga{D\Qcm}$. This is normal in $\Ga{\Qcm}$ since $D/\Q$
is Galois. For every such finite compositum $B/\Qcm$, the image
of $N$ in $\Gal(B/\Qcm)$ is a normal subgroup and hence perfect.
Consequently the closed commutator subgroup $N'=\overline{[N,N]}$
has the same image there as $N$. Given $\tau\in N$, the sets
of $\xi\in N'$ agreeing with $\tau$ on $B$ are closed, nonempty
and have the finite intersection property. Compactness gives one
$\xi$ agreeing with $\tau$ on all of $\Uc$. Then
$\tau_0=\tau\xi^{-1}\in\Ga{D\Uc}$. As $N\subseteq\Ga{D}$,
$\xi$ fixes $D^{\rm ab}$, so $\tau_0$ and $\tau$ have the same
abelian restriction. The reverse inclusion is immediate. Taking
fixed fields inside $D^{\rm ab}$ proves \eqref{abelidentity}.
\end{proof}

\begin{lem}[Reciprocity over the compositum]\label{comm}
Let $m$ be the fixed integer of Lemma~\ref{recip} obtained there as
$e m_1$. For every $K$ as in \eqref{allowed}, all special presentations
and all $t_f\in T(\A_f)$, one has
\begin{equation}\label{commvalue}
 [h,\iota(t_f)^{2 b_0 m}a]_\KK\in\cO_K([h,a]_\KK).
\end{equation}
\end{lem}
\begin{proof}
Keep $D=D_h$, $s$, $u$ and $\sigma$ from that proof. Write
$\kappa_D=\kappa|_D$. We claim
\[
 \kappa_D\circ s=s\circ[-1],\qquad \kappa_D(u)=u^{-1},
\]
where $[-1]$ means inversion. By adjunction the rational map
$s:T\to\Res_{D/\Q}\Gm$ corresponds to a character $\chi$ of $T_D$
using the fixed inclusion $D\hookrightarrow\Qb$. Postcomposing
with the automorphism of the target induced by $\kappa_D$ gives the
character $\kappa\chi$. Indeed in the product of copies of
$\Gm$ indexed by embeddings $\alpha:D\to\Qb$, the component of $s$
at $\alpha$ is the corresponding conjugate of $\chi$. After
postcomposition the component at the identity embedding is the old
one at $\kappa|_D$. This proves the assertion by adjunction.
A compact real torus has conjugation $-1$
on its rational character space, since the invariant subspace is
the character space of its real split quotient. The lattice is
torsion free, so $\kappa\chi=-\chi$. This calculation uses no
centrality assertion about $\kappa_D$ in $\Gal(D/\Q)$.

Set $\tau=\sigma\kappa\sigma^{-1}\kappa^{-1}$. Normality of $D/\Q$
and $\sigma\in\Ga{D}$ give $\tau\in\Ga{D}$. Centrality on $\Qcm$
gives $\tau\in\Ga{D\Qcm}$. By equivariance of global reciprocity
under automorphisms of $D$,
\[
  \tau|_{D^{\rm ab}}
  =\operatorname{Art}_D\big(u\,\kappa_D(u)^{-1}\big)
  =\operatorname{Art}_D(u^2).
\]
By Lemma~\ref{abelian} choose $\tau_0\in\Ga{D\Uc}$ with the same
restriction to $D^{\rm ab}$ as $\tau$. The field $E_h^{\rm ab}$ is contained in $D^{\rm ab}$,
since $DE_h^{\rm ab}/D$ is abelian. Thus this replacement preserves
the restriction needed for the point. Since $D$ contains $k$,
\eqref{allowed} gives $\tau_0^{b_0}\in\Ga{K}\cap\Ga{D}$.
This element restricts to $\operatorname{Art}_D(u^{2b_0})$.
The norm compatibility
and central correction of Lemma~\ref{recip} applied to this idele give
\eqref{commvalue}. No extension degree enters the power.
\end{proof}

\subsection{Partition of an individual orbit}
Set $m_\star=2b_0m$ with $m$ as in Lemma~\ref{recip}.
By Lemma~\ref{comm} this power works for all special presentations
and all fields satisfying \eqref{allowed}.

\begin{prop}[Partition of one Galois orbit]\label{partition}
At each $z=[h,a]_\KK$ take $T$ as above and set
\[
 \alpha_z:[T]\longrightarrow S(\C),\qquad
 [t]\longmapsto\Phi([t^{m_\star} b_\infty])=[h,\iota(t_f)^{m_\star} a]_\KK,
 \qquad A_z=\im\alpha_z .
\]
\begin{parts}
\item The map $\alpha_z$ is well defined, and its image is a
finite subset of $\mathcal O_K(z)$ carrying the pushforward of Haar
probability as its uniform probability.
\item The set $A_z$ is independent of presentation.
\item The sets $A_y$, $y\in\mathcal O_K(z)$, partition the orbit after deleting repetitions.
\end{parts}
\end{prop}
\begin{proof}
\pfpart{i} The real group $T(\R)$ fixes $h$, because its adjoint image
commutes with the adjoint Hodge homomorphism. More explicitly, the
commutator in $\PP$ of $\iota(T)$ with $M$ is central and belongs to
$\PP^\der$, hence is trivial by connectedness and finiteness of
$Z(\PP)\cap\PP^\der$. Rational left multiplication by $T(\Q)$
therefore gives the same image. The source has Haar probability by Lemma~\ref{packetwell}(i).
The map is continuous, since the adelic power map and $\Phi$
are continuous and the quotient carries the quotient topology.
By Lemma~\ref{comm} the set $A_z$
is a finite subset of $\mathcal O_K(z)$ containing $z$.

Suppose two parameters give the same point. The identifying
$\gamma\in\PP(\Q)$ fixes $h$, and its rational centralizer
contains $M$ by minimality. The element $\gamma$ commutes with
$\iota(T)$ since its conjugation there agrees with the identity after
adjoint projection and the remaining commutator is in the finite
central intersection just used. Multiplying both parameters by
any common element of $[T]$ preserves equality. Thus all fibers are
translates of the fiber of the identity. Indeed a common
translation is reversible, so the fiber of the identity is a closed
subgroup and the fibers are its cosets. Their finite number implies
equal positive mass, giving uniform probability on $A_z$. Equivalently this is the
pushforward under $\Phi$ of the power packet $D=[T]^{m_\star}$.

\pfpart{ii} Changing the presentation $[h,a]$ to $[h',a]$ uses
$\gamma\in\PP(\Q)$ with $h'=\gamma h$ and
$\gamma a\in a\KK$. Its inner automorphism lifts to the simply
connected cover over $\Q$ and identifies the two tori. Under this
identification $\alpha_z$ has unchanged image. This argument does
not require a rational lift of $\gamma$ itself.

\pfpart{iii} For $y=\alpha_z(t_0)$ choose $\delta\in G(\Q)$ with
$\delta t_{0,f}^{m_\star}\in K(N)$ by the density established in
Proposition~\ref{uniformization}(iii). Then
$y=[\iota(\delta)h,a]_\KK$, with torus $\delta T\delta^{-1}$.
In this presentation the identity
\[
                  \alpha_y(\delta t\delta^{-1})=\alpha_z(tt_0)
\]
follows from the factorization in $G(\A_f)$
\[
 \delta t_f^{m_\star}\delta^{-1}
     =\delta (t_f t_{0,f})^{m_\star}(\delta t_{0,f}^{m_\star})^{-1}.
\]
The rightmost factor belongs to $K(N)$ and the leftmost rational
factor acts simultaneously on the two coordinates. Hence $A_y=A_z$.

Applied at every conjugate, this partitions the individual orbit
into finite sets $A_y$. Its probability is the sum of the uniform
probabilities on these parts weighted by their relative sizes.
More explicitly, two intersecting sets both equal the set based at
any common point. The disjoint parts cover since $y\in A_y$. Choosing
one base point from each part gives the measure identity
\[
 \mu_{z,K}=\sum_{A_y\ {\rm distinct}}
       \frac{|A_y|}{|\mathcal O_K(z)|}\,(\alpha_y)_*m_{[T_y]} .
\]
Here $m_{[T_y]}$ denotes Haar probability on the indicated torus quotient.
\end{proof}

\section{Comparison groups and descent}\label{descent}
Fix the data of Theorem~\ref{torus}. We compare connected rational
subgroups $L\subseteq G$ satisfying
\begin{equation}\label{comparison}
 T\subseteq L,\qquad L=T L^\der .
\end{equation}
We impose the following additional induction condition on $L$.
Every rational simple ideal of $\Lie(L^\der)$ must have a noncompact
real factor. We call an ideal with only compact real factors
\emph{compact over $\R$}, or a compact rational ideal for short.
The condition is vacuous at $T$ and holds at $G$ by the Shimura
axioms. It is preserved by Lemma~\ref{heightgap} below.
We record three properties used throughout, including for intermediate
subgroups which need not satisfy the second equality.

\begin{lem}[Subgroups containing the Cartan element]\label{cartan}
Let $J$ be any connected rational subgroup of $G$ containing $T$.
\begin{parts}
\item $J$ is reductive with compact real center and has no nontrivial rational character.
\item $J$ preserves no nonzero totally $B$-isotropic subspace of $\lieg_\R$ in the adjoint representation.
\item If $J\ne G$, its Lie algebra is not an ideal in $\lieg$.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} There is a $t_\theta\in T(\R)$ inducing $\theta_b$, so
$\mathfrak j_\R=\Lie J_\R$ is $\theta_b$-stable.
The adjoint of $\ad X$ for the positive form
$-B(\cdot,\theta_b\cdot)$ is $-\ad(\theta_b X)$ by invariance
of $B$. After complexification the same assertion with complex
conjugation gives invariant orthogonal complements, hence complete
reducibility. The adjoint representation of $G$ has finite kernel,
so the unipotent radical of $J$ is trivial. The center of $J$
commutes with $t_\theta$ and therefore lies in the inverse image
of the compact fixed point group of the Cartan involution in the
adjoint group. A rational character vanishes multiplicatively on the derived
group and factors through a torus isogenous to the connected center.
A continuous homomorphism from a compact connected real torus to
$\R_{>0}$ is trivial. Real identity components are Zariski dense,
so the algebraic character is trivial.

\pfpart{ii} If $U$ is $J$-invariant, it contains $\theta_b u$ for every $u\in U$.
A nonzero $u$ satisfies $B(u,\theta_b u)<0$, excluding total isotropy.

\pfpart{iii} Finally, a proper rational ideal is a sum of only some of the
rational simple ideals. This would force trivial projection of
$T$ to an omitted factor. This last check is over $\Q$, even if a
real simple factor is compact.
\end{proof}

Let $\pi_L:L^\scv\to L$ be the simply connected cover of the derived
group followed by inclusion. With all quotient measures normalized,
put
\begin{equation}\label{law}
 \nu_L(f)=\int_D\int_{[L^\scv]} f(\pi_L(h)t b_\infty)\,dh\,dt .
\end{equation}

Here $D$ is a coset of $[T]^m$ and $\mu_L$ denotes the corresponding
law of $[\ell]=[\pi_L(h)t]$ on $[L]$, initially using a measurable
section of $T(\A)\to[T]$.

\subsection{The height and the fixed lattice}
For $\mathfrak l=\Lie L$ take a primitive integral generator
$w_L$ of $\bigwedge^{\dim L}\mathfrak l$ in $\W_\Z$, up to sign.
Write
\[
 \|v\|_b=\|\rho(b_\infty^{-1})v\|,\quad
 X=X_L=2+\|w_L\|_b,\qquad \Lambda=\log\log X.
\]

\begin{lem}[Comparison laws and the lower bound for height]\label{lawheight}\leavevmode
\begin{parts}
\item The probability $\mu_L$ is independent of the chosen section,
and its image by $[\ell]\mapsto[\ell b_\infty]$ is $\nu_L$.
At the two endpoints one gets $\nu_T$ and $m_G$.
\item The generator $w_L$ is $L$-fixed. If $L\ne G$ then $X_L\ge 2+\Delta$.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} All adelic groups here are second countable. A measurable
section for the discrete left action may be obtained from countably many
open sets with disjoint rational translates by using the first available
chart. The adelic quotient of the reductive group $L$ has finite
volume by Borel \cite[Theorem~5.8]{Borel}, since
it has no nontrivial rational characters by Lemma~\ref{cartan}(i).
The cover of its derived group is semisimple, so its adelic quotient
also has finite volume. Replacing a representative $t$ by $\tau t$,
$\tau\in T(\Q)$, changes the inner variable by the lift of conjugation
by $\tau^{-1}$ to $L^\scv$. This is an automorphism over $\Q$, preserving
normalized quotient measure by uniqueness. This argument applies to
each bounded test on $[L]$ and proves independence of the law.
Right translation gives \eqref{law}. For $L=T$ the derived cover is
trivial. For $L=G$ the cover is $G$ itself and right translation by
$t b_\infty$ preserves Haar probability.

\pfpart{ii} The determinant of the adjoint action on $\Lie L$ is an
algebraic character, hence one. Thus $L$ fixes $w_L$.
For $L\ne G$, the line of $w_L$ determines $\mathfrak l$, which cannot
be an ideal by Lemma~\ref{cartan}. Hence $w_L\notin\W^G$.
The generator is integral, so it is admissible in \eqref{delta}.
\end{proof}

\subsection{Choosing scales by the domain dimension}
For $u\in\R$ write $J(u)$ for the identity component of the
pointwise stabilizer of the vectors of $\cL=\W_\Z\cap\W^L$ of
$\|\cdot\|_b$-norm at most $\exp(e^u)$. Each such set is finite.
The groups are connected, rational, contain $L$ and decrease with
$u$. For all sufficiently large $X$ put
\begin{equation}\label{scales}
 a_*=\left(\frac{\Lambda}{2\log\Lambda}\right)^{1/\nS},
 \qquad\eta=a_*/2,\qquad
 u_i=a_*^i\log\Lambda\quad(0\le i\le\nS).
\end{equation}
Thus $u_{\nS}=\Lambda/2$ and $2u_i<u_{i+1}$.

\begin{lem}[{\hyperref[scaleproof]{Stabilization on the derived group}}]\label{heightgap}
Suppose $L\ne G$ is a comparison group as in \eqref{comparison}
with no compact rational simple ideal in its derived Lie algebra.
Suppose $X$ is sufficiently large.
\begin{parts}
\item There is $0\le i<\nS$ for which the following holds.
Put $U=e^{2u_i}$ and $\Xi=u_{i+1}$. Choose a maximal linearly
independent subset $v_1,\ldots,v_a$ of the vectors defining
$J(2u_i)$. Write
\begin{equation}\label{H}
 \widehat H=\Stab_G(v_1,\ldots,v_a),\qquad
 H=\widehat H^\circ=J(2u_i),\qquad L'=T H^\der .
\end{equation}
Then $H^\der\subseteq J(u_{i+1})$ and
\begin{equation}\label{gap}
 \begin{gathered}
   \Lambda\le U,\qquad \Xi=\eta\log U\le\Lambda/2,\qquad
   \|v_j\|_b\le e^U,\\
   v\in\cL,\quad \|v\|_b\le\exp(e^\Xi)
     \quad\Longrightarrow\quad v\in\W^{H^\der}.
 \end{gathered}
\end{equation}
\item We have $L\subseteq L'\subseteq H$, $(L')^\der=H^\der$
and $L'=T(L')^\der$. Every rational simple ideal of
$\Lie (L')^\der$ has a noncompact real factor.
\end{parts}
\end{lem}

The proof is given in Section~\ref{gapargument}. It controls the
derived group at the larger scale. We will use this precise conclusion
in the proof of escape from cosets.

\begin{prop}[{\hyperref[comparisonproof]{One step of comparison}}]\label{step}
For $L\ne G$ and all sufficiently large $X=X_L$, define $L'$
by Lemma~\ref{heightgap}. Keep $G$, the representations, lattices,
level, power and list of geometric torus types fixed. Uniformly in
the remaining data the following hold.
\begin{parts}
\item $\dim L'>\dim L$.
\item For each smooth compactly supported $f$ on $[G]/K(N)$,
\[
 |\nu_L(f)-\nu_{L'}(f)|\ll_f
 \left(\frac{\log(\Lambda+U)}{\Xi}\right)^{1/2}\ll\eta^{-1/2}.
\]
\end{parts}
\end{prop}

We prove Proposition~\ref{step} in Subsection~\ref{comparisonproof}.
The direction of induction deserves care. The height $X_{L'}$ will
be much smaller than $X_L$. At any proper step, however,
Lemma~\ref{lawheight}(ii) gives the same lower bound $2+\Delta$ from
the original torus. All thresholds will be compared with this bound.
The next two sections use a provisional stabilizer
$H=J(u)$, with $U=e^u$ and $\log\Lambda\le u\le\Lambda/2$,
defined by a maximal independent subset as in \eqref{H}.
In particular $U=o(\log X)$. The constructions for $L$ alone
and the transport of fixed tensors are independent of this choice.
They do not use the conclusion of Lemma~\ref{heightgap}.

\section{Split models and integral markings}\label{models}
A rational subspace has height at most $Z$ if it has a basis over $\Q$
of integral vectors with entries of absolute value at most $Z$. For a
rational matrix bound a common denominator and all numerators. For
algebraic data of bounded degree use an integer denominator and integral
numerators bounded at every embedding. Assume $Z\ge2$.

\begin{lem}[Height calculus in bounded dimension]\label{minors}\leavevmode
\begin{parts}
\item Kernels and images of rational matrices of height $\le Z$
have height at most $Z^{O(1)}$.
\item A rational plane with a nonzero
integral exterior generator of size at most $Z$ has height
$Z^{O(1)}$.
\item Conversely an integral basis over $\Q$ of size $\le Z$
gives a primitive exterior generator of size $Z^{O(1)}$.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} Clear the common denominator. Select a maximal nonsingular minor
of order $r$. Its determinant and every minor of that order are bounded
by $r!Z^r$. For each free variable solve the pivot equations with this
variable one and the other free variables zero. Multiply by the pivot
determinant to obtain an integral basis over $\Q$ by Cramer's rule.
The image is spanned by the pivot columns. When $r=0$ the two spaces
are respectively the whole space and zero.

\pfpart{ii} For a decomposable
generator $v$ use (i) for $x\mapsto x\wedge v$. In a basis
adapted to the plane, the wedge vanishes exactly when all coordinates
transverse to the plane vanish. The matrix entries are signed coordinates
of $v$, so the hypothesis of (i) holds.

\pfpart{iii} Take the wedge of the given basis, whose coordinates are minors,
then divide by the common divisor of the coordinates.
\end{proof}

\subsection{Finiteness of the geometric types}

\begin{lem}[Finite models and spreading out]\label{finite}\leavevmode
\begin{parts}
\item The triples $T\subseteq L\subseteq H$, and also the pairs
$T\subseteq L$ with only \eqref{comparison} imposed, have finitely many
simultaneous $G(\Qb)$-conjugacy classes.
\item Over a fixed number field the representatives have split models
away from finitely many primes with nested maximal tori, closed
embeddings and the central isogenies of the derived covers finite
\'etale onto the derived groups.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} Work over $\Qb$. We first bound the possible tori,
then the embeddings of the derived groups. Fix a maximal torus $A$
of $G$ and a weight basis of $V$ for $A$. After a single conjugation
we can arrange
\[
                    T\subseteq A_L\subseteq A_H\subseteq A
\]
with $A_L,A_H$ maximal tori of $L,H$ respectively. The identity
component of $A\cap\widehat H$ equals $A_H$, since it is a torus
in $H$ containing $A_H$. If we decompose the defining vectors of
$\widehat H$ into $A$-weight components in $\W$, an element of $A$
fixes them all precisely when every weight occurring with a nonzero
component takes value one on it. There are finitely many subsets of
the weight set, hence finitely many choices for $A_H$.

By Lemma~\ref{recip}(i) there are finitely many possibilities for
$T$ up to $G$-conjugacy. Within $A$ each such class is a single
Weyl orbit. Indeed, if $gT_1g^{-1}=T_2$ for $T_1,T_2\subseteq A$,
then $gAg^{-1}$ and $A$ are maximal tori of $C_G(T_2)^\circ$.
Conjugating the first to the second inside this centralizer replaces
$g$ by an element of the normalizer of $A$ with the same effect
on $T_1$.

For $J=L,H$ let $A'_J=(A_J\cap J^\der)^\circ$. The coroots of
$J$ span $X_*(A'_J)_\Q$. Each coroot comes from a root
$\SL_2$ and its integer weights on $V$ have absolute value at most
$d_V-1$, by the dimensions of the irreducible $\SL_2$-summands.
The list of weights of $A$ on $V$ separates cocharacters of $A$.
Thus there are only finitely many possible coroots in $X_*(A)$.
A connected subtorus is determined by its rational cocharacter
space, so this bounds the choices of $A'_J$. By \eqref{comparison},
$T$ maps onto $L/L^\der$. It follows that $A_L=T A'_L$,
since the product is a subtorus of $A_L$ of the same dimension.

The connected center $Z_J=Z(J)^\circ$ is determined by $A_J$
and $A'_J$. On $X_*(A_J)_\Q$ the trace pairing in $V$ is
\[
 (\lambda,\mu)\longmapsto
 \sum_\chi (\dim V_\chi)
        \langle\chi,\lambda\rangle\langle\chi,\mu\rangle ,
\]
where $V_\chi$ are the $A_J$-weight spaces. It is positive definite
by faithfulness. Central elements pair trivially with brackets by
cyclicity of trace. Since $Z_J A'_J=A_J$ with finite intersection
of the two factors, $X_*(Z_J)_\Q$ is exactly the orthogonal
complement of $X_*(A'_J)_\Q$.

\step{Rigidity of the embeddings}
Let $C_0$ be a fixed connected algebraic group with Lie algebra
$\mathfrak d$, and $\mathfrak s$ a fixed semisimple Lie algebra.
The bracket equations cut out an affine variety $\mathcal M$ of
Lie homomorphisms $\varphi:\mathfrak s\to\mathfrak d$.
For $x\in\mathfrak s$ let $x$ act on $\mathfrak d$ by
$[\varphi(x),\cdot]$. Linearizing the equations at $\varphi$ shows
that a tangent vector $f$ satisfies
\[
             f([x,y])=x f(y)-y f(x).
\]
The tangent space to the $C_0$-orbit consists of the maps
$x\mapsto x v$ for $v\in\mathfrak d$, by differentiating conjugation.
To see that every cocycle has this form, extend scalars to $\C$.
Take a compact real form of the source Lie algebra and an
orthonormal basis $(e_i)$ for the negative Killing form there.
Averaging over the simply connected compact group gives an invariant
Hermitian metric on the module. On the trivial summands a cocycle
vanishes because the source is perfect. On the orthogonal complement
$C=-\sum_i e_i^2$ commutes with the action and is invertible, since
$\langle Cv,v\rangle=\sum_i\|e_iv\|^2$. For a cocycle $f$ put
$w=-\sum_i e_i f(e_i)$. The cocycle identity gives
\[
 xw=Cf(x)-\sum_i\big([x,e_i]f(e_i)+e_i f([x,e_i])\big)=Cf(x),
\]
where the two sums cancel by skew symmetry of $\ad x$ in this
basis for $x$ in the compact form, and then by complex linearity.
Thus $f(x)=x(C^{-1}w)$ on the complement of the trivial summands.
The linear system for $v$ is defined over $\Qb$, so solvability
descends to $\Qb$.

Let $\mathcal O$ be the orbit of $\varphi$. Orbits are smooth
and locally closed in characteristic zero. We have shown that
\[
 \dim\mathcal O\le\dim_\varphi\mathcal M
       \le\dim T_\varphi\mathcal M=\dim T_\varphi\mathcal O
       =\dim\mathcal O .
\]
Hence $\varphi$ is smooth on $\mathcal M$ and lies on a unique
irreducible component. The closure of $\mathcal O$ is that component
by equality of dimensions. Local closedness now makes $\mathcal O$
open near $\varphi$. This applies at every point of every orbit,
so the orbits form a disjoint open cover. Quasi-compactness gives
finitely many orbits.

\step{Simultaneous conjugacy}
There are finitely many semisimple Lie algebra types of dimension
at most $d_G$, by the classification of root systems. For each
possible $Z_H$, apply the preceding argument with
the connected centralizer
$C_0=C_G(Z_H)^\circ$ to the inclusion of $\Lie(H^\der)$.
The conjugations fix $Z_H$, so they leave only finitely many
possibilities for $\Lie H$ and hence for the connected group $H$.
Here two connected subgroups with the same Lie algebra coincide
because their intersection has full dimension in each.

With $H$ now fixed, conjugate $A_L$ into a chosen maximal torus
of $H$ by an element of $H$. Extend that torus to a maximal torus
of $G$. The weight and coroot arguments in this torus again give
finitely many possibilities for $Z_L$. Apply rigidity with
$C_0=C_H(Z_L)^\circ$ to $\Lie(L^\der)$. These conjugations preserve
$H$ and fix $Z_L$, so there are finitely many choices for $L$
inside this $H$. Finally move $T$ by $L$-conjugation into a fixed
maximal torus of $L$. Extending it to one of $G$ and using the
Weyl orbit argument gives finitely many choices for $T$ without
moving either larger group. For pairs start directly with $H=G$.

\pfpart{ii} Choose representatives with nested split maximal tori. Work over a
fixed number field containing the coefficients of these models, their
split isomorphisms, root homomorphisms and the maps of the simply connected
covers and adjoint groups. Take the split groups with the chosen
based root data over the ring of integers, using their split
Chevalley models. To see why the entire diagram extends, choose
finite presentations of the affine coordinate rings. Images of
generators, the relations among them and the identities for
multiplication, inversion and composition involve finitely many
coefficients and equalities. After localization they define the
same diagram over the base ring. For a closed immersion, express
each generator on the source as the image of a polynomial in the
target generators and clear its denominators too. For a central
isogeny, the algebra over the target in characteristic zero is
finite locally free of positive constant rank. Choose a finite
principal open cover trivializing this module. After further
localization the unit-ideal relation of the cover, the local bases,
the inverse changes of basis and the multiplication tables all
extend. The trace pairings are perfect in characteristic zero
because the isogeny is separable. Extending the inverses of their
determinants on these opens makes the extended maps finite
\'etale. The positive ranks give surjectivity, and the commutator
identity on the kernel gives centrality. We may also invert all
kernel orders. The split models are smooth, and the finite list of
diagrams requires the exclusion of only finitely many rational primes.
When we identify just $L\subseteq H$ with a model at a varying
prime, the position of $T$ can still vary.
\end{proof}

\begin{lem}[Marked models and split primes]\label{primes}
Suppose a rationally marked pair $L\subseteq H$ has Lie algebras
of heights at most $e^Y$ with $Y\ge2$. The following assertions also
apply to a single group and use no height bound for $T$.
\begin{parts}
\item There is a conjugator in $G$ to a fixed model over a normal
field of bounded degree and discriminant $\le\exp(O(Y))$. Both the
conjugator and its inverse are integral away from the prime divisors
of a positive integer $\le\exp(O(Y))$.
\item For a sufficiently large fixed $C$, all large $Y$ and each
$P\ge(CY)^8$ there are $\gg P/\log P$ completely split primes
in $(P,2P)$ avoiding these exceptions and $N$.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} Impose the fixed polynomial equations of $G\subseteq\SL(V)$ and
inclusions of conjugated Lie algebras of the
same dimensions. This is a system of polynomial equations of bounded
number and degree with coefficients of bounded degree and height
$\exp(O(Y))$. Lemma~\ref{finite} gives a solution over $\Qb$.

To control its height first treat all coefficients as parameters.
Constructibility gives fixed Boolean combinations of polynomial conditions
for projections to the parameters and any initial set of variables.
Specialize and choose one coordinate at a time with a completion.
A cofinite one-variable fiber misses boundedly many points and hence
contains a bounded integer. In a finite fiber take a root of a nonzero
polynomial of bounded degree. Root bounds at every embedding and clearing
denominators by the norm of the leading coefficient preserve the claimed
bounds at each step. Adjoin all conjugates of the resulting entries and
the fixed field of models. Bounded products of integral generators span
the field. A basis selected among them gives the discriminant bound.
In the finite-fiber step one selects a root lying in the specified
constructible fiber. Such a root exists because at a point outside
all the nonzero polynomials' zero sets the Boolean condition would
be constant on a cofinite set. Degrees remain bounded since the
number of choices is the fixed number of matrix coordinates.
For the discriminant, powers below the individual degrees suffice
to span. The square of the determinant of the embedding matrix
of a selected integral basis over $\Q$ is a nonzero multiple of
the field discriminant. Cofactors bound the inverse conjugator
since the determinant in $V$ equals one. Include the denominators,
the fixed excluded primes and the ramified primes in the exceptional
integer.

\pfpart{ii} The degree $n$ is bounded and $\log|d_F|=O(Y)$.
Choose $C$ with $8192(n+\log|d_F|)\le CY$ and apply
Lemma~\ref{split}.
The product of excluded primes has logarithm $O(Y)$, so at most
$O(Y/\log P)$ primes in the interval are lost. The fraction lost
is $O(Y/P)=o(1)$ uniformly in the stated range.
\end{proof}

\begin{lem}[Uniform lifting from the connected center]\label{lift}
For $Z_L=Z(L)^\circ$ there is a fixed integer $a_0\ge1$ such
that at each place $q$ and for all $z\in Z_L(\Q_q)$,
\[
 z^{a_0}\in \pi_L(L^\scv(\Q_q))\,T(\Q_q)^m .
\]
This holds even when $T$ is nonsplit at $q$.
\end{lem}
\begin{proof}
The map $T\to L/L^\der$
is onto, so the map from $Z_L$ to the same quotient lifts to $T$ after
a bounded power over $\Q$. Use a right inverse on rational cocharacters
and average over Galois. Only finitely many geometric lattice maps
arise by Lemma~\ref{finite}. Galois permutes the faithful weight lists
on $V$ for $T$ and $Z_L$, and the action on $L/L^\der$ follows from
the central isogeny. Clear denominators and multiply further by $m$.
This produces a lift through an $m$-th power on $T$. The ratio of the
power map on $Z_L$ to this lift is a homomorphism to $L^\der$, since
$Z_L$ is central. After another bounded power it lifts to $L^\scv$,
by taking the identity component of the pullback of the central isogeny
and using its bounded degree.
More precisely, if $r_Z:Z_L\to T$ is the lift and
$z^a/r_Z(z)\in L^\der$, pull the cover back along this latter map.
On character lattices the isogeny of the identity component to $Z_L$
has cokernel of bounded order $b$. Multiplication by $b$ on $Z_L$
therefore factors over $\Q$ through that component. Evaluating at a
local point gives $z^{ab}=\pi_L(h)\,r_Z(z)^b$. No surjectivity on
local points of a central isogeny is needed.
In this calculation $r_Z$ factors as the $m$-th power of a rational
homomorphism by the preceding multiplication. The finitely many
lattice maps and bounded Galois degrees permit one common multiple
of all $ab$, which gives $a_0$. Only elements of the connected
center enter this statement.
\end{proof}

\subsection{Integral representatives}

\begin{prop}[Measurable reduced representatives]\label{realrep}
Sample $[\ell]\in[L]$ according to $\mu_L$. Initially put
$x=[\ell b_\infty]$ with no additional finite frames.
\begin{parts}
\item There is a measurable choice of representative satisfying
\[
 g(x)=\delta_x\ell b_\infty,\qquad \delta_x\in G(\Q),\quad
 g_f(x)\in K(N).
\]
Its real component depends only on the real coset modulo $\Gamma(N)$
after imposing the finite condition.
\item Let $\lambda_i(x)$ be the successive minima of
$\Ad(g_\infty(x)^{-1})\lieg_\Z$ in the fixed Cartan metric, and
$j(x)$ the least nonnegative integer with
$\|g_\infty(x)^{\pm1}\|\le2^{j(x)}$ on $V_\R$.
This choice can be made so that
\begin{equation}\label{cuspheight}
 2^{j(x)}\ll (1+\lambda_1(x)^{-1})^{O(1)} .
\end{equation}
\end{parts}
\end{prop}
\begin{proof}
\pfpart{i} The map from $[L]$ is injective since $G(\Q)\cap L(\A)=L(\Q)$.
The quotient spaces are locally compact and second countable and
the map is continuous. Its image is Borel and the inverse on this
image is Borel. Indeed
the domain and each open subset are countable unions of compact sets,
whose images are compact in the Hausdorff target.
By the density in Proposition~\ref{uniformization}(iii) one can
take the first element of a fixed enumeration of $G(\Q)$ imposing
$g_f\in K(N)$. Any two choices differ on the left by $\Gamma(N)$.
The two-sided real norm is proper on the matrix group since its
embedding is closed. Minimize this norm on each orbit, then choose
the lexicographically smallest real matrix among the finitely many
minimizers. The comparisons are countable Borel tests. Equality of
real matrices identifies the rational translating element, so this
also fixes the finite representative.

\pfpart{ii} The adjoint lattice is unchanged by these translates. To bound the
minimum, use Borel reduction theory in the form
stated by Orr \cite[Theorem~2.2]{OrrReduction}. There is a representative
\[
                            c\,u\,m'\,a'\,k'
\]
with $c$ in a fixed finite subset of $G(\Q)$, $u$ in a compact
subset of the real points of the unipotent radical $U_P$ of a
minimal rational parabolic, $m'$ in a compact subset of the real
centralizer of the split torus used for reduction, and $k'$ compact.
The element $a'$ belongs to the positive chamber truncated by fixed
lower bounds $\alpha(a')\ge c_0>0$ on all simple relative roots.
The torus in a Siegel triple is conjugate to a maximal rational
split torus of the parabolic by an element of $U_P(\R)$. Indeed one can
remove the centralizing Levi factor from a parabolic conjugator.
It acts on $U_P$-invariants through the same characters as the
rational split torus under this identification.

Let $B_1=\max(1,\max_\alpha\alpha(a'))$ over the simple roots.
The weights on $V$ are rational linear combinations of these roots
since $G$ is semisimple. Thus the two matrix norms are
$O(B_1^{O(1)})$. In rational rank zero, or if $B_1=1$, this suffices.
Otherwise take the highest positive relative root $\beta$ in the
irreducible component attaining the maximum. Its simple-root
coefficients there are all positive, so $\beta(a')\gg B_1$.
Its rational root space is fixed pointwise by $U_P$ since adding
any positive root does not give a root. Choose a fixed nonzero
rational vector $v$ in it, clearing denominators so
$\Ad(c)v\in\lieg_\Z$. There are finitely many choices of $c$ and
$\beta$. Under the inverse of the displayed representative this
vector $\Ad(c)v$ has length $O(B_1^{-1})$. Indeed $u$ fixes $v$, $m'$
preserves its weight space with bounded operator norm, and $a'$
acts there by $\beta(a')$. This proves \eqref{cuspheight}.
The argument also applies to nonreduced relative root systems.
\end{proof}

\begin{lem}[Transport of the fixed lattice]\label{marking}
Set $L_x=\delta_x L\delta_x^{-1}$ and $H_x=\delta_xH\delta_x^{-1}$.
\begin{parts}
\item The marking $\delta_x L(\Q)$ is well defined. On $L$-fixed
vectors, $\rho(\delta_x)$ gives a bijection of the integral fixed
lattices preserving primitivity and satisfying
\begin{equation}\label{lattice}
 v_x=\rho(\delta_x)v,\qquad
 \|v_x\|_{g_\infty(x)}=\|v\|_b,\qquad
 v_x\in\W_\Z\ \Longleftrightarrow\ v\in\W_\Z.
\end{equation}
\item The heights of $\Lie L_x$ and $\Lie H_x$ are at most
$\exp(O(j(x)+\log X))$ and $\exp(O(j(x)+U))$, respectively.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} Retain $\delta_x$ modulo right multiplication by $L(\Q)$. Replacing
$\ell$ by $\ell_0\ell$ for $\ell_0\in L(\Q)$ replaces $\delta_x$ by
$\delta_x\ell_0^{-1}$.
The equality at infinity results from $g_\infty=\delta_x\ell_\infty
b_\infty$ and $\ell_\infty v=v$ in the given representation.
For a finite frame $b_f\in K(N)$, initially $1$, the element
$g_f(x)b_f^{-1}=\delta_x\ell_f$ acts integrally with integral inverse.
Its action on an $L$-fixed $v$ agrees with $\rho(\delta_x)$.
Conversely, if $v_x$ is fixed by $L_x$, then
$\rho(\delta_x^{-1})v_x$ is $L$-fixed and
\[
 \rho(\delta_x^{-1})v_x
 =\rho((g_f(x)b_f^{-1})^{-1})v_x
 \in(\W_\Z\otimes\Zhat)\cap\W(\Q)=\W_\Z
\]
whenever $v_x$ is integral. The two inverse lattice maps commute with
division by an integer whenever the quotient is integral. This gives
primitivity in both directions.

\pfpart{ii} The norms of all matrices $\rho(g_\infty(x))$ under consideration
are bounded by $\exp(O(j(x)+1))$, by cofactors and exterior powers.
Apply (i) to $w_L$ and the $v_i$. The former cuts out $\Lie L_x$ by
wedging. The latter give the linear equations
$d\rho(Y)v_{i,x}=0$ inside $\lieg$ for $\Lie H_x$.
Use Lemma~\ref{minors} on both systems.
\end{proof}

\subsection{Simultaneous finite frames}

\begin{prop}[Simultaneous integral frames and invariant translations]\label{frames}
Suppose $x_0$ is a reference sample with $j(x_0)\le J$. Use
Lemma~\ref{primes} with $Y=C(1+J+\log X)$ to $L_{x_0}$ alone or
to the pair with $H_{x_0}$, since $U=o(\log X)$ in the provisional range.
At a finite set $S$ of resulting primes choose a place of the
splitting field above each $q$. Use the corresponding
$c_q\in G(\Z_q)$ sending the split models to the marked groups,
where $G(\Z_q)$ denotes the full lattice stabilizer in $G(\Q_q)$.
Although the matrices of the split models may depend on that choice,
their weights and integral root data are fixed outside the excluded
primes.
Write $g_q^{\,\mathrm{old}}$ for the original representative.
\begin{parts}
\item Right multiplication by $b_q=g_q^{\,\mathrm{old}}(x_0)^{-1}c_q$
at each indicated place preserves the real section and all rational
markings. The new $g_q(x)$ identify the local models with the groups
at $x$.
\item For $b=(b_\infty,b_f)$ with these frames and $\mu$ the law of
$[\ell b]$, the rotations coming from the integral points
$L^\scv(\Z_q)$ in the local model of the source preserve
$\mu$, the real section and the marking.
\item There is a common $m_0$
such that $a_q=\lambda(q)^{m_0}$ preserves $\mu$ for any cocharacter
in the split model torus of $L$.
\item For $y=xa_q$ there is a rational transition satisfying
\begin{equation}\label{transport}
 g(y)=\gamma g(x)a_q,\quad \gamma\in G(\Q),\quad
 \delta_y L(\Q)=\gamma\delta_x L(\Q).
\end{equation}

At every other prime $p'$ we have $g_{p'}(y)=\gamma g_{p'}(x)$
with this same $\gamma=g_\infty(y)g_\infty(x)^{-1}$.
Both directions of the transition on $V$ and $\lieg$ have denominators
dividing $q^{b_*}$ if $b_*$ bounds the absolute exponents of $a_q$
on those spaces.
\end{parts}
\end{prop}
\begin{proof}
\pfpart{i} Insert on the right the matrices
\[
 b_q=g_q^{\,\mathrm{old}}(x_0)^{-1}c_q,\qquad q\in S,
\]
and let $b$ have these components,
one elsewhere at finite places and $b_\infty$ at infinity. From now on
use $b$ in $g(x)$. To see that this does not change the section, let
$k_f\in K(N)$ and let $u=(u_\infty,u_f)$ be any representative. Then
\[
 \{\delta\in G(\Q):\delta u_fk_f\in K(N)\}
    =\{\delta\in G(\Q):\delta u_f\in K(N)\}.
\]
Both the two-sided real norm and the rule breaking ties are unchanged
on this common set. Thus $g(xk_f)=g(x)k_f$ and the rational multiplier
is unchanged for the corresponding representatives. Here $b_q$
is indeed a level element. The selected prime does not divide $N$,
so the full integral compact at $q$ is $K(N)_q$.
In particular the choice of the reference sample and the event
$j\le J$ can be made before inserting any of the finite frames.
For either split model $\mathcal J$ and corresponding rational group
$J_1$ we have $b_q\mathcal J b_q^{-1}=J_1$ over $\Q_q$ since
$\ell_q(x_0)\in L(\Q_q)$ normalizes $J_1$. Thus
$g_q(x)\mathcal J g_q(x)^{-1}=\delta_xJ_1\delta_x^{-1}$ at every
sample. The frames belong to $G(\Z_q)$. Equation~\eqref{lattice}
persists since $g_f(x)b_f^{-1}$ is integral with integral inverse.

\pfpart{ii} Write $x=[\ell b]$ and use $\mu$ for this image of $\mu_L$ with
marking. A right translation $u$ with $bub^{-1}\in L(\A)$ acts by
$[\ell]\mapsto[\ell bub^{-1}]$. The law is invariant under images
from the simply connected cover of the derived group of the
local model of $L$ and under the central translations of Lemma~\ref{lift}. Indeed, before
inserting the frames, a product $\pi_L(h_1)t_1^m$ on the right is
absorbed by $h\mapsto h\,\mathrm{Int}(t)(h_1)$ and $t\mapsto tt_1^m$
in \eqref{law}. Here $\mathrm{Int}(t)$ lifts conjugation. Conditionally
on $t$ the first operation preserves Haar probability, while the second
preserves the coset probability. Returning to a section for $t$ conjugates
the Haar variable by a rational element of $T$.

For an integral rotation the same $\delta_x$ imposes the level and
keeps the real representative, so the rule of Proposition~\ref{realrep}
returns it unchanged.

\pfpart{iii} The isogeny $Z_L\times L^\scv\to L$ restricts
to an isogeny on the corresponding maximal tori. Its degree is
bounded by the geometric list. After taking this multiple, a
cocharacter $\lambda$ of the chosen split maximal torus of $L$
decomposes over the local field into the image of one on the cover
and one in $Z_L$. Apply Lemma~\ref{lift} to the latter after
transport by $b_q$. Thus for one sufficiently divisible $m_0$,
uniform over the list, we have invariance by
$a_q=\lambda(q)^{m_0}$ supported at $q$.

\pfpart{iv} Choose the representative $\ell_y=\ell b a_q b^{-1}\in L(\A)$.
With this representative $\gamma=\delta_y\delta_x^{-1}$ gives the
two asserted relations. A change of $\ell_y$ by $L(\Q)$ preserves
the relation between markings. At infinity and at every prime
$p'\ne q$, the element $a_q$ has component one. Taking these
components gives the formulas in (iv). At $p'\ne q$ the two finite
representatives are integral with integral inverses.
At $q$ one has $\gamma=g_q(y)a_q^{-1}g_q(x)^{-1}$. The weight
decompositions for a split integral torus are direct sums of the
weight lattices. Applying the displayed identity and its inverse
on either lattice proves the two denominator bounds.
\end{proof}

\begin{lem}[Coarse markings and transporters]\label{coarse}
For a pair take $M_x=\delta_x H(\Q)$ and denote the corresponding
group by $H(M_x)=H_x$.
\begin{parts}
\item On $j(x)\le R$ the number of distinct markings $M_x$ is
$\le\exp(O(1+U+R))$.
\item For fixed input and output markings all transitions lie in a
single transporter $H_y(\Q)s=sH_x(\Q)$.
\item For each fixed $M_x$ one can choose a reference $c(q,M_x)$
such that $c(q,M_x)^{-1}g_q(x)$ belongs to the integral model of $H$.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} On $j(x)\le R$ it has at most $\exp(O(1+U+R))$ values. Indeed the
$v_{i,x}$ are integral of this size and determine $\delta_x$ modulo
$\widehat H(\Q)$. The number of geometric components is bounded by
B\'ezout on the stabilizer equations.
Indeed, equal transported tuples imply that the ratio of the two
rational representatives lies in $\widehat H(\Q)$. This gives at
most $|\pi_0(\widehat H)(\Qb)|$ possible markings $\delta_x H(\Q)$ for one
tuple. Each integral entry has at most $\exp(O(1+U+R))$ choices and
the number of entries is fixed.

\pfpart{ii} Choose representatives $\delta,\delta'$ of the markings.
By \eqref{transport} all admissible transitions belong to
$\delta'H(\Q)\delta^{-1}$. If $s$ is any such transition this set
is $H_y(\Q)s=sH_x(\Q)$ by multiplication on the two sides.

\pfpart{iii} For any fixed $M_x$ the frames $g_q(x)$ belong to one left coset of
the model group. Choosing $c(q,M_x)$ among them gives
$c(q,M_x)^{-1}g_q(x)\in H(\Z_q)$ in model coordinates. The rational
markings differ on the right by $H(\Q)$ and $\ell\in L(\A)$.
Integrality follows from the closed model embedding.
\end{proof}

\section{Weights and the cusp}\label{weights}

Use $V$, the adjoint representation and their exterior powers
with lattices induced by $V_\Z$ and $\lieg_\Z$. At $q$ use the
maximum norm in a lattice basis, $|q|_q=q^{-1}$. Integral automorphisms
are isometries. A central weight in this section means a character of the \emph{connected}
center, over an algebraic closure.

\begin{lem}[Choice of a cocharacter]\label{directions}
For each split model a cocharacter $\lambda$ of the chosen
maximal torus of $L$ may be fixed such that
\begin{parts}
\item every nonzero weight on the indicated representations has nonzero
pairing with $\lambda$, and every nonzero central weight pairs nontrivially
with the rational projection of $\lambda$ to $Z(L)^\circ$,
\item all exponents of the resulting $a_q$ on $V$ and $\lieg$ are
uniformly bounded and the decompositions into weight lattices are direct.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} Tensor the cocharacter isogeny from the connected center and the
derived maximal torus with $\Q$. Projection onto the central component
is surjective, so each required nonvanishing excludes a proper rational
hyperplane. The product of the associated linear forms is a nonzero
polynomial. It cannot vanish on the entire integer lattice by induction
on the number of coordinates. Choose one point where it is nonzero.

\pfpart{ii} Only finitely many models and finitely many weights on each occur,
so taking the maximum after multiplication by the common $m_0$ in
Proposition~\ref{frames} gives $b_*$. A representation of a split
integral torus is graded by the character lattice, by comparing
coefficients of Laurent monomials in its coaction. The distinct summands
form a direct sum even after reduction.
\end{proof}

\begin{lem}[Estimates at both endpoints]\label{endpoints}
Choose $q$ uniformly from a set $\mathcal S$ of $\gg P/\log P$ primes
in $[P,2P]$ carrying the indicated split models, independently of $x$.
Include them in $S$ and use \eqref{transport}.
Fix, before sampling $q$, two measurable rules $v_+(x)$ and $v_-(y)$.
Each returns a primitive integral vector in a fixed representation
above. At either endpoint $u$ the only permitted arguments are
$g_\infty(u)$ and $\delta_u L(\Q)$ of Lemma~\ref{marking}, which also
determine the coarser marking $\delta_u H(\Q)$. The rule is independent
of the choice of a representative $\ell$ of the class in $[L]$.
It has no access to the selected prime or to the finite frame there. Put
$E=(1+J+J'+\log X)/|\mathcal S|+P^{-1}$.
\begin{parts}
\item On $j(x)\le J$ and $\log|v_+(x)|\le J'$, outside an event of
joint probability $O(E)$ one has $\|\rho(\gamma)v_+(x)\|_q\ge1$,
strictly unless $L_x$ fixes $v_+(x)$.
\item On $j(y)\le J$ and $\log|v_-(y)|\le J'$, outside an event of
joint probability $O(E)$ one has $\|\rho(\gamma^{-1})v_-(y)\|_q\ge1$,
strictly unless $L_y$ fixes $v_-(y)$.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} Write $v=v_+(x)$.

Write $v'=\rho(g_q(x)^{-1})v$. The factors $g_q(y)$ and
$g_q(x)$ in $\gamma=g_q(y)a_q^{-1}g_q(x)^{-1}$ preserve the
lattice and the norm. In particular $v'$ is primitive at $q$.
If $L_x$ fixes $v$ then the model $L$ fixes $v'$ by
Proposition~\ref{frames}(i), so $\|\rho(\gamma)v\|_q=1$.
Otherwise use the integral direct sum of Lemma~\ref{directions}.
It suffices to find a component of $v'$ nonzero modulo $q$ and
of positive pairing $d$ with $\lambda$. On that component
$\rho(a_q^{-1})$ acts by $q^{-m_0d}$, so the norm of the full
image is at least $q^{m_0d}$. The direct sum precludes cancellation.

The Lie algebra of the connected center of $L_x$ has height
$\exp(O(1+J+\log X))$ by \eqref{lattice} and linear equations.
Choose integral spanning vectors with this height bound.
A bounded integer combination separates the distinct central weights.
Indeed the product of the pairwise weight differences, evaluated on
a variable combination, is a nonzero polynomial of degree at most the
number of pairs. A polynomial of total degree $d$ vanishing on the
whole grid $\{0,\ldots,d\}^r$ is zero by successive univariate
interpolation. This gives a bound independent of the weights' coordinates. For
the matrix $A$ of its infinitesimal action, take the projectors
\[
 e_\alpha=\prod_{\beta\ne\alpha}\frac{A-\beta}{\alpha-\beta}
\]
over the distinct eigenvalues. Use only the identity for a trivial
center. Clearing a common denominator, entries at every embedding
and the denominator are bounded by $\exp(O(1+J+\log X))$.
A nonzero projection of $v$ has a nonzero cleared coordinate whose
absolute field norm has logarithm $O(1+J+J'+\log X)$ since the normal closure
has bounded degree. Excluding at most this many primes preserves all
nonzero projections in reduction, and also avoids denominators and
nonzero eigenvalue differences. In the integral frame these are the
central weight projectors in some order.

To justify compatibility of these projectors with the integral
models, take the infinitesimal element defining $A$ integral
in the marked central Lie algebra. Conjugation by $g_q(x)^{-1}$
takes it into the integral model at $q$, by saturation. The
eigenvalues of distinct central weight spaces remain distinct
modulo $q$ after the exclusions. The polynomial projectors are
therefore exactly the reductions of the central weight summands,
in some order. The exceptional set is chosen from the rational
marking before using the local frame.

If a nontrivial weight of $Z(L_x)^\circ$ occurs in $v$,
its negative also occurs by complex conjugation and compactness
of $Z(L_x)^\circ(\R)$. Take one
with positive central pairing in the frame at $q$. For any full weight
in this reduced component, the mean of the pairings over its derived
Weyl orbit is its positive central pairing. Some rotation by the simply
connected cover thus gives a nonzero positive projection modulo $q$.

If $Z(L_x)^\circ$ fixes $v$, then $L_x^\der$ does not,
since $L_x=Z(L_x)^\circ L_x^\der$ and we have excluded $L_x$-invariance.
The component group of the center plays no role. A small integral
generator of $\Lie(L_x^\der)$ acts nontrivially. This persists outside
$O(1+J+J'+\log X)$ primes. In the integral frame the derived Lie
lattice is saturated by the smooth closed model embedding. Some
translate over $\overline{\F}_q$ has a nonzero derived weight.
Otherwise all conjugates of the derived maximal torus fix the reduction,
contradicting the nonzero infinitesimal action since these conjugates
generate the connected semisimple group. In detail, vectors supported
only at the zero weight are fixed by the algebraic torus. If every
translate had that property, all conjugates of the torus would fix
the original vector. Their generated closed subgroup contains the
root groups by commuting torus elements with root elements. Thus
the whole group would fix the reduction, forcing every element
of its Lie algebra to annihilate it. The Weyl average is zero,
and the choice of $\lambda$ ensures a strictly positive pairing somewhere
on this orbit.

For example, the distinction between the center and its identity
component already occurs for the block diagonal
$\SL_2\times\SL_2\subset\Sp_4$ on an orthogonal sum of two symplectic
planes. In symplectic bases with identical forms the matrix
\[
  X_0=\begin{pmatrix}0&I_2\\-I_2&0\end{pmatrix}
\]
belongs to $\Lie\Sp_4$ since it is skew and commutes with the
matrix of the alternating form. The connected center is trivial,
but conjugation by $\diag(-I_2,I_2)$ sends $X_0$ to $-X_0$.
The bracket with $\diag(1,-1,0,0)$ has nonzero upper right block.
Thus this vector belongs to the derived-action case just treated.

Returning to the general argument, simultaneous vanishing of the positive projections after a variable
rotation defines a proper closed subset of bounded degree in the split
simply connected group. Its fraction of rational points is $O_G(1/q)$.
On the big cell use root coordinates and torus parameters and clear
monomial denominators. At least one resulting polynomial is nonzero,
so the polynomial zero bound applies. Other Bruhat cells have total
proportion $O_G(1/q)$ by dimension. For the trivial group the exceptional
set is empty.

Average over an independent integral rotation at the selected $q$,
uniform modulo $q$ by smooth lifting. This preserves the joint law,
the real section, the marking and $v$. Indeed, using the representative
$\ell b r b^{-1}$ of the rotated point, the same $\delta_x$ gives
the selected real matrix and satisfies the finite level conditions.
Changing this representative only multiplies $\delta_x$ on the right
by an element of $L(\Q)$. The exceptional set $E(x)$ of
primes from integral norms depends on these unchanged data. For clarity, let $r$ have Haar probability in this rotation group
and denote the bad event, including the size restrictions, by
$\mathcal E(x,q)$. Only $q$ determines the rotation group. Since the
input distribution is preserved for each $q$,
\[
 \Prob(\mathcal E)
 =\E_x\frac{1}{|\mathcal S|}\sum_{q\in\mathcal S}
      \int \one_{\mathcal E(xr,q)}\,dr
 \ll \frac{1+J+J'+\log X}{|\mathcal S|}+P^{-1}.
\]
Here the bound on $|E(x)|$ is needed only in the specified range, which
is unchanged by $r$. The rotated endpoint is recomputed after rotating
the input. In particular the estimate does not condition on a prescribed
output.

\pfpart{ii} For measurable $A$ and $q_0\in\mathcal S$ we have
$\Prob(y\in A,q=q_0)=\mu(A)/|\mathcal S|$ by invariance. The reverse
transition has rational matrix $\gamma^{-1}$ and direction $-\lambda$.
The estimate at $y$ thus follows with a fresh rotation at that end.
A union bound suffices for simultaneous use.
\end{proof}

\begin{lem}[A summable cusp bound]\label{cusp}
For some fixed $C_1$ we have
$\mu\{j(x)>C_1\Lambda\}\ll(\log X)^{-3}$.
\end{lem}
\begin{proof}
On a shell $J\le j(x)<2J$ with $J\ge C_1\Lambda$ take
$P=(C(1+\log X+J))^{128}$. If the shell is nonempty, use one sample in it
as reference for $L$ alone in Section~\ref{models}. At this sample
$j(x)<2J$, so the marked group has log height $O(1+\log X+J)$.
Lemma~\ref{primes}(ii) applies since $128>8$.
We use the larger exponent here to make both endpoint errors
$O((1+\log X+J)^{-4})$. These auxiliary
places leave the marking and real section unchanged. In the real
adjoint coordinates at $x$, put
$\mathcal L_x^*=\Ad(g_\infty(x)^{-1})\lieg_\Z$.
The new lattice is
$\Ad(g_\infty(x)^{-1})\Ad(\gamma^{-1})\lieg_\Z$.
It contains $q^{b_*}\mathcal L_x^*$ and is contained in
$q^{-b_*}\mathcal L_x^*$ by \eqref{transport}, using the adjoint
weights in the choice of $b_*\ge1$. Put $l=\lfloor d_G/2\rfloor$.
Suppose for some $1\le i\le l$ that
\[
                  \lambda_{i+1}(x)>(2P)^{2b_*}\lambda_i(x).
\]
The shortest $i$ independent vectors span the same unique subspace
at both ends in real adjoint coordinates. Indeed the new $i$-th minimum is
at most $q^{b_*}\lambda_i(x)$, and any new vector outside this span
has length at least $q^{-b_*}\lambda_{i+1}(x)$.
This last bound is strictly larger than $q^{b_*}\lambda_i(x)$.
Consequently the gap persists at $y$ in the sense
$\lambda_i(y)<\lambda_{i+1}(y)$, which is exactly what makes a
selection rule using $y$ alone possible.

Take, independently at each endpoint, primitive generators $u_x,u_y$
of the exterior lines of the first $i$-dimensional spans in their
respective integral markings. Define them for all $i$ with unique span
and use a fixed primitive vector for any other $i$. The signs can be
fixed by coordinates. Their sizes are $\exp(O(1+j))$ by bounding the
last minimum with a fixed lattice basis, applying the marking back,
and taking minors. The adjoint entries are polynomials of bounded
degree in faithful matrix entries. For $0\ne v\in\lieg_\Z$,
\[
 \|\Ad(g_\infty(x)^{-1})v\|
   \ge \|v\|/\|\Ad(g_\infty(x))\|_{\rm op}
   \gg 2^{-O(J)} .
\]
The second lattice inclusion gives
$\lambda_1(y)\ge q^{-b_*}\lambda_1(x)\gg q^{-b_*}2^{-O(J)}$.
Now \eqref{cuspheight} at $y$ gives $j(y)\ll 1+J+\log P$.
For a common span,
\[
              (\bigwedge^i\Ad(\gamma))u_x=c u_y,\qquad c\in\Q^\times .
\]

The products $\lambda_i(x)\lambda_{d_G+1-i}(x)$ are bounded below
by a fixed positive constant. Otherwise two sets of independent
short vectors with dimensions summing to $d_G+1$ would be mutually
orthogonal for $B$, by integrality up to a fixed denominator on
$\mathcal L_x^*$ and boundedness of $B$ for $(\, ,\, )_0$.
This contradicts nondegeneracy. To bound the paired products
above, we give the lattice argument. For a Euclidean lattice of
rank $d$ project orthogonally away from a shortest vector $v$.
It is primitive, so the projected lattice has covolume equal to
the original covolume divided by $\|v\|$. Each nonzero projected
vector lifts with component along $v$ of length at most $\|v\|/2$.
Its projected length is therefore at least $\sqrt{3}\|v\|/2$,
and its lift has length at most $2/\sqrt{3}$ times the projected
length. Lifting independent vectors and adjoining $v$ now gives
$\lambda_{j+1}\le(2/\sqrt{3})\lambda'_j$ for the projected minima
$\lambda'_j$. Induction from rank one bounds $\prod_j\lambda_j$
by a dimensional constant times the covolume. Here the covolume
is fixed. The product of the paired products is thus bounded above
and each pair is bounded below, giving the required upper bounds.

Since $i\le\lfloor d_G/2\rfloor$,
$\lambda_{d_G+1-i}\ge\lambda_{i+1}$. The upper paired bound
and the gap give
$(2P)^{2b_*}\lambda_i^2<\lambda_i\lambda_{i+1}\ll1$ at $x$. Hence the first span is
totally $B$-isotropic by integrality. Adjoint changes of coordinates
preserve this property. Lemma~\ref{cartan}, transported by each
rational marking, excludes invariance under $L_x$ or $L_y$ of the
respective exterior line. Thus Lemma~\ref{endpoints} would give
$|c|_q>1$ and $|c^{-1}|_q>1$ simultaneously outside probability
$O((\log X+J)^{-4})$, an impossibility.

If no such gap occurs, $\lambda_{l+1}(x)\le(2P)^{2lb_*}\lambda_1(x)$.
The middle paired product gives $\lambda_{l+1}(x)\gg1$ in both odd
and even dimension. Thus $j(x)\ll1+\log P$ by \eqref{cuspheight}.
As $\log P=O(1+\Lambda+\log(1+J))$, this is impossible on the shell
for $C_1$ sufficiently large. In the endpoint argument a union over
the bounded list of dimensions suffices. Agreement of the two spans
is used only after excluding the bad events at the individual ends.

For $J_0=C_1\Lambda$, the sum over shells is bounded by
\[
 \sum_{j\ge0}(\log X+2^j J_0)^{-4}
 \ll(1+\log\log X)(\log X)^{-4}\ll(\log X)^{-3}
\]
by splitting at $2^jJ_0=\log X$.
\end{proof}

\section{The increase of dimension and escape from cosets}\label{escape}
Let $R=C_1\Lambda$ and $\tau_R=\mu\{j>R\}$. Lemma~\ref{cusp}
gives a sample with $j\le R$. We first work with all the provisional
stabilizers from Section~\ref{descent}.

\subsection{Heights before the choice of scales}
\begin{lem}[Marked rational ideals and the central projection]\label{smallJ}
Let $J=J(u)$ for $\log\Lambda\le u\le\Lambda/2$ and $E_u=e^u$.
At every sample with $j(x)\le R$, write $J_x=\delta_xJ\delta_x^{-1}$
and $T_x=\delta_x T\delta_x^{-1}$ using a representative of the
marking. The following subspaces all have height
$\exp(O(E_u+R))$.
\[
 \Lie J_x,\quad
 \text{each rational simple ideal of }\Lie(J_x^\der),\quad
 \operatorname{pr}_{\Lie Z(J_x)}(\Lie T_x),\quad
 \Lie (T_x J_x^\der).
\]
Here the projection is along the derived algebra. Further,
$X_{T J^\der}\le\exp(O(E_u+R))$.
\end{lem}
\begin{proof}
Call a height at most $\exp(O(E_u+R))$ small. All dimensions below
are bounded in terms of the fixed representations. With $U=E_u$,
Lemma~\ref{marking}(ii) gives a small basis of $\mathfrak j_x=\Lie J_x$.
Taking brackets and solving the centralizer equations by
Lemma~\ref{minors}(i) gives small bases of
$\mathfrak d_x=[\mathfrak j_x,\mathfrak j_x]$ and
$\mathfrak z_x=\Lie Z(J_x)$, respectively.

\step{Rational simple ideals}
Suppose $\mathfrak d_x\ne0$. In a small rational basis of
$\mathfrak d_x$ the adjoint matrices of the basis elements are
small by Cramer's rule. Their commutant has a small integral
spanning set by the same linear algebra. Over $\Qb$ it consists
of the operators acting by an arbitrary scalar on each absolutely
simple ideal. Indeed the ideals are irreducible adjoint modules
and the kernel on each is the sum of all the other ideals. Thus
even isomorphic simple Lie algebras in the decomposition give
inequivalent modules for the full algebra.

The grid argument of Lemma~\ref{endpoints} gives a bounded integral
combination $A$ of the spanning matrices with distinct scalars on
distinct ideals. For each eigenvalue $\alpha$, the projector
\[
                 P_\alpha=\prod_{\beta\ne\alpha}
                    \frac{A-\beta I}{\alpha-\beta}
\]
is small. In fact the splitting field has bounded degree and the
eigenvalues are algebraic integers of small size at every embedding.
For each nonzero difference, multiplying its reciprocal by the
absolute field norm of the difference clears the denominator and
leaves small conjugates. There are boundedly many factors. The sum
of the projectors over any Galois orbit is rational and small, and
its image is a rational simple ideal. A proper nonzero rational
ideal in this image would select a proper nonempty Galois-stable
subset of the orbit. Applying the sum to the chosen basis and
clearing denominators gives the claimed integral spanning vectors.

\step{Projection to the center}
Let $p_x:\mathfrak j_x\to\mathfrak z_x$ be projection along
$\mathfrak d_x$. Use the fixed faithful representation to view these
Lie algebras as matrices. Write
$V_{\Qb}=\bigoplus_\chi V_\chi$ for the weight decomposition under
$Z(J_x)^\circ$, and let $P_\chi$ be the corresponding projectors.
Distinct weights have distinct differentials in characteristic zero.
A bounded integral combination of a small integral basis of
$\mathfrak z_x$ therefore separates the weights by the same grid
argument. Interpolation as above gives small $P_\chi$ over a field
of bounded degree. With just one weight take $P_\chi=I$.

Every $V_\chi$ is $J_x$-stable, since the torus is central.
On this space $\mathfrak z_x$ acts by scalars and every element
of $\mathfrak d_x$ has trace zero, being a sum of brackets.
Taking traces of the two parts of $B\in\mathfrak j_{x,\Qb}$ gives
the matrix identity
\[
               p_x(B)=\sum_\chi
                 \frac{\Tr(B|_{V_\chi})}{\dim V_\chi}\,P_\chi .
\]
Choose a basis of $X_*(T_x)$ by transporting fixed bases from the
finite list in Lemma~\ref{recip}(i). For each basis cocharacter
$\lambda$ the matrix $B=d\lambda(1)$ has integer eigenvalues of
uniformly bounded absolute value on $V$. Since $T_x$ preserves
each $V_\chi$, the eigenvalues of $B$ there form a submultiset of
the same list. Thus each coefficient in the displayed identity is a rational
number with bounded numerator and denominator. This bounds the
height of $p_x(B)$ even when the entries of $B$ are large.

The differentials of a cocharacter basis span $\Lie T_x$ over
$\Qb$, so their projections span $p_x(\Lie T_x)_{\Qb}$. The space is rational, since $T_x$ and $p_x$ are
defined over $\Q$. To descend the height bound, take linear equations
for the span by minors over the bounded-degree field of the projectors.
Choose a small field basis $(b_i)$ over $\Q$ from bounded products of
integral generators as in Lemma~\ref{primes}. For a rational vector
$v$ an equation $\ell(v)=0$ is equivalent to
$\Tr_{F/\Q}(b_i\ell(v))=0$ for every $i$, where $F$ is this field.
This follows from nondegeneracy of the trace pairing. The rational
equations have small height, so Lemma~\ref{minors}(i) gives a small
integral basis over $\Q$. Now
\[
 \Lie(T_xJ_x^\der)=\Lie T_x+\mathfrak d_x
                  =p_x(\Lie T_x)\oplus\mathfrak d_x .
\]
Both spaces on the right are independent of the choice of
representative of the marking. Indeed a change conjugates $T_x$
by an element of $L_x\subseteq J_x$, and inner conjugation acts
trivially on $\mathfrak j_x/\mathfrak d_x$.

Finally $J^+=TJ^\der$ contains $L$ by \eqref{comparison}. The action
of $L$ on the top exterior power of $\Lie J^+$ is a rational
character, hence trivial by Lemma~\ref{cartan}(i). By \eqref{lattice}
the primitive generator $w_{J^+}$ maps to a primitive
generator on the marked exterior line. Wedging the small integral
basis just obtained and dividing by its content gives this generator
up to sign. Lemma~\ref{minors}(iii) bounds its size, and passage to
the norm at $g_\infty(x)$ costs at most $\exp(O(R))$. Applying
\eqref{lattice} once more gives $X_{J^+}\le\exp(O(E_u+R))$.
\end{proof}

\subsection{Hermitian tangent spaces and compact ideals}\label{gapargument}
For a connected rational $J\supseteq L$ let $\mathfrak j=\Lie J$.
Let $\pJ$ be the $-1$ eigenspace of $\theta_b$ in $\lieg_\R$.
Write
\[
 \pJ_J=\mathfrak j_\R\cap\pJ,\qquad
 r(J)=\tfrac12\dim_\R\pJ_J,\qquad
 [\mathfrak j,\mathfrak j]=\mathfrak a_J\oplus\mathfrak c_J ,
\]
where $\mathfrak a_J$ sums the rational simple ideals with a
noncompact real factor and $\mathfrak c_J$ sums the other rational
simple ideals. The first sum includes every compact real summand
belonging to a rational ideal of the first kind.

\begin{lem}[Rational ideals detected by the tangent space]\label{tangent}
For the torus of a special presentation and a comparison group $L$
satisfying the induction condition, the following hold.
\begin{parts}
\item $r(J)$ is an integer in $[0,\nS]$. Every rational Lie
subalgebra of $\lieg$ whose realification contains $\pJ_J$
contains $\mathfrak a_J$.
\item $L$ acts trivially on $\mathfrak c_J$. If $r(J)=0$, then
$L=T$ and $T\subseteq Z(J)^\circ$.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} The image of $h$ in the adjoint group factors through
$\pi(T)$ and preserves $\mathfrak j_\R$. On $\pJ$ the operator
$\Ad h(e^{\pi\sqrt{-1}/4})$ squares to $-1$, by the Hodge types
$(-1,1)$ and $(1,-1)$. It preserves $\pJ_J$. The real tangent
space of $\XX^+$ at $h$ identifies with $\pJ$, which has dimension
$2\nS$. This proves the dimension assertion.

The involution preserves each real simple ideal of the derived
algebra, since the connected Hodge torus cannot permute a finite
set nontrivially. To check that its restriction is Cartan, restrict
$-B(\cdot,\theta_b\cdot)$ to that ideal. The ambient $B$ there is a
positive multiple of the intrinsic Killing form. Indeed, after
complexification, the trace form of the ambient adjoint representation
is a scalar multiple on each simple summand. On a compact real form
both trace forms are negative definite by faithfulness and unitarity,
so this scalar is positive. Conjugate summands have the same scalar.
Thus the intrinsic Cartan criterion holds on each real ideal. On each noncompact simple ideal the
negative eigenspace $\mathfrak q$ is nonzero. The sum
$\mathfrak q+[\mathfrak q,\mathfrak q]$ is an ideal, by the
Cartan decomposition and the Jacobi identity. Simplicity gives the
whole real ideal. A rational subalgebra as in (i) therefore contains
this real ideal after scalar extension. Over $\C$ it contains its
absolutely simple summands, which are defined over $\Qb$ by the
decomposition over that field. Descent and Galois conjugation give
the entire rational simple ideal. This proves (i).

\pfpart{ii} The involution is the identity on $\mathfrak c_{J,\R}$.
Among the three adjoint Hodge types only $(0,0)$ has eigenvalue
$+1$ at $\sqrt{-1}$. Thus $h$ fixes this space pointwise. Its
pointwise stabilizer is rational because $\mathfrak c_J$ is rational.
Minimality of $\MT(h)$ gives the same conclusion for $T$.
The projection of $\Lie(L^\der)$ to any compact rational ideal
of $\mathfrak j$ is zero. Otherwise its restriction to some rational
simple ideal is injective. After extension to $\R$ this embeds a
noncompact simple real algebra into a compact one, which is impossible
by restriction of an invariant positive definite inner product.
Connectedness and \eqref{comparison} prove the first assertion.
If $r(J)=0$, all its derived ideals are compact and $J$ has compact
real center by Lemma~\ref{cartan}. The same argument gives
$L^\der=1$ and $T$ centralizes $\mathfrak j$. This gives (ii).
\end{proof}

\phantomsection\label{scaleproof}
\begin{proof}[Proof of Lemma~\ref{heightgap}]
\pfpart{i} Write $J_i=J(u_i)$ and $E_i=e^{u_i}$. By Lemma~\ref{cusp}
we may fix a single sample $x$ with $j(x)\le R$ and use the same
marking $\delta_x$ at all scales. Suppose first that $r(J_i)=0$.
Lemma~\ref{tangent}(ii) gives $L=T\subseteq Z(J_i)^\circ$, so
projection along the derived algebra fixes $\Lie L_x$ pointwise.
Lemma~\ref{smallJ} bounds the height of this projected space.
Taking a primitive exterior generator by Lemma~\ref{minors}(iii)
and transporting it by \eqref{lattice} costs at most a further
factor $\exp(O(R))$ in norm. Hence
\[
 \log X_L\ll E_i+R\le\sqrt{\log X_L}+C_1\Lambda ,
\]
which is impossible for large $X_L$.

The $\nS+1$ integers $r(J_i)$ form a nonincreasing sequence in
$\{1,\ldots,\nS\}$. Choose $i$ with $r(J_i)=r(J_{i+1})$.
The inclusion $\pJ_{J_{i+1}}\subseteq\pJ_{J_i}$ and equality
of dimensions give equality of these real spaces. In particular
the rational Lie algebra $\Lie J_{i+1}$ contains $\pJ_{J_i}$ after
extension to $\R$. Apply Lemma~\ref{tangent}(i) to this subalgebra.
Since $u_i<2u_i<u_{i+1}$, we obtain
\begin{equation}\label{retained}
 \mathfrak a_{J_i}\subseteq\Lie J_{i+1}
 \subseteq\Lie H\subseteq\Lie J_i,\qquad H=J(2u_i).
\end{equation}

It remains to control the compact rational ideals, which the tangent
space does not detect. Put $\mathfrak c_i=\mathfrak c_{J_i}$ and
$\mathfrak a_i=\mathfrak a_{J_i}$. By Lemma~\ref{tangent}(ii),
$L_x$ fixes $\Ad(\delta_x)\mathfrak c_i$ pointwise.
By Lemma~\ref{smallJ} this sum of rational simple ideals has a
basis of integral vectors $w$ of size $\exp(O(E_i+R))$.
For each such $w$, Lemma~\ref{marking}(i) in exterior degree one
gives $v=\Ad(\delta_x^{-1})w\in\cL$ with
\[
 \|v\|_b=\|\Ad(g_\infty(x)^{-1})w\|
             \le\exp(O(E_i+R)).
\]
Here $E_i\ge\Lambda$ and $R=C_1\Lambda$, so
$(E_i+R)/E_i^2\le(1+C_1)/\Lambda$. For large $X$ every one of these
vectors lies in the defining ball of $H$, whose radius is
$\exp(E_i^2)$. They span $\mathfrak c_i$, so $H$ centralizes
$\mathfrak c_i$ pointwise.

Write $\mathfrak z_i$ for the center of $\Lie J_i$. The decomposition
$\Lie J_i=\mathfrak z_i\oplus\mathfrak a_i\oplus\mathfrak c_i$
is a sum of commuting ideals, and the semisimple ideal $\mathfrak c_i$
has zero center. Together with \eqref{retained} this gives
\[
 \mathfrak a_i\subseteq\Lie H
 \subseteq C_{\Lie J_i}(\mathfrak c_i)=\mathfrak z_i\oplus\mathfrak a_i .
\]
Taking brackets, the left inclusion gives all of
$[\mathfrak a_i,\mathfrak a_i]=\mathfrak a_i$ and the right one
gives nothing outside it. Thus
$\Lie(H^\der)=\mathfrak a_i\subseteq\Lie J_{i+1}$.
In characteristic zero the intersection $H^\der\cap J_{i+1}$ then
has the full dimension of the connected group $H^\der$, so
$H^\der\subseteq J_{i+1}$. This inclusion suffices even if the
centers change between the two scales.

Every $v\in\cL$ of norm at most $\exp(e^\Xi)$ is fixed by
$J_{i+1}$ and hence by $H^\der$. A maximal independent subset
of the defining ball at $2u_i$ spans the same space as the whole
ball. It has the same pointwise stabilizer, and each chosen $v_j$
has $\|v_j\|_b\le e^U$. Finally $U=E_i^2\ge\Lambda^2$ and
$\Xi=a_*u_i=\eta\log U\le\Lambda/2$, proving \eqref{gap}.

\pfpart{ii} The group $H$ is reductive by Lemma~\ref{cartan}.
The inverse image of the image of $T$ in $H/H^\der$ is the
closed subgroup $L'=TH^\der$, connected as the image of
$T\times H^\der$ under multiplication. Since $L\subseteq H$,
we have $L^\der\subseteq H^\der$ and $L=TL^\der\subseteq L'$.
The quotient $L'/H^\der$ is abelian and $H^\der$ is perfect, so
$(L')^\der=H^\der$. Its Lie algebra is $\mathfrak a_i$, every
rational simple ideal of which has a noncompact real factor.
\end{proof}

\subsection{The larger group}
From now on fix the $H$ given by Lemma~\ref{heightgap}. Apply the
simultaneous construction of Section~\ref{models} to $L,H$ with
the reference sample chosen above. All split primes for this pair
use the same field and exceptions with $Y=O(\log X)$.

\begin{lem}[Enlargement and rational factors]\label{increase}
Suppose $L\ne G$ and $X$ is sufficiently large. With $R=C_1\Lambda$,
\begin{parts}
\item for $j(x)\le R$ the Lie algebras of $H_x$ and
$L'_x=\delta_x L'\delta_x^{-1}$ and each rational simple ideal of
$\Lie(H_x^\der)$ have height $\exp(O(U+R))$.
\item $X_{L'}\le\exp(O(U+R))$ and $\dim L'>\dim L$.
\item Every rational simple factor of $H^\ad$ has nontrivial projection of $L$.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} Apply Lemma~\ref{smallJ} at $u=2u_i$, so $E_u=U$.

\pfpart{ii} Its final estimate gives the bound for $X_{L'}$.
Since $\log U\le\Lambda/(2\eta)$ and $\eta\to\infty$,
$U+R=o(\log X_L)$. Hence $L'\ne L$ and the connected inclusion
is strict in dimension.

\pfpart{iii} Since $L'>L$,
$H^\der$ is nontrivial. If $L$ projected trivially to
a rational simple factor of $H^\ad$, the corresponding marked ideal
would be pointwise fixed by $L_x$. Its small integral basis would pull
back by \eqref{lattice} to integral $L$-fixed tensors in $\lieg$ of norm
$\exp(O(U+R))$. Since $U+R=o(e^\Xi)$, \eqref{gap} would make the ideal
pointwise fixed by $H_x^\der$, a contradiction. The pointwise action of the
derived factor on its own Lie algebra is its adjoint action, with
zero Lie kernel. That action cannot be trivial on a nonzero simple ideal.
\end{proof}

\subsection{A regular choice of direction}

Use a scale $P$ in the range
\begin{equation}\label{source}
 e^{\Xi/5}\le\log P\le e^{\Xi/2}.
\end{equation}

\begin{lem}[Directions on the larger group and admissible primes]\label{active}\leavevmode
\begin{parts}
\item After one uniform increase of $m_0$, the cocharacter defining
$a_q$ splits into a central cocharacter of $H$ and the image of one on
$H^\scv$. The latter is nontrivial on an absolute factor over each
rational simple factor of $H^\ad$.
\item There are $\gg P/\log P$ allowed split primes in $[P,2P]$.
For a uniform such prime, deleting transitions with either $j(x)>R$
or $j(y)>R$ costs at most $2\tau_R$. The retained matrices and their
inverses have real norm $O(2^{2R})$ and denominator dividing $q^{b_*}$.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} The kernel order of $Z(H)^\circ\times H^\scv\to H$ kills
the cokernel on cocharacters of the chosen maximal tori, and these
orders are bounded over the finite list. A nontrivial projection of
$L$ gives a nontrivial projection of its maximal torus since a
connected reductive group is generated over an algebraic closure by
the conjugates of a maximal torus.
Use $\lambda$ as in Lemma~\ref{directions} and enlarge $m_0$ if necessary
so $\lambda^{m_0}$ also decomposes as a cocharacter of the connected
center of $H$ times the image of one of $H^\scv$. In every absolute
simple factor of $H^\ad$ seeing $L$, a root of that factor restricts
nontrivially to the chosen maximal torus of $L$. It occurs in the
adjoint representation of $G$, so $\lambda$ projects nontrivially
there. By Lemma~\ref{increase} this holds on some absolute factor above
each rational simple factor.
More explicitly, the absolute factors of a rational simple factor
form one Galois orbit. Since $L\subset H$ is rational, nontriviality
of its projection to an absolute factor persists on its Galois conjugates.
This also applies to the rationally marked pair, before any change of
local coordinates. Thus a relabeling of isomorphic absolute factors
cannot lose the required projection.
All earlier exponent bounds are taken with this final common multiple.
This choice uses only the geometric list, independently of the cutoff.

\pfpart{ii} Since $\Xi/\log\Lambda\ge\eta\to\infty$, we have $e^{\Xi/5}\gg\Lambda$
and $P\ge(CY)^8$ for large $X$. Lemma~\ref{primes}(ii) applies.
Use $a_q$ in \eqref{transport} and retain
$j(x),j(y)\le R$, discarding mass at most $2\tau_R$. The remaining
matrices have real norm $\ll 2^{2R}$ and denominator dividing $q^{b_*}$.
The two discarded events have equal mass by invariance. The real
matrix is $g_\infty(y)g_\infty(x)^{-1}$ and the denominator assertion
is Proposition~\ref{frames}(iv).
\end{proof}

Choose $q$ uniformly among the allowed split primes in $[P,2P]$,
independently of $x$, and use $y=xa_q$.

\begin{thm}[Escape from a rational coset]\label{coset}
Fix an input marking $M_x=M$ and write $H(M)$ for its marked $H_x$.
For any connected proper rational subgroup $P_0$ of $H(M)$ containing
$Z(H(M))^\circ$ and of Lie algebra height at most $P$, and any
$s\in G(\Q)$,
\[
 \Prob\{j(x),j(y)\le R,\ M_x=M,\ \gamma\in sP_0(\Q)\}\ll P^{-1/10}.
\]
The probability includes the input marking event. The implied constant
is uniform in $M,P_0,s$. No lower bound on $\mu\{M_x=M\}$ is assumed.
\end{thm}
\begin{proof}
Put $d=\dim P_0$. If $d=0$, then $\Lie P_0=0$ is already an
ideal and we pass directly to the ideal argument below. For $d>0$
take $\rho=\bigwedge^d\Ad$ and a primitive integral
generator $v$ of $\bigwedge^d\Lie P_0$ of size $P^{O(1)}$.

Fix the coset before sampling. Take the union of the retained
matrix supports over all candidate primes and all inputs with the
given marking. If this union misses the coset there is nothing to
show. Otherwise choose $\gamma_0$ from its intersection with the
coset, once for the entire experiment. Take $w$ primitive on
$\Q\rho(\gamma_0)v$. The numerator and denominator bounds of
Lemma~\ref{active} give size $P^{O(1)}$ after clearing denominators.
The two constant endpoint rules $v,w$ are thus independent of the
random prime. Since $P_0$ preserves its own Lie line, for every
$\gamma$ in the coset,
\[
 \rho(\gamma)v=cw,\qquad \rho(\gamma^{-1})w=c^{-1}v,\quad c\in\Q^\times.
\]
For $d>0$ use Lemma~\ref{endpoints} on the two constant
rules, with the size cutoffs $J=R$ and $J'=C\log P$ for a fixed
sufficiently large $C$. It gives outside probability
$O(\log X/|\mathcal S|+P^{-1})$ that $|c^{-1}|_q\ge1$ and $|c|_q>1$
unless $L_x$ fixes $v$. No union over cosets is needed.
Indeed $\log P\ge e^{\Xi/5}\ge\Lambda^{\eta/5}$ with $\eta\to\infty$,
and $\log P\le e^{\Lambda/4}$. Hence the endpoint numerators
are $O(\log X)$ and
\[
 (\log X)/|\mathcal S|\ll e^\Lambda(\log P)/P
 \ll P^{-1/10}.
\]
On the retained coset event the reverse bound $|c^{-1}|_q\ge1$
forces $|c|_q\le1$, contradicting the strict forward bound whenever
the input vector is not fixed. In particular no
strict expansion of the reverse vector is required here.

If $L_x$ fixes $v$, its inverse transport is integral by \eqref{lattice}
and has norm $P^{O(1)}$ since $j(x)\le R$. In fact $\log\|v\|_{g_\infty(x)}\ll
R+\log P\ll R+e^{\Xi/2}=o(e^\Xi)$. Thus \eqref{gap} applies and
$H^\der$ fixes the inverse transport. Hence $H(M)^\der$ fixes
$v$. Here $v$ spans the exterior line of $\Lie P_0$ inside
an exterior power of $\Lie H(M)$. The connected center of $H(M)$
acts trivially on that whole exterior power. Since $H(M)$ is
connected reductive, it too fixes $v$. Although $L_x$ can vary
for one marking $M$, this last conclusion depends only on
$M$ and the chosen subgroup. If it arises for even one retained sample,
we can use it for every transition in that coset with this marking. Thus $H(M)$ normalizes
$\Lie P_0$. This is automatic when $d=0$. We are left with an ideal
containing the center and missing some rational simple ideal $\mathfrak i$
of the derived algebra. The connected $P_0$ acts trivially on $\mathfrak i$.

At most one prime is possible in this coset and marking. Otherwise
two matrices at distinct primes agree under the adjoint action on
$\mathfrak i$. At the first prime $q$ the second matrix acts integrally,
whereas the first is $g_q(y_1)a_q^{-1}g_q(x_1)^{-1}$. In the integral
input frame the ideal is a sum of absolute factors. In one of these
$\lambda$ projects nontrivially, so a primitive integral root vector
expands strictly under $a_q^{-1}$. The split Lie inclusions are saturated
away from the fixed exceptions by the closed embeddings. Hence the
actions cannot agree over $\Q_q$. This case has mass at most
$1/|\mathcal S|$, as required.
\end{proof}

\part{Reduction at varying primes and entropy}\label{part:finite}

\section{Finite groups at the places of reduction}\label{finitegroups}
Let $\cA$ be the split adjoint semisimple group of $H$ in the chosen
model, in its faithful adjoint representation. For large primes $p$ and
fixed $h\ge1$ let
\[
 K_h(p)=\cA(\Z/p^h\Z),\qquad
 I_h(p)=\im\big(\cA^\scv(\Z/p^h\Z)\longrightarrow K_h(p)\big).
\]
Write $\pi$ for reduction to level one. All assertions at these
places are uniform over the finite list of split models. We exclude
a fixed finite set of primes so that the adjoint embedding is closed
with injective differential and the simple Lie algebras are absolutely
simple in the remaining characteristics.

\begin{lem}[The simply connected image]\label{finiteimage}
For a split maximal torus let $A_h$ denote its group of
points over $\Z/p^h\Z$ in $\cA$.
\begin{parts}
\item The group $I_1(p)$ is a direct product of finite simple groups
of Lie type. The group $I_h(p)=\pi^{-1}I_1(p)$ is normal in $K_h(p)$.
\item We have $K_h(p)=I_h(p) A_h$ and $[K_h(p):I_h(p)]\ll_G1$.
In particular $I_h(p)$ acts transitively on $K_h(p)/A_h$.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} The central isogeny is finite \'etale. On congruence
kernels it is an isomorphism by unique lifting from the identity, and
reduction on the simply connected group is surjective by smoothness.
Consequently $I_h(p)=\pi^{-1}I_1(p)$.

At level one the splitting gives a product of simply connected
Chevalley groups, and the adjoint image is the product of their
images. Each image is generated by root elements. Indeed the
Bruhat decomposition reduces this to the unipotent radicals, Weyl
representatives and the torus. The first are products of root groups,
the second are products of the rank-one representatives, and the last
is generated by simple coroots on units by simple connectedness.
For a root $\alpha$ use
\[
 n_\alpha(t)=x_\alpha(t)x_{-\alpha}(-t^{-1})x_\alpha(t),
 \qquad \alpha^\vee(t)=n_\alpha(t)n_\alpha(1)^{-1}.
\]
The connecting map to the first cohomology of the central kernel
is a homomorphism with kernel $I_1(p)$, so this subgroup is normal.
The inverse-image description gives normality at every level.

For $p>3$ choose $t$ with $t^2\ne1$ in $\F_p^\times$.
The commutator $[\alpha^\vee(t),x_\alpha(u)]=x_\alpha((t^2-1)u)$
shows that the root-generated group is perfect. Thus the groups used
here agree with the derived-group convention of
Breuillard, Green, Guralnick and Tao \cite[Definition~5.2]{BGGT}.

Here is a proof of simplicity for large $p$. Work in one adjoint
factor $\mathbf A$ of dimension $d'$ with image $J$ as above.
Suppose $1\ne g$ lies in a normal subgroup $D$ of $J$. Some root
vector $X_\alpha$ has $Y=(1-\Ad(g))X_\alpha\ne0$. Indeed root
vectors generate the Lie algebra, and the adjoint representation is
faithful at the chosen primes. The curve
\[
 c(t)=x_\alpha(t)g x_\alpha(-t)g^{-1}
\]
takes $\F_p$-values in $D$, starts at the identity and has derivative
$Y$ at zero. The span of $\Ad(J)Y$ is stable under all root vectors.
To see this, reduce the action of $x_\beta(t)$ on any vector of this
span modulo the span. The result is a polynomial of bounded degree
which vanishes for every $t\in\F_p$, so its linear coefficient
vanishes for large $p$. Thus the span is an ideal and hence the full
simple Lie algebra. Choose $d'$ conjugates of the curve with independent
tangents. Their ordered product in independent variables has a
$d'$-row Jacobian minor nonzero at zero. This minor has bounded degree,
so it vanishes on $O(p^{d'-1})$ tuples, by induction on the number of
variables using the univariate root bound. Every fiber on the remaining
tuples has bounded size by B\'ezout applied to the selected coordinates,
since each solution with nonzero minor is isolated. It follows that
$|D|\gg p^{d'}$. The split Bruhat decomposition gives
$|\mathbf A(\F_p)|\ll p^{d'}$, so $[J:D]$ is bounded. Its quotient
is generated by elements of order dividing $p$, and is trivial for
large $p$. Finally $J$ is nonabelian since opposite root groups do
not commute, completing the simplicity proof.

\pfpart{ii} At level one the Weyl representatives and the root groups in
the Bruhat decomposition lift. The torus quotient is killed by the
degree of the central isogeny, hence has bounded order by bounded
rank and cyclicity of $\F_p^\times$. Lift the torus and use the
congruence kernel assertion. In particular $K_h(p)/A_h$ is a transitive
$I_h(p)$-set, a fact we will use in Section~\ref{moment}.
\end{proof}

\begin{lem}[Detection of proper subgroups]\label{detection}
Every coset in $K_1(p)$ of a proper subgroup of $I_1(p)$ lies in the
zero set of a polynomial of bounded degree in adjoint matrix entries
which is nonzero on the algebraic group $\cA$.
\end{lem}
\begin{proof}
Left translation is an invertible linear change of matrix entries.
It suffices to treat a proper subgroup $D<I_1(p)$. Write
$\mathfrak a=\Lie\cA$ over $\F_p$ and $d=\dim\mathfrak a$.
We identify $\mathfrak a$ with its differential image in
$\operatorname{End}(\mathfrak a)$. Every $p$-element in the given
representation is unipotent and has order dividing $p$ for $p>d$.
Both $\log(1+X)$ and $\exp(X)$ truncate in degrees below $d$ on
nilpotent matrices of this size. For each $u\in D$ of order $p$
take its matrix logarithm. The curve
$\exp(t\log u)$ lies in $\cA$, since for $t\in\F_p$ it equals $u^t$
and the defining equations after substitution have bounded degree.
Thus $\log u\in\Lie\cA$. Let $V_D$ be the span of these logarithms.

The space $V_D$ is $D$-stable by conjugation. Under the differential
identification above, conjugation on this space is the ordinary adjoint
action on $\mathfrak a$.
If $V_D$ is not an ideal, its stabilizer under the adjoint action
is proper and contains $D$. The linear conditions of preserving $V_D$
suffice. Otherwise $V_D$ is a sum of simple ideals since the split
simple Lie algebras are simple in sufficiently large characteristic.

\step{An omitted simple ideal}
If a simple ideal is missing from $V_D$, let $\Gamma$ denote the
projection of $D$ to the corresponding adjoint factor $\cA_0$.
Its order is prime to $p$. Indeed, otherwise take an element of $D$
projecting to one of order $p$ and raise it to the prime-to-$p$ part
of its order. The resulting $p$-element has nonidentity projection.
Its matrix logarithm has a nonzero component on the missing block,
a contradiction.

We give a bounded-degree argument for this prime-to-$p$ case.
If $\Gamma$ is trivial, one nonconstant matrix entry on $\cA_0$
minus its value at one suffices. Otherwise the inclusion
$\Gamma\subset\GL_m(\F_p)$, $m=\dim\cA_0$, lifts to an injective
representation over $\Z_p$. To see this, given a lift modulo $p^j$,
choose arbitrary matrix lifts $U_x$ modulo $p^{j+1}$ for $x\in\Gamma$.
Define $C(x,y)$ over $\F_p$ by
\[
 U_xU_yU_{xy}^{-1}=1+p^j C(x,y)\pmod{p^{j+1}} .
\]
Associativity gives
$C(x,y)+C(xy,z)=x C(y,z)x^{-1}+C(x,yz)$.
Averaging in $z$, with $B(x)=|\Gamma|^{-1}\sum_z C(x,z)$, yields
$C(x,y)=B(x)+xB(y)x^{-1}-B(xy)$.
The lifts $(1-p^j B(x))U_x$ are then multiplicative. Passing to the
inverse limit gives the lift, faithful already after reduction.

Embed the finitely generated characteristic-zero field of its matrix
entries into $\C$ and make the finite group unitary by averaging.
Choose $u\ne1$ in $\Gamma$ of least Hilbert--Schmidt distance $r$
from one in this representation. Its conjugates have distance $r$
from one and distinct ones are at least $r$ apart, by unitary
invariance. Packing open balls of radius $r/2$ inside the ball of
radius $3r/2$ gives
$[\Gamma:C_\Gamma(u)]\le3^{2m^2}$. This index concerns the abstract
group and holds in the original representation over $\F_p$.
There $C_{\cA_0}(u)$ is proper because $\cA_0$ is adjoint, and its
equations $Xu=uX$ are linear in $X$. For each of the boundedly many
translates choose one translated equation nonzero on $\cA_0$.
Their product is nonzero on this irreducible group and vanishes on
$\Gamma$. Pull it back along the block projection. This proves the
required bound also when simple factors are repeated.

\step{Full span}
If $V_D=\Lie\cA$, choose a basis of logarithms $Z_1,\ldots,Z_d$.
The map $(t_1,\ldots,t_d)\mapsto\prod_j\exp(t_j Z_j)$ has a nonzero
$d$-row differential minor at zero. Except at $O(p^{d-1})$ parameter
values the same minor is nonzero. Each output has $O(1)$ such preimages
by B\'ezout on the selected coordinates, since they are isolated.
Every value at a tuple over $\F_p$ belongs to $D$, since each
exponential there is a power of its defining element. Thus
$|D|\gg p^d$, so the index is bounded. The coset action is
trivial since $I_1(p)$ is generated by elements of order $p$.
Indeed if the index is $a<p$, the symmetric group on $a$ letters has
order prime to $p$, so all these generators act trivially.
Transitivity now gives $a=1$, contradicting properness.
\end{proof}

\begin{lem}[Dimensions and generation of congruence layers]\label{localdegree}
For fixed $h$ and all sufficiently large $p$,
\begin{parts}
\item every nontrivial irreducible complex representation of $I_h(p)$
has dimension at least $p^{1/2}$,
\item if a symmetric subset $B$ of
$I_h(p)$ contains one and projects onto $I_1(p)$, then $B^{C_h}=I_h(p)$
with $C_h$ depending only on $h$ and the root data.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} For all large $p$ we may take $b=1/2$ in the assertion that each
nontrivial complex irreducible representation of $I_h(p)$ has
dimension at least $p^b$. Indeed the root groups generate $I_h(p)$.
For the simply connected cover this follows first over $\F_p$ by
Bruhat decomposition. After lifting a word for the reduction, the
remaining element lies in the big cell over $\Z/p^h\Z$ since it
reduces to one. Its two unipotent parts are products of root elements.
The split torus is generated by simple coroots on units, each a
product of root elements by the rank-one identities. Pass to the image.

Some root group therefore acts with a nontrivial additive character,
of conductor $p^i$ for some $1\le i\le h$. Conjugation by
$\alpha^\vee(t)$ on $x_\alpha(v)$ replaces $v$ by $t^2v$.
For unit parameters $t$ with distinct squares modulo $p$ the resulting
characters are distinct even at conductor $p^i$. Thus at least
$(p-1)/2$ distinct character spaces occur. This proves the dimension
bound simultaneously at all levels. Write $d=\dim\cA$, so
$|I_h(p)|\asymp_h p^{dh}$ by smoothness and bounded index.

\pfpart{ii} The case $h=1$ is immediate. For $h\ge2$ write
$N_i=\ker(I_h(p)\to I_i(p))$, so $N_h=1$ and
$N_i/N_{i+1}\simeq\Lie\cA(\F_p)$ for $1\le i<h$. The group
operation on a layer is addition, and conjugation factors through
level one.

For each simple factor some word of length at most three in $B$ reducing to one has a
nonzero component in that Lie factor modulo $p^2$. Otherwise lift all
elements of $I_1(p)$ to representatives in $B$. Testing the words
representing $xyz^{-1}$ for $xy=z$ gives a homomorphism on projection
to that factor at level two. Restricting to the factor would split
reduction. But for $u=x_\alpha(1)$ over the integers, every lift in
adjoint coordinates satisfies
\[
 (u+pZ)^p\equiv u^p=x_\alpha(p)\not\equiv1\pmod{p^2}.
\]
Indeed, the only possible correction is
$p\sum_{i=0}^{p-1}u^iZu^{p-1-i}$. Modulo $p$ the summand is a
polynomial in $i$ of bounded degree, using $u^i=x_\alpha(i)$.
For large $p$ its degree is less than $p-1$, so its sum is zero.
Indeed the constant term sums to zero in $\F_p$, and the sum of
the $k$-th powers for $1\le k<p-1$ is invariant under multiplication
by the $k$-th power of a generator of $\F_p^\times$, which is not one.
The differential of the root map is nonzero, proving the last
inequality. A lift of this order-$p$ element cannot have order $p$.

The restriction on $p$ in this calculation is genuine. For example,
$u_3=\left(\begin{smallmatrix}1&1\\-3&-2\end{smallmatrix}\right)$
has determinant one and satisfies $u_3^2+u_3+1=0$.
Its class modulo $9$ has order three even in $\mathrm{PGL}_2$,
and reduces modulo $3$ to the upper root element with parameter one.
Our argument only uses sufficiently large primes.

Choose a long root $\alpha$ in the factor. Conjugate the word of
length at most three by a lift in $B$ so that in this factor the
coefficient of $E_{-\alpha}$ in the resulting first-layer vector $Z$
is nonzero. Indeed the span of the conjugates of any nonzero vector
in this factor is an ideal, by interpolation on the root groups over
$\F_p$, and the Lie algebra is simple. Denote the conjugated word
by $w\in B^5\cap N_1$. For $t\in\F_p$ choose $b_t\in B$ lifting
$x_\alpha(t)$ and the identity in every other factor. Then
\[
 d_t=(b_t w b_t^{-1})(b_{-t} w b_{-t}^{-1})w^{-2}
       \in B^{24}\cap N_1 .
\]
In $N_1/N_2$ this word has zero component in all other factors.
Its component in the chosen factor is
\[
 \Ad(x_\alpha(t))Z+\Ad(x_\alpha(-t))Z-2Z
     =t^2[E_\alpha,[E_\alpha,Z]]=c t^2 E_\alpha,\qquad c\ne0 .
\]
In fact for any root $\beta\ne-\alpha$, $\beta+2\alpha$ cannot be
a root since for nonparallel vectors
$\|\beta+2\alpha\|>2\|\alpha\|-\|\beta\|\ge\|\alpha\|$.
For $\beta=\alpha$ use reducedness. The double bracket
also vanishes on the Cartan subalgebra. On $E_{-\alpha}$ it gives
$-2E_\alpha$ with the usual normalization, and the third bracket
vanishes. This proves the identity in every root type at large $p$.

For odd $p$ every scalar is a difference of squares. Thus
$d_t d_u^{-1}$ yields every multiple of $E_\alpha$ in that one
factor, at cost at most $48$ letters. Explicitly for any $z\in\F_p$, take
$t=(z/c+1)/2$ and $u=(z/c-1)/2$ so that $c(t^2-u^2)=z$.
Conjugating each such word by
a lift in $B$ costs two more letters. Choose a basis from the
conjugates in each simple ideal. This realizes every first-layer
vector by a word of length at most $L_1=50d$ in $N_1$.
In particular, equal simple factors do not have to be separated by
a choice of inequivalent representations.

For $1\le i\le h-2$ the commutator in matrix coordinates satisfies
\[
 [1+pX,1+p^iY]\equiv1+p^{i+1}[X,Y]\pmod{p^{i+2}} .
\]
By perfectness choose a basis of at most $d$ brackets and absorb
scalar coefficients in their first arguments. Representatives in
$N_{i+1}$ for all elements of its next quotient then cost at most
$L_{i+1}=2d(L_1+L_i)$ letters. Lift the reduction of the desired
element once and correct the errors in order through the layers.
This proves (ii) with $C_h=1+\sum_{i=1}^{h-1}L_i$,
padding by the identity when needed.
\end{proof}

\begin{lem}[Flattening at a prime power]\label{expansion}
Fix $h\ge1$ and $\delta>0$. Let $\lambda$ be a probability on $I_h(p)$
whose reduction $\pi_*\lambda$ assigns mass at most $p^{-\delta}$ to
each coset of each proper subgroup of $I_1(p)$. Convolution by $\lambda$
on the orthogonal complement of constants has norm at most $p^{-c}$
for some $c>0$ and all sufficiently large $p$.
\end{lem}
\begin{proof}
Set $b=1/2$ and $d=\dim\cA$. Lemma~\ref{localdegree}(i) applies
at levels $1$ and $h$, and smooth reduction with Lemma~\ref{finiteimage}
gives $|I_h(p)|\asymp_h p^{dh}$.

Use counting measure for the $\ell^2$ norm of a mass function.
Write $T_\nu=\sum_x \nu(x)L_x$ for convolution in the left regular
representation. On any finite group of order $M$ with nontrivial
irreducible dimensions at least $p^b$ one has
\[
 \|T_f\|_{\ell^2_0\to\ell^2_0}\le (M/p^b)^{1/2}\|f\|_2 .
\]
Indeed $\operatorname{Tr}(T_f^*T_f)=M\|f\|_2^2$. On the complement
of constants each nonzero eigenspace of $T_f^*T_f$ is stable under
right translations and has dimension at least $p^b$.

For a symmetric probability $\nu$ satisfying the coset bound and
$\|\nu\|_2>|I_h(p)|^{-1/2}p^{b/4}$, we claim
$\|\nu*\nu\|_2\le p^{-u}\|\nu\|_2$ for a fixed $u>0$.
Otherwise the weighted Balog--Szemer\'edi--Gowers estimate of
Breuillard, Green, Guralnick and Tao \cite[Proposition~A.1]{BGGT},
with $K=p^u$, gives a
$p^{O(u)}$-approximate subgroup $B$ of size
$\le p^{O(u)}\|\nu\|_2^{-2}$ with some translate of mass
$\ge p^{-O(u)}$. More precisely the translate is $By$.
In that reference use density $|I_h(p)|\nu$ on uniform probability,
of squared norm $|I_h(p)|\|\nu\|_2^2$. Normalized convolution of
densities corresponds to ordinary convolution of masses. If positivity
is needed, the strict failure of flattening persists under a sufficiently
small uniform perturbation. Take a subsequence with $B,y$ fixed and
pass to the limit. Here $B=B^{-1}$ contains one and $B^2$ is covered by $p^{O(u)}$
left translates of $B$.

The projection $\pi B$ is again a $p^{O(u)}$-approximate subgroup,
by projecting its covering translates. By Lemma~\ref{finiteimage}(i)
the ambient product has bounded total Lie rank. Hence the product
theorem of Breuillard, Green, Guralnick and Tao
\cite[Theorem~8.1]{BGGT} gives the following alternative. Either $|\pi B|\ge p^{-O(u)}|I_1(p)|$
or a fraction $\ge p^{-O(u)}$ of $\pi B$ lies in a coset $sD$ of
a proper subgroup. In the latter case each $x\in\pi B$ yields that
many points proportionally in $xsD\cap(\pi B)^2$. Since
$|(\pi B)^2|\le p^{O(u)}|\pi B|$, there are at most $p^{O(u)}$
distinct such cosets. Choose one $x_i\in\pi B$ for each of them.
Then $xsD=x_i sD$ implies $x\in x_i(sDs^{-1})$. This covers
$\pi B$ by at most $p^{O(u)}$ left cosets of $sDs^{-1}$. Right multiplication by $\pi(y)$ turns this into a
cover of $\pi(By)$ by as many left cosets of a conjugate subgroup.
Hence $\nu(By)\le p^{O(u)-\delta}$, a contradiction for small $u$.

In the first case $(\pi B)^3=I_1(p)$ for small enough $u$.
Indeed, put $D_1=\pi B$, $M=|I_1(p)|$. For every $y_1\in I_1(p)$
the number of triples from $D_1$ with product $y_1$ is
\[
 \left\langle T_{\one_{D_1}}\one_{D_1},\one_{y_1D_1^{-1}}\right\rangle
 =\frac{|D_1|^3}{M}
  +O\left((M/p^b)^{1/2}|D_1|^{3/2}\right).
\]
The ratio of the error to the main term is at most
$p^{-b/2}(M/|D_1|)^{3/2}$, which tends to zero for small $u$.

Lemma~\ref{localdegree}(ii) applied to $B^3$ now gives
\[
 |I_h(p)|\le p^{O_h(u)}|B|\le p^{O_h(u)-b/2}|I_h(p)|,
\]
a contradiction. The constants multiplying $u$ in the three
comparisons above are fixed by the root data and $h$. We can thus
satisfy them simultaneously by one $u=u(h,\delta)>0$ with the root
data understood.

Put $\nu_0=\check\lambda*\lambda$ where $\check\lambda(x)=\lambda(x^{-1})$,
and $\nu_{j+1}=\nu_j*\nu_j$. Inversion preserves the coset bound
since a right coset is a left coset of a conjugate. The bound is
also preserved under either random translation independent of the
sample, hence at every squaring. Since $\|\nu_0\|_2\le1$ and
$|I_h(p)|\asymp_h p^{dh}$, some
$j\le J=\lceil(dh+2)/(2u)\rceil$ reaches the threshold. On
$\ell^2_0$ we then have
\[
 \|T_\lambda\|^{2^{j+1}}=
 \|(T_\lambda^*T_\lambda)^{2^j}\|
 =\|T_{\nu_j}\|\le p^{-b/4}.
\]

Thus $c=b/2^{J+3}$ suffices. Every unitary representation
of this finite group is a Hilbert direct sum of finite-dimensional
irreducibles. Every nontrivial irreducible occurs in the regular
representation off constants, so the estimate applies also on
the complement of invariants.
\end{proof}

\section{Independent products of transition matrices}\label{products}
We use Theorem~\ref{coset} at successive scales to control all
proper linear subspaces in a fixed representation, with no height
restriction on the target subspace. We then reduce at another prime. Section~\ref{entropy} will impose
independence on an auxiliary probability space.

\subsection{Products at different scales}
Fix markings $M_0,\ldots,M_k$ as in Section~\ref{escape} with $j\le R$.
Write $M_i=\delta_i H(\Q)$ and $H_i=H(M_i)$. A rational transporter
of the markings is an $s_i\in G(\Q)$ with $s_i M_{i-1}=M_i$, that is,
\[
 s_i\in\delta_i H(\Q)\delta_{i-1}^{-1}
       = H_i(\Q)\delta_i\delta_{i-1}^{-1}.
\]
This specifies the coset even when the normalizer of $H$ is larger
than $H$. For these choices write
\[
 \mathcal T_i=H_i s_i\cdots s_1=s_i\cdots s_1 H_0,\qquad
 \mathcal T_0=H_0 .
\]

\begin{lem}[Evaluation columns in a transporter]\label{colspan}
Use the same convention on any subinterval and fix an integer
$e\ge1$. Let $P_0^\ad$ project
$\lieg$ onto $\Lie(H_0^\der)$ along the orthogonal complement for
$(A,B)\mapsto\Tr_V(AB)$. Write $w(z)$ for the column of all monomials
of degree at most $e$ in $\Ad(z)P_0^\ad$, including one, and
$W_{e,i}$ for its span over the geometric transporter $\mathcal T_i$.
\begin{parts}
\item The projector is rational of height $\exp(O(U+R))$.
\item The spans descend to $\Q$. They have a common dimension $n$
in a finite list depending only on $e$ and the ambient representation.
On each, the center of $H_i$ acts trivially
and the orbit of any evaluation column spans the space.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} Here the form is $(A,B)\mapsto\Tr_V(AB)$. It is invariant
and nondegenerate on the semisimple subalgebra. Indeed on a compact
real form of that subalgebra the action can be made unitary, so
$\Tr_V(A^2)<0$ for $A\ne0$. In a basis of $\lieg$ with Gram
matrix $C$, if $B_1$ consists of columns forming a small basis
of $\Lie(H_0^\der)$, the projector is
$B_1(B_1^{\mathsf t}CB_1)^{-1}B_1^{\mathsf t}C$.
It has height $\exp(O(U+R))$ by Lemma~\ref{increase}.

\pfpart{ii} The transporter is defined over $\Q$, and left multiplication
takes $\Ad(z)P_0^\ad$ to $\Ad(s)\Ad(z)P_0^\ad$. Substitution is linear
on the full monomial list and has inverse given by $s^{-1}$.
The Galois-stable spans therefore descend. The product of the first $i$
transporters lies in $\mathcal T_i$ by the equality
$s_j H_{j-1}=H_j s_j$ at each step.
In particular the product coset is
$\delta_i H\delta_0^{-1}$ and $s_i$ identifies successive spaces of
common dimension $n$. The identity at the initial marking uses the
same projector as every product with this starting point.
For $z\in\mathcal T_i$, the geometric $H_i$-orbit of $w(z)$
spans $W_{e,i}$, since $H_i z=\mathcal T_i$. Its center acts
trivially on this span because the image of $\Ad(z)P_0^\ad$
is in the derived Lie algebra of $H_i$. The constant monomial is
included throughout. Over $\Qb$ the recorded matrices become
the adjoint representation of $\cA$ padded by zeros in suitable bases.
Hence $n$ belongs to a fixed finite list.
\end{proof}

\begin{lem}[Escape from linear subspaces]\label{product}
Take $k=n$, with $n$ as in Lemma~\ref{colspan} for this model.
Let $P_1$ be in \eqref{source} and $P_{j+1}=P_j^A$ for $1\le j<n$.
Let $\gamma_j$ be independent random matrices in $s_j H_{j-1}(\Q)$ of
height at most $P_j^{C_0}$ in the sense of Section~\ref{models}.
The common denominator of the entries of a given matrix may vary
from sample to sample.
Suppose
\[
 \Prob(\gamma_j\in sJ(\Q))\le P_j^{-c_0}
\]
for every $s\in G(\Q)$ and connected proper rational subgroup
$J\subset H_{j-1}$ containing $Z(H_{j-1})^\circ$, of Lie algebra
height at most $P_j$. Here $C_0,c_0$ are fixed positive constants.
For $A$ large enough in terms of $e,C_0,c_0$, there is $c>0$ such
that for every proper linear subspace $U'\subset W_{e,n}$,
\[
 \Prob(w(\gamma_n\cdots\gamma_1)\in U')\ll P_1^{-c}.
\]
\end{lem}
\begin{proof}
Use the spaces and left action of Lemma~\ref{colspan}.
Put $w_j=w(\gamma_j\cdots\gamma_1)$ and $w_0=w(1)$. For $0\le j<n$
let $\alpha_j$ be the supremum of $\Prob(w_j\in U')$ over linear
subspaces of dimension at most $j$ in $W_{e,j}$, allowing scalar
extension to $\C$. Then $\alpha_0=0$ by the constant monomial.
We prove
\[
 \alpha_j^j\le j\alpha_{j-1}+C_e P_j^{-c_0}\qquad(1\le j<n).
\]
Fix $\dim U'=j$, enlarging a smaller subspace if needed. Take $j$
independent copies $w^{(a)}$ of $w_{j-1}$ independent of
one common $\gamma_j$. The probability that all $\gamma_j w^{(a)}$
lie in $U'$ is
$\E_{\gamma_j}\Prob(w_j\in U'\mid\gamma_j)^j\ge\Prob(w_j\in U')^j$.
On exposing the copies in order, the previous span has dimension at
most $j-1$, so the probability of linear dependence is at most
$j\alpha_{j-1}$.

On the complementary event, fix the copies and let $U_0$ be their
span. The event that the translated copies lie in $U'$ now means
equality of two $j$-planes. If one transporter $\gamma_*$ in the
support gives equality, all solutions in the transporter are
$\gamma_*\Stab_{H_{j-1}}(U_0)(\Q)$. Indeed $\gamma_*^{-1}\gamma$ belongs to $H_{j-1}(\Q)$ and must
preserve $U_0$, and conversely any such element gives a solution.
This description uses no rationality assumption on $U'$. For $j>1$ the \emph{source}
plane $U_0$, spanned by the sampled columns, has a rational basis of
height at most $P_{j-1}^C$
for a constant independent of $A\ge2$. Indeed
$\sum_{a<j}\log P_a\le2\log P_{j-1}$, inversion on $G\subseteq\SL(V)$
is polynomial of bounded degree by cofactors, and the adjoint action and the
monomials have bounded degree. The initial projector has height
$\exp(O(U+R))=P_1^{o(1)}$, which also handles $j=1$.
This stabilizer is proper since the geometric orbit of an evaluation
column in $U_0$ spans $W_{e,j-1}$, of dimension $n>j$. It contains
the center. Its equations have bounded complexity, hence it has
boundedly many geometric components by B\'ezout. Its Lie algebra is
given by the linear conditions of preserving $U_0$ inside $\Lie H_{j-1}$.

Clear each column of $D=[w^{(1)}\ \cdots\ w^{(j)}]$ separately.
Choose $j$ row indices $I$ with $\det D_I\ne0$. The equations
\[
 (\det D_I)x_b-D_b\operatorname{adj}(D_I)x_I=0\qquad(b\notin I)
\]
cut out $U_0$, since the coefficients of a vector in this basis must
be $D_I^{-1}x_I$. Let $E$ be this system's matrix. Its entries are
bounded by fixed powers of the bound for $D$. The remaining Lie
equations are $E\,d\rho_e(Y)D=0$ in the full ambient monomial
representation $\rho_e$. No basis of the transported $W_{e,j-1}$
enters the height. By Lemmas~\ref{increase} and~\ref{minors} the Lie height of the stabilizer is bounded by
$\exp(O(U+R))$ at $j=1$ and $P_{j-1}^{C'}$ at $j>1$. In particular
it is at most $P_j$ after choosing $A>C'$ and taking $X$ large.
Neither the target subspace nor the height of a chosen transporter
occurs in this bound. Each component with a rational point is a rational
translate of the identity component. The conditional probability is
$O_e(P_j^{-c_0})$, proving the recurrence. It gives
$\alpha_j\ll_e P_1^{-c_0/j!}$ for $1\le j<n$. Conditioning on
$\gamma_n$ pulls any proper subspace back to one of dimension at most
$n-1$, proving the assertion. When $n=1$ the constant monomial
alone suffices.
\end{proof}

\subsection{Reduction at a random prime}
Put $W=(\Lambda+U)^3$, $P_*=\exp W$. Let $\cP_*$ be the set of allowed split
primes in $[P_*,2P_*]$. Use the same simultaneous splitting field
and exceptional integer as in Section~\ref{escape}. In
Lemma~\ref{primes}(ii) we may take $Y=O(\log X)$, so
$\log(CY)=O(1+\Lambda)=o(W)$. Thus $|\cP_*|\gg P_*/\log P_*$
even after deleting at most $\Lambda$ primes. Choose $p$ uniformly
from the remaining set.
For a matrix $\gamma$ integral at $p$ in the rational transporter
from $M$ to $M'$ put
\[
 T_p^{M',M}(\gamma)=
 \operatorname{pr}_{\ad}\big(c(p,M')^{-1}\gamma c(p,M)\big)\bmod p^h .
\]

\begin{lem}[Local transport between two markings]\label{transportlaw}\leavevmode
\begin{parts}
\item For every such $\gamma$, $T_p^{M',M}(\gamma)$ is defined
in $K_h(p)$.
\item For successive transporters the reductions satisfy
$T_p^{M'',M}(\gamma'\gamma)=
T_p^{M'',M'}(\gamma')T_p^{M',M}(\gamma)$.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} The element inside the projection belongs to the split model of
$H(\Z_p)$. Indeed for a representative $\delta$ of $M$ the chosen
frame has the form $\delta h_p b_p$ with $h_p\in H(\Q_p)$ in the
original rational group. Writing $c(p,M')$ similarly, the transporter
condition puts the displayed ratio in $b_p^{-1}H(\Q_p)b_p$, and
integrality follows from the closed model. This works for any such
matrix, even if consecutive steps come from different samples.

\pfpart{ii} The factors $c(p,M')$ and $c(p,M')^{-1}$ cancel before
the adjoint projection and reduction, both of which are homomorphisms.
We abbreviate the resulting maps by $T_p$ when the endpoints are fixed.
\end{proof}

Fix all reference frames before sampling $p$. The law of a product
of rational matrices will be sampled before reduction. In particular
its probabilities cannot be chosen as functions of the reduction
prime. Total variation
for equal masses means half their $\ell^1$ distance.

\begin{prop}[Uniform mixing at a random prime]\label{reduction}
Fix $h,C_0,c_0$ as above. For some fixed integer $K$ and all sufficiently
large fixed $A$, use $K$ successive scales as in Lemma~\ref{product} with
$e^{\Xi/5}\le\log P_1$ and $\log P_K\le e^{\Xi/2}$. Assume the same
height and coset bounds on independent matrices in successive fixed
transporters, with denominators prime to every $p\in\cP_*$. Let
$\lambda_{p,F}$ be the law of $T_p(\gamma_K\cdots\gamma_1)F$ for any
deterministic starting frame $F\in K_h(p)$. Both the matrix laws and the markings are fixed before drawing $p$.
All implicit constants below are uniform in these laws, the
markings and the choice of the deleted primes, with the model list
and the constants in the hypotheses fixed. With $u_p^+$ uniform on $I_h(p)$, the following hold.
\begin{parts}
\item The expected distance, maximized over the starting coordinate
inside the average, satisfies
\begin{equation}\label{uniform-start}
 \E_p\sup_{F\in K_h(p)}
 \|\lambda_{p,F}-\lambda_{p,F}*u_p^+\|_{\rm TV}\ll P_*^{-1/4}.
\end{equation}
\item The smoothed law has density at most $[K_h(p):I_h(p)]$ relative
to uniform probability $u_p$ on $K_h(p)$.
\end{parts}
\end{prop}
\begin{proof}
\pfpart{i} Take the degree bound $e$ in Lemma~\ref{detection}, replacing it
by the maximum for the finite list. The number $n$ depends only on
this degree and the geometric adjoint representation. In particular
it is constant along a chain of transporters. Work with a block of
$n$ consecutive factors, renumbering its endpoints as $M,M'$
and using the projector for $M$. Write $\gamma$ for its product,
$Y(\gamma)=\Ad(\gamma)P_0^\ad$ and $w(\gamma)$ for the full column
of monomials in $Y(\gamma)$ of degree at most $e$.

\step{A rational test chosen before reduction}
Draw $n$ independent copies of the product. The probability that the
$n$ columns are linearly dependent over $\Q$ is $\ll P_1^{-c}$ by
Lemma~\ref{product} and successive exposure, using the first scale
of the entire sequence as a lower bound. More precisely, exposing
one copy at a time, at the first dependence the new column belongs
to a proper subspace fixed by the previous copies. Condition on the previous copies and sum over the $n$ draws. For a linearly independent tuple
choose its first nonzero $n$-row minor in a fixed ordering. The
minor is rational and, in lowest terms, its numerator $m\ne0$
satisfies $\log |m|\ll\log P_K$. Indeed
$\sum_{i\le K}\log P_i\le2\log P_K$ and the projector has height
$\exp(O(U+R))$. Neither the tuple law nor this choice of minor
uses $p$ or its local frames.

\step{The dimension needed in finite characteristic}
Fix a candidate prime $p$. In the split Lie lattice the trace
pairing restricted to the derived algebra is perfect outside the
fixed exceptional set, by nondegeneracy in characteristic zero and
the finite model list. Transport to the two marked lattices by
$\Ad(c(p,M))$ and $\Ad(c(p,M'))$, respectively. These are integral
isomorphisms. In the resulting bases, with the derived algebra first
and its orthogonal complement second, the matrix $Y(\gamma)$ is
\[
 \begin{pmatrix}
 \Ad_{\rm der}(c(p,M')^{-1}\gamma c(p,M))&0\\
 0&0
 \end{pmatrix}.
\]
This also proves $p$-integrality of the projector, regardless
of denominators in the small rational basis used to compute it.
Indeed the transported derived Lie lattice is a direct summand
with perfect Gram matrix at $p$. Left and right multiplication by
the two basis changes, with their inverses, preserve the complete
space of polynomials of degree at most $e$ over $\Z_p$. Dualizing,
the change on evaluation columns is invertible even after reduction.
The small rational basis is used only to bound heights.

Let $V_p$ be the span over $\overline{\F}_p$ of the columns obtained
by putting all geometric points of $\cA$ in this upper block in its
adjoint representation. We need only $\dim V_p\le n$. Otherwise
choose $n+1$ independent such columns. Their points are defined over
a common finite extension of $\F_p$ and lift by smoothness to the
ring of integers of the corresponding unramified extension of $\Q_p$.
A minor witnessing independence stays nonzero after lifting. This
contradicts the characteristic-zero dimension $n$, since over an
algebraic closure the transporter in these coordinates gives the
entire adjoint group in the upper block. The latter assertion uses
surjectivity of $H\to H^\ad$ over an algebraically closed field only.

For a coset as in Lemma~\ref{detection} its separating polynomial
is a linear functional on the monomial column, nonzero on $V_p$.
Consequently $n$ products reducing to this coset have dependent
columns modulo $p$. This implication holds simultaneously for all
cosets, even if the finite-characteristic span has smaller dimension.

\step{Averaging the exceptional primes}
On a linearly independent rational tuple, dependence modulo $p$ forces
$p\mid m$. Indeed the chosen minor is a determinant of $p$-integral entries
by the preceding argument. In lowest terms its denominator is a
$p$-unit. Each prime dividing the numerator costs at least $\log P_*$
in $\log |m|$.
Write $\mathcal P$ for the remaining candidate set after deletions,
and $b(p)$ for the probability of dependence modulo $p$ for the
given block. For a tuple $\mathbf z$ independent over $\Q$ write
$m(\mathbf z)$ for the numerator just chosen. Conditioning first
on the tuple bounds the contribution from these tuples by
\[
 \frac{1}{|\mathcal P|}\,
 \E_{\mathbf z}\!\left[
    \one_{\{\text{independent over }\Q\}}
    \frac{\log |m(\mathbf z)|}{\log P_*}\right],
\]
where the integrand is defined to be zero for dependent tuples.
Adding the probability of dependence over $\Q$ now gives
\[
 \E_{p\in\mathcal P} b(p)
 \ll P_1^{-c}+\frac{\log P_K}{|\mathcal P|\log P_*}
 \le P_*^{-1/2}
\]
for large $X$. Indeed $\log P_K\le e^{\Xi/2}=P_*^{o(1)}$, whereas
$\log P_1\ge e^{\Xi/5}\gg W$ with ratio tending to infinity.
Even $|\mathcal P|\gg P_*^{99/100}$ suffices. Except for a proportion
$O(P_*^{-1/4})$ of primes, $b(p)\le P_*^{-1/4}$. At every such
prime the mass of every tested coset is at most $P_*^{-1/(4n)}$.
Indeed the event for $n$ independent copies to hit one prescribed
coset implies dependence, whatever the coset. Thus the \emph{supremum}
of the $n$-th powers of these masses is bounded by $b(p)$.
There is no loss proportional to the number of subgroups or cosets.

Split the level-$h$ law over the boundedly many cosets of $I_h(p)$.
Pieces of mass less than $p^{-1/(20n)}$ contribute $O_G(p^{-1/(20n)})$
to operator norm. Translate each other piece into $I_h(p)$ and normalize.
The mass of a tested coset after this normalization is at most
$P_*^{-1/(4n)}p^{1/(20n)}\ll p^{-1/(5n)}\le p^{-1/(6n)}$
for large $p$. Indeed a tested coset translates back to one of the
cosets just bounded in $K_1(p)$. In $\ell^2(K_h(p))$ let $P^+$
denote right averaging by $u_p^+$. By normality its image is the
space of invariants under left $I_h(p)$ and its kernel is stable by
all left translations. On this kernel Lemma~\ref{expansion} applies
to every large normalized piece, and translation back is unitary.
Adding the small pieces gives norm at most $p^{-c}$ after decreasing
$c>0$ if necessary. More precisely, if $c_{\rm exp}$ is the
exponent in Lemma~\ref{expansion}, we may take
$c=\tfrac12\min(c_{\rm exp},1/(20n))$. The large pieces have total
weight at most one. The total weight of the small pieces is at most
$[K_h(p):I_h(p)]p^{-1/(20n)}$.

Take $l$ independent blocks with $cl>dh/2+1$, where $d=\dim\cA$,
and $K=nl$. Here the exponent $c$ in the operator estimate comes from
Lemma~\ref{expansion} with $\delta=1/(6n)$ and the small pieces. It
does not depend on $A$ or the exponent in Lemma~\ref{product}. We can
therefore fix $K$ before increasing $A$. Outside a proportion $O(P_*^{-1/4})$ of primes all blocks
satisfy the bound. Since the blocks are independent their convolution
operators multiply in the prescribed order. As $P^+$ commutes with
left convolution and $\|(1-P^+)\delta_F\|_2\le1$, Cauchy--Schwarz
gives
\[
 \sup_F\|\lambda_{p,F}-\lambda_{p,F}*u_p^+\|_{\rm TV}
 \le \tfrac12 |K_h(p)|^{1/2}p^{-cl}\ll_h p^{dh/2-cl}.
\]
On exceptional primes use the trivial bound one. In particular the
supremum over starting frames can be taken inside the prime average.

For a common length over all models use the largest
required length, placing any extra factors after the last full block.
They act by contractions commuting with right averaging.

\pfpart{ii} Convolution with $u_p^+$ averages a point mass at $F$
uniformly over the coset $F I_h(p)$, whose uniform probability
under $u_p$ is $[K_h(p):I_h(p)]^{-1}$. This proves the assertion
for a point mass. A probability is a convex combination of point masses.
\end{proof}

\begin{cor}[Mixtures with local starting data]\label{mixture}
For each fixed auxiliary experiment let $\omega$ range over paths
with a subprobability $\xi$ independent of $p$. Given $\omega$, use
independent matrices as in Proposition~\ref{reduction}, with laws
depending on $\omega$ but independent of $p$. Allow the starting law
$\theta_{p,\omega}$ to depend on both, independently of the matrices
conditionally on $(p,\omega)$. If $b_0(\omega)$ is any terminal label,
put
\[
 L_p=\sum_\omega\xi(\omega)\delta_{b_0(\omega)}\otimes
       \sum_F\theta_{p,\omega}(F)\lambda_{p,F}^{\omega}.
\]
Write $\overline L_p$ for the result of convolving the frame coordinate
with $u_p^+$. Then
\begin{parts}
\item $\E_p\|L_p-\overline L_p\|_{\rm TV}\ll P_*^{-1/4}$,
\item $\overline L_p\le [K_h(p):I_h(p)]\,(L_p)_{\rm label}\otimes u_p$.
\end{parts}
\end{cor}
\begin{proof}
\pfpart{i} By the triangle inequality the left hand side of (i) is at most
\[
 \sum_\omega\xi(\omega)\,
 \E_p\sup_F\|\lambda_{p,F}^{\omega}-
                        \lambda_{p,F}^{\omega}*u_p^+\|_{\rm TV}.
\]
Apply \eqref{uniform-start} separately on each path. This ordering
requires no common set of good primes over the paths.

\pfpart{ii} At fixed $p$ and label, sum the pointwise bound of
Proposition~\ref{reduction}(ii) against all the indicated starting
probabilities and path masses. These weights sum to the label marginal.
\end{proof}

\section{Information in the finite frames}\label{entropy}
For fixed $X$ choose the scales and take the union of all candidate
target and auxiliary primes. It is a finite set. Insert the frames
of Proposition~\ref{frames} once, with one reference sample, and
write $\mu$ for the law on this lifted space. All candidate sets in this section
are deterministic. Once the simultaneous frames are inserted,
$\mu$ stays fixed throughout the argument. Drawing an auxiliary or target prime subsequently
selects a coordinate in this one space. Choose $c(p,M)$ at
each candidate target prime for every retained marking by
Lemma~\ref{coarse}(iii). Throughout we use the same real section
and the simultaneous transition at all places of
Proposition~\ref{frames}(i),(iv).

Fix $h\ge1$. For $p\in\cP_*$ and $j(x)\le R$, let $F_p(x)\in K_h(p)$
be the adjoint image of $c(p,M_x)^{-1}g_p(x)$ modulo $p^h$. Put
$F_p(x)=1$ on $j(x)>R$. Let $\cB_0$ record a measurable label of the
real section and marking of range at most $M$, together with
$F_{p_1},\ldots,F_{p_s}$ for previously fixed distinct target primes.
The real label distinguishes $j>R$ and specifies $M_x$ on $j\le R$.
Choose it independently of the next prime $p$. Average over remaining
primes by $\E_p$.

For the rest of this section require $0\le s\le\Lambda$ and
$\log M\le W/\Xi$. Write $\mu_{\cB_0,F_p}$ for the joint law and
$\mu_{\cB_0}$ for its marginal. Our objective is
Theorem~\ref{information} below.

\subsection{Choice of auxiliary primes}
Use Shannon entropy $H$ with natural logarithms, mutual information $I$
and relative entropy $\KL$. All random variables to which these are
applied have finite ranges for fixed $X$.

Take $b_*$ to bound the exponents on $V$ and $\lieg$ at both auxiliary and
target places, as is possible by the finite model list. Set
$h_{\rm aux}=2b_*+2$, $C_0=b_*+2$, $c_0=1/20$ and fix $K$ as in
Proposition~\ref{reduction}. Choose $A$ large enough there, enlarging
also in terms of $h_{\rm aux}$. Use the scales
\[
 \log Q_j=A^{j-1}e^{\Xi/5},\qquad \log Q_j\le e^{\Xi/2}.
\]

Cut the indices into disjoint consecutive blocks of length $K$, omitting
the last incomplete block. In this section $K$ is the fixed block
length, unrelated to the base field. Costs involving the block
average may depend on both $A$ and $K$. These constants are chosen
before $X$ varies.
At each scale choose $q_j$ independently and uniformly among the
allowed split primes $\mathcal S_j$ in $[Q_j,2Q_j]$, independently
of $x,p$. Use $D_{q_j}(x)=g_{q_j}(x)\bmod q_j^{h_{\rm aux}}$.
For a block $J$ let $\cB$ record $\cB_0$ and the $D_{q_i}$ of all
preceding blocks. The function $\cB$ remains fixed at every step of
$J$. Its values on the two ends of a transition can differ.
Its definition contains no selected primes or observed frames from
that block. In particular the previously inserted local coordinates
do not reveal which prime will be sampled.

\begin{lem}[Entropy across scales]\label{entropyblock}
Fix all candidate frames and the real label before choosing
the auxiliary primes or a uniform full block $J$.
\begin{parts}
\item There are $\gg_{A,K}\Xi$ full blocks, with disjoint intervals
also disjoint from the target interval.
\item For every fixed $p$, the mutual information obeys
\begin{equation}\label{blocks}
 \E_{J,(q_i)}\sum_{j\in J} I_\mu(F_p;D_{q_j}\mid\cB)\ll_{h,A,K} W/\Xi .
\end{equation}
\item For every $j\in J$ the range of $\cB$ has at most $Q_j^{1/1000}$
elements.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} There are $1+\lfloor 3\Xi/(10\log A)\rfloor$ scales and hence $\gg_{A,K}\Xi$
full blocks. As $W=o(e^{\Xi/5})$, every auxiliary interval is disjoint
from the target interval for large $X$, and successive auxiliary
intervals are disjoint.
In fact $A^{j-1}\le\exp(3\Xi/10)$ is the exact criterion for a
scale, and the ratio of successive left endpoints is $Q_j^{A-1}$
which eventually exceeds two. Lemma~\ref{active} ensures nonempty
prime sets.

\pfpart{ii} Fix the prime indices. For each $p$ and choice of the auxiliary primes, the
chain rule gives
\[
 \sum_J I_\mu(F_p;(D_{q_i})_{i\in J}\mid\cB)
 \le H_\mu(F_p)\le d_Gh\log p+O_h(1).
\]
The sum telescopes to the entropy conditional on $\cB_0$ minus
the entropy conditional also on the entire ordered list. For each
$j\in J$, discarding all other coordinates of that block can
only decrease conditional mutual information. Sum over the $K$
positions and divide by the number of full blocks, which is
$\gg\Xi/(K\log A)$ for large $X$. The result is
$O_h(K^2(\log A)W/\Xi)$. Now average over the prime choices. This proves \eqref{blocks}.
In \eqref{blocks} all within-block primes were held fixed for the
entropy calculation. Each summand on the left depends on those
choices only through its own $q_j$. We can therefore average each
summand over a fresh $q_j$ at its step.

\pfpart{iii} Bound the number of possibilities for each earlier coordinate by the number of matrices in its ambient finite matrix space. The logarithm of the total number of labels is bounded by
\[
 \log M+O_h(s\log P_*)+O(h_{\rm aux})\sum_{i<\min J}\log Q_i .
\]
The sum is at most $\log Q_{\min J}/(A-1)$, explaining the enlargement
of $A$. The first two terms are $O_h(\Lambda W)=o(e^{\Xi/5})$
since $U\ge\Lambda$, $W\le8U^3$ and $e^{\Xi/5}=U^{\eta/5}$
with $\eta\to\infty$.
The total discard bound below uses the number of pairs of values
of this one label, with all preceding primes fixed.
\end{proof}

\subsection{The label of a transition}

At $j\in J$ take a transition as in Section~\ref{escape} with random
$q=q_j$, $a=a_q$. If retained, record
$E_j=(q,a,\gamma,\cB(y))$. Discard also all pairs $(\cB(x),\cB(y))$
whose retained mass averaged over $q$ is less than $Q_j^{-1/100}$.
Concretely the mass tested here is
\[
 m_j(b,b')=\E_{q_j}\mu\{x:\cB(x)=b,\ \cB(xa_{q_j})=b',
                       \ j(x),j(xa_{q_j})\le R\}.
\]
A surviving pair retains its entire mass $m_j(b,b')$. This convention
is essential when dividing by a pair probability below.
Use one failure symbol for all discards. The decision is independent of $p$. Write $\cB'=\cB(y)$
on success.

\begin{lem}[Deletion and the cost of a single edge]\label{edgecost}\leavevmode
\begin{parts}
\item The failure probability is at most $2\tau_R+Q_j^{-1/200}$.
On success the endpoint frame satisfies
\begin{equation}\label{update}
 F_p(y)=T_p(\gamma)F_p(x).
\end{equation}
\item For a single step starting with law $\mu$,
\begin{equation}\label{labelcost}
 I(F_p(x);E_j\mid\cB(x))
 \le \E_{q_j}I_\mu(F_p;D_{q_j}\mid\cB)+O(1+R+\log M).
\end{equation}
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} Discarding either endpoint beyond the cutoff costs at most
$2\tau_R$ by invariance. The additional deletion is a disjoint union
over at most $Q_j^{2/1000}$ label pairs by Lemma~\ref{entropyblock}(iii).
Each costs less than $Q_j^{-1/100}$, giving the stated bound.
On success $p\ne q$, so $g_p(y)=\gamma g_p(x)$. Insert
$c(p,M_x)c(p,M_x)^{-1}$ between the two factors after multiplying
on the left by $c(p,M_y)^{-1}$. Lemma~\ref{transportlaw} and
reduction modulo $p^h$ give \eqref{update}.

\pfpart{ii} Let $D=D_q(x)$. The failure symbol need not reveal $q$.
Enlarge the observation $E_j$ to $(q,a,D,E_j)$ even on failure.
By data processing this can only increase the conditional mutual
information. The chain rule and the bound of mutual information by
the entropy of the observed variable then bound the left side by
\[
 I(F_p;q,a\mid\cB)+I(F_p;D\mid\cB,q,a)
     +H(E_j\mid\cB,q,a,D).
\]
The first term vanishes since $q,a$ are independent of $x$, and the
second is exactly the average in \eqref{labelcost}. Given $q,a$
and $D_q(x)$ the possible $\gamma$ on success lie in a single left
$(G(\Q)\cap\SL(V_\Z))$-orbit. For any two, $\gamma_1\gamma_2^{-1}$ is integral
away from $q$. At $q$ it equals
\[
 g_q(y_1)a^{-1}\big(g_q(x_1)^{-1}g_q(x_2)\big)a\,g_q(y_2)^{-1}.
\]
The parenthesized term is congruent to one modulo $q^{h_{\rm aux}}$.
Conjugation loses at most $2b_*$ powers of $q$, so this ratio is
integral as well. At infinity both matrices and their
inverses have norm $\ll2^{2R}$, giving at most $\exp(O(1+R))$
integral ratios. Given the real part of $\cB'$ with at most $M$ choices,
its finite part is determined by $\cB(x),\gamma$ and that real part.
Use \eqref{update} at earlier target primes and left multiplication
by $\gamma$ on earlier auxiliary frames. Failure adds at most a constant
to the entropy bound. The chain rule proves \eqref{labelcost}.
\end{proof}

\subsection{Two probability laws on paths}
For a fixed remaining prime $p$ put $Z=(\cB,F_p)$ with law $\mu_Z$.
Here and in the two propositions that follow we fix the block
and the preceding auxiliary primes when defining transition
probabilities. Let $P_j$ be the original one-step probability,
including the independent choice of $q_j$. Each kernel is computed
from a fresh one-step experiment with original input law $\mu$.
This is a definition of two Markov laws. It asserts no Markov
property for an actual sequence of observed frames. Use the two kernels
\[
 K^1_j(e\mid b,z)=P_j(E_j=e\mid \cB=b,F_p=z),\qquad
 K^0_j(e\mid b)=P_j(E_j=e\mid\cB=b).
\]
The failure symbol is part of the alphabet. Both paths start with
law $\mu_Z$ and stop at first failure. At step $j$ the path with
law $\Prob_i$ samples $e$ from $K^i_j$. On success
$e=(q,a,\gamma,b')$ the common update is
\[
 (b,z)\longmapsto
 \big(b',T_p^{M(b'),M(b)}(\gamma)z\big),
\]
where $M(b)$ is the marking read from a retained label, as in
Lemma~\ref{edgecost}(i).

At a conditioning value of zero probability use sure failure.
Under $\Prob_0$ a pair $(b,z)$ with $\mu_Z(b,z)=0$ but
$\mu_{\cB}(b)>0$ still uses $K^0_j(\cdot\mid b)$, since it conditions
only on $b$. The update is defined on the entire group. Neither
construction requires that the sequence of edges be realized by a
single point of the original space.

\begin{prop}[Survival and relative entropy of paths]\label{pathone}\leavevmode
\begin{parts}
\item At every step under $\Prob_1$ the surviving state measure
is bounded above by $\mu_Z$. At the end, for every set $D$,
\begin{equation}\label{survive}
 \Prob_1(\text{success throughout},\ Z_{\rm end}\in D)
 \ge\mu_Z(D)-O_K((\log X)^{-3}).
\end{equation}
\item Under the uniform choice of block and the preceding prime choices,
for every fixed $p$ we have
\begin{equation}\label{pathcost}
 \E\KL(\Prob_1\Vert\Prob_0)\ll_{h,A,K} W/\Xi .
\end{equation}
\end{parts}
\end{prop}
\begin{proof}
\pfpart{i} Write $S^1_j$ for the substochastic transition matrix on $Z$
obtained by retaining only the successful edges of $K^1_j$. Invariance
under each $a_q$ gives, for every set $D$ of states,
\[
 (\mu_Z S^1_j)(D)
 =P_j(\text{success},\ Z(y)\in D)\le\mu_Z(D),\qquad
 \|\mu_Z-\mu_Z S^1_j\|_1\le e_j:=2\tau_R+Q_j^{-1/200}.
\]
Let $\xi$ be the unnormalized law at any surviving step. Starting
at $\xi=\mu_Z$, induction gives $\xi\le\mu_Z$ and
\[
 0\le\mu_Z-\xi S^1_j
   =(\mu_Z-\mu_Z S^1_j)+(\mu_Z-\xi)S^1_j,\qquad
 \|\mu_Z-\xi S^1_j\|_1\le e_j+\|\mu_Z-\xi\|_1 .
\]
Since the block length is fixed and $\log Q_1\gg\Lambda$ with ratio
tending to infinity, $\sum_{j\in J}e_j\ll_K(\log X)^{-3}$. Thus
\[
 \mu_Z(D)-\Prob_1(\text{survival},Z_{\rm end}\in D)
    \le\sum_{j\in J} e_j,
\]
as asserted.

\pfpart{ii} The relative entropy chain rule on full paths including the edge labels
gives
\[
 \begin{aligned}
 \KL(\Prob_1\Vert\Prob_0)
 &=\sum_{j\in J}\int
   \KL(K^1_j(\cdot\mid b,z)\Vert K^0_j(\cdot\mid b))\,d\xi_j(b,z)\\
 &\le\sum_{j\in J} I(F_p(x);E_j\mid\cB(x)).
 \end{aligned}
\]
Here $\xi_j\le\mu_Z$ is the surviving input subprobability for
step $j$ under $\Prob_1$. To see the identity, include all edge labels
in a path. On a path of positive $\Prob_1$ mass the density ratio is
the product of the ratios $K^1_j(e\mid b,z)/K^0_j(e\mid b)$ through
the first failure inclusive, or through the last step on survival.
After taking logs and conditioning each term on its history we get
the displayed sum with the unnormalized input masses. Indeed
$K^0_j(e\mid b)=\sum_z\mu_Z(z\mid b)K^1_j(e\mid b,z)$
when $\mu_{\cB}(b)>0$, writing $\mu_Z(z\mid b)$ for the conditional
frame law. This ensures absolute continuity on every reached
$\Prob_1$-state. After failure all later steps may be padded with
a deterministic symbol in both laws. The initial law and the
deterministic updates cost zero. If the kernel divergence is infinite
at an unreachable state, its integral there is by definition zero. Replacing $\xi_j$ by $\mu_Z$ in
the sum of nonnegative divergences gives conditional mutual
information. Average over the block and preceding primes, using
\eqref{blocks}, \eqref{labelcost} and
$1+R+\log M\ll W/\Xi$. This gives \eqref{pathcost}.
\end{proof}

\begin{prop}[Conditional independence in the auxiliary law]\label{pathtwo}
Fix the block and the preceding auxiliary primes. Let $L_p^i$ be the
successful terminal subprobability on $(\cB_0,F_p)$ under $\Prob_i$.
Let $Q_p=\mu_{\cB_0}\otimes u_p$.
\begin{parts}
\item Under $\Prob_0$ the successful label path has a law independent
of $p$. Given such a path, the matrices are independent of one another
and of the starting frame, with individual laws independent of $p$.
\item Every conditional matrix law in (i) satisfies the hypotheses
of Proposition~\ref{reduction}, with $C_0=b_*+2$ and $c_0=1/20$.
\item There exists a subprobability $\bar L_p^0$ of the same mass
as $L_p^0$ satisfying
\begin{equation}\label{independent}
 \bar L_p^0\le C_G Q_p,\qquad
 \E_p\|L_p^0-\bar L_p^0\|_{\rm TV}\ll P_*^{-1/4}.
\end{equation}
The bound is uniform in the fixed block and preceding primes.
\end{parts}
\end{prop}
\begin{proof}
\pfpart{i} Under $\Prob_0$ the successful path of $\cB$-labels has a law independent
of $p$. Given this path and success, the matrices are independent of
one another and of the initial frame. Indeed, let $b^0,\ldots,b^K$ be
the labels, $z$ the initial frame and $j_i$ the $i$-th index of the
block. The joint mass of this successful path, the initial frame
$z$ and specified matrices $\gamma_i$ is
\[
 \mu_Z(b^0,z)\prod_{i=1}^K
 P_{j_i}(\gamma=\gamma_i,\ \cB'=b^i,\ \text{success}\mid b^{i-1}).
\]
Each factor in the product sums over $q,a$ with the prescribed
matrix and output label, and is independent of $p$. Summing over $z$
removes the remaining dependence. On a path of positive mass the
normalizing factor is $\mu_{\cB}(b^0)$ times the product of the
corresponding edge probabilities given their input labels. Dividing
therefore gives the initial law $\mu_Z(\cdot\mid b^0)$ times the
product of the separate edge laws conditioned on the two labels and
success. Explicitly, the factor for the $i$-th matrix is
\[
 \frac{P_{j_i}(\gamma=\gamma_i,\ \cB(x)=b^{i-1},
                  \ \cB(y)=b^i,\ \text{success})}
      {m_{j_i}(b^{i-1},b^i)}.
\]
The input-label probability cancels because it occurs in both
conditional probabilities. This formula applies only on a successful
label path of positive mass. It averages over $q_{j_i}$ even after
the labels have been prescribed. Conditioning instead on the full
edge data, or choosing a new prime after observing the conditional
matrix, would not justify this application of the coset estimate.

\pfpart{ii} For a fixed successful edge
$(b,b')$ at index $j$ put
$A_{bb'}=\{\cB(x)=b,\ \cB(y)=b',\ \text{success}\}$ in the original
one-step experiment averaged over $q_j$. On this event $b$ specifies
the input marking $M$. Apply Theorem~\ref{coset} to the
unconditional numerator and use the deletion threshold in the
denominator. For every allowed coset $sP_0(\Q)$,
\[
 \begin{aligned}
 \Prob(\gamma\in sP_0(\Q)\mid A_{bb'})
 &\le\frac{\Prob\{j(x),j(y)\le R,\ M_x=M,\ \gamma\in sP_0(\Q)\}}
             {\Prob(A_{bb'})}\\
 &\ll Q_j^{-1/10+1/100}\le Q_j^{-1/20}
 \end{aligned}
\]
for large $X$. This estimate uses the joint edge mass, without dividing
a second time by the input mass. Since the denominator divides
$q^{b_*}$ and the real norm is $\ll2^{2R}$, the matrix height is
$\ll(2Q_j)^{b_*}2^{2R}\le Q_j^{C_0}$ for large $X$. The denominator
is prime to every target prime. The markings on the path prescribe
fixed transporters. This verifies all the hypotheses of
Proposition~\ref{reduction} for the conditional matrix laws.
In particular the conditioning has not fixed the auxiliary prime.
For $q\in\mathcal S_j$,
\[
 P_j(q_j=q\mid A_{bb'})\le
 \frac{Q_j^{1/100}}{|\mathcal S_j|}
 \ll Q_j^{-98/100}.
\]
This uses only $|\mathcal S_j|\gg Q_j^{99/100}$ and does not require
the conditional choice to remain uniform.

\pfpart{iii} For $\Prob_0$ the successful label kernel is
\[
 S_j^0(b,b')=\frac{m_j(b,b')}{\mu_{\cB}(b)}
                 \one_{\{m_j(b,b')\ge Q_j^{-1/100}\}}
\]
with zero rows at null labels. Summing the numerator over $b$
gives at most $\mu_{\cB}(b')$ by invariance of the full transition.
Thus $\mu_{\cB}S_j^0\le\mu_{\cB}$ and after iteration and projection
$(L_p^0)_{\cB_0}\le\mu_{\cB_0}$. This argument on $\Prob_0$ controls
only the label marginal. A pointwise bound by $\mu_Z$ for its joint
law would not follow.

Take $\xi(\omega)$ to be the successful path mass of
$\omega=(b^0,\ldots,b^K)$ under $\Prob_0$, summed over the initial frame
and edge data. The conditional factorization above puts $L_p^0$ exactly
in the setting of Corollary~\ref{mixture}, with terminal label the
projection of $b^K$ onto $\cB_0$.
The smoothed bound there and the marginal domination give the first
inequality of \eqref{independent} with a constant bounding the index.
The variation estimate gives the second, separately for the fixed
block and preceding primes. This factorization is used under
$\Prob_0$ alone.
\end{proof}

\subsection{Returning from the stopped paths}
\begin{lem}[Entropy with a failure event]\label{stopped}
Let $\mathsf P_1,\mathsf P_0$ be probability measures on a finite
space with a common output map into a finite set or a failure symbol.
Let $L^1,L^0$ be their output measures restricted to success.
Let $\nu,Q$ be probability measures on the output set, with
$\ell=d\nu/dQ\le B$, $B\ge1$. Suppose
\[
 L^1\le\nu,\qquad 1-L^1(1)\le e,\qquad
 \bar L^0\le C Q,\qquad \|L^0-\bar L^0\|_{\rm TV}\le d ,
\]
where $L^1(1)$ denotes total mass and $\bar L^0$ has the mass of $L^0$.
Then for $0<a\le1$,
\[
 a\KL(\nu\Vert Q)
 \le\KL(\mathsf P_1\Vert\mathsf P_0)+ae\log B+
          \log(1+2C+B^a d).
\]
\end{lem}
\begin{proof}
Set $V=a\log\max(1,\ell)$ on success and zero on failure, defining
$\ell=0$ on null outputs. Its expectation under $\mathsf P_1$ is
at least $a\KL(\nu\Vert Q)-ae\log B$, by positivity and the mass
bound on $\nu-L^1$. On success the exponential lies between $1$
and $B^a$. Integrating it against $L^0$ instead of $\bar L^0$
costs at most $B^a d$ by equal mass. Its integral against $Q$ is at
most $1+\int\ell^a\,dQ\le2$. Including failure now gives
$\E_{\mathsf P_0}\exp(V)\le1+2C+B^a d$.
The variational inequality
$\E_{\mathsf P_1} V\le\KL(\mathsf P_1\Vert\mathsf P_0)
+\log\E_{\mathsf P_0}\exp(V)$ follows by Jensen applied to
$\exp(V)d\mathsf P_0/d\mathsf P_1$ on the support of $\mathsf P_1$,
or is trivial if $\mathsf P_1\not\ll\mathsf P_0$.
\end{proof}

\begin{thm}[Information in the next frame]\label{information}
Fix the preceding target primes. Fix the real label and the
simultaneous frames at all candidate places before drawing the next
target prime, any auxiliary prime, or the block. For a label as above
which distinguishes the cutoff and specifies the retained marking,
uniformly in these choices, if $s\le\Lambda$ and $\log M\le W/\Xi$,
then
\begin{equation}\label{KL}
 \E_p\KL(\mu_{\cB_0,F_p}\Vert\mu_{\cB_0}\otimes u_p)\ll_{h,A,K} W/\Xi.
\end{equation}
\end{thm}
\begin{proof}
Use the choices in Lemma~\ref{entropyblock}. All the intervals
are finite for fixed $X$, so the simultaneous lift exists by
Proposition~\ref{frames}. Sampling the prime of reduction changes
neither the real section nor a previously specified finite frame,
and leaves the auxiliary transition law unchanged. The current block
and its preceding primes are independent of $p$. Each step averages
over a fresh prime of its own interval. The edge deletion rule and
the laws of Proposition~\ref{pathtwo}(i) are defined without access
to $p$. In particular the expectation in Proposition~\ref{pathone}(ii)
and the prime average in Proposition~\ref{pathtwo}(iii) may be taken
in either order, by finite summation with the product probabilities.
Apply Lemma~\ref{stopped} for each fixed prime $p$, block and preceding
primes with path laws $\Prob_i$, successful terminal measures $L_p^i$,
$\nu=\mu_{\cB_0,F_p}$ and $Q=Q_p$. Domination of $L_p^1$ follows by
projection of the surviving state measure, and \eqref{survive} gives
$e\ll_K(\log X)^{-3}$. For positive mass labels the density is
\[
 \ell(b_0,z)=|K_h(p)|\,\mu(F_p=z\mid\cB_0=b_0).
\]
Thus one uniform choice is $B=P_*^{1+d_G h}$ for all large $X$.
Take $a=1/(16(1+d_G h))$. Average the lemma over all choices.
The left side is $a$ times the left side of \eqref{KL}, since the
original joint law for each $p$ does not depend on the auxiliary
choices. Use \eqref{pathcost} and concavity of the logarithm with
\eqref{independent}. This yields
\[
 a\,\E_p\KL(\mu_{\cB_0,F_p}\Vert Q_p)
 \ll_{h,A,K} W/\Xi + W(\log X)^{-3}
       +\log\big(1+2C_G+C' P_*^{1/16-1/4}\big).
\]
Here $C'$ is a uniform positive constant. The last two terms are $O_{h,A,K}(W/\Xi)$ since $\Xi\le\Lambda/2$
and $W\ge\Lambda^3$. This proves \eqref{KL}.
\end{proof}

\part{Spectral estimates and equidistribution}\label{part:global}

\section{Uniform estimates on the derived group}\label{spectral}
For a marking $M$ occurring on $j\le R$, set $S_M=H(M)^\scv$,
$\pi_M:S_M\to G$ the natural map, $m_M$ Haar probability on $[S_M]$
and $K_M=\pi_M^{-1}(K(N))\subset S_M(\A_f)$.

\begin{lem}[Level at a split target]\label{compactlevel}
At a selected split prime $p$ the local factor $K_{M,p}$ is the
full integral compact subgroup in the model transported
by $c(p,M)$.
\end{lem}
\begin{proof}
The composite of the central isogeny and the
closed immersion into $G$ is finite over $\Z_p$. A $\Q_p$-point
whose image is integral therefore extends by the valuative criterion.
This identifies $K_{M,p}$ with the full product of the integral
compact subgroups in the simple factors of the split cover. The
preimage here is taken on the covering group. At no point do we
identify its image with all integral points of the adjoint group.
\end{proof}

\subsection{A volume bound}

\begin{lem}[Mass and multiplicity of a small neighborhood]\label{volume}
For $0<\delta<1$ put
\[
 B_M(\delta)=\{h\in S_M(\R):\|\pi_M(h)-1\|<\delta\}\times K_M
\]
\begin{parts}
\item Its volume in the normalization giving $[S_M]$ volume one
is at least $\exp(-O(1+U+R+\log(1/\delta)))$.
\item Its projection to $[S_M]$ has uniformly bounded multiplicity.
The probability obtained by projecting normalized Haar measure on
$B_M(\delta)$ has density $\ll_G 1/\operatorname{vol}B_M(\delta)$.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} Write $d=\dim S_M$ and choose an integral basis for
$\mathfrak s_\Z=\Lie(H(M)^\der)\cap \operatorname{End}(V_\Z)$ of size
$\le\exp(O(U+R))$ using Lemma~\ref{increase} and the lattice basis
bound, which we spell out. In a rank $d$ Euclidean lattice
spanned over $\R$ by lattice vectors of length $\le B$, take a shortest
nonzero vector $v$. It is primitive and extends to a lattice basis by
the elementary divisor theorem. The orthogonal projection to $v^\perp$
is therefore a lattice of rank $d-1$ in its span and has the projected
spanning vectors of length $\le B$. By induction starting in rank one it
has a lattice basis of lengths $O_d(B)$. Lift these vectors and subtract
nearest integer multiples of $v$, so the components along $v$ have length
at most $\|v\|/2$. The lifts together with $v$ form the desired basis,
since the kernel is $\Z v$. Apply this to the independent integral
vectors supplied by the height bound.

Pull back the invariant differential of top degree on the
derived group giving this basis value one at the identity. The product
of its local measures gives volume one on $[S_M]$ by the Tamagawa
number theorem for simply connected semisimple groups, in the
form stated by Scharlau \cite[Theorem~5]{Scharlau}. Indeed $S_M$ is the
simply connected cover of the derived group and our form is
rational and nonzero, since the covering differential is an
isomorphism over $\Q$. We use $|p|_p=p^{-1}$ and additive volume
one for $\Z_p$. In this normalization there is no extra discriminant
factor since the ground field for $S_M$ is $\Q$. Only the algebraic
part of Lemma~\ref{primes} will be needed in this volume calculation.

\step{The real place}
At infinity take exponential coordinates in
this basis on a box of side $c\delta\exp(-C(U+R))$. The Lie matrix has
norm at most a small multiple of $\delta$. The matrix exponential is
injective there and lifts by the Lie exponential. Its invariant
Jacobian is the absolute determinant of
$(1-e^{-\ad X})/\ad X$. Indeed the differential is taken in the
basis dual to the volume normalization. The determinant is independent
of the chosen basis. In the ambient Hilbert--Schmidt metric
$\|\ad X\|_{\rm op}\le 2\|X\|$, so on a sufficiently small fixed
ball this determinant is bounded below uniformly even for a poorly
conditioned integral basis.

\step{Good finite places}
Apply the algebraic part of Lemma~\ref{primes} to $H(M)$ alone with $Y=O(1+U+R)$.
Outside primes dividing an integer of size $\exp(O(1+U+R))$, including
$N$ and fixed exceptions, the derived group and its simply connected
cover have smooth semisimple models with \'etale central isogeny.
Over an unramified splitting extension use fixed models in the integral
frame of that lemma. Write $\mathcal O$ for the integers of this
unramified Galois extension and $A$ for the coordinate ring of the
flat closure of the embedded derived group over $\Z_\ell$. This
closure commutes with flat base change, by taking the image in the
generic coordinate ring. Over $\mathcal O$ the coordinate ring $B'$
of the split cover is finite over $A\otimes\mathcal O$ and normal
by smoothness. It is the integral closure of $A\otimes\mathcal O$
in $B'[1/\ell]$. Indeed any element of the latter integral over
$A\otimes\mathcal O$ is integral over $B'$ and so belongs to $B'$.
The descent isomorphisms on the generic covers therefore extend
uniquely. The group law identities and cocycle condition hold on
the dense generic fibers, hence everywhere by flatness of the
sources and separatedness of the targets. Faithfully flat descent
of the affine schemes gives the claimed smooth models and finite
\'etale cover. At the identity the closed immersion induces a
surjection of relative cotangent spaces, which splits over the
discrete valuation ring since the target is free. Dualizing gives
the saturated inclusion of Lie lattices.

The lattice at the identity of the embedded model is exactly
$\mathfrak s_{\Z_\ell}=\mathfrak s_\Z\otimes\Z_\ell$, by saturation.
The differential of the \'etale cover preserves this integral
normalization, and the valuative criterion identifies $K_{M,\ell}$
with the integral group since $\ell\nmid N$.

At such a prime $\ell$ smoothness gives surjectivity of reduction.
Each residue class has volume $\ell^{-d}$ since the differential
generates the integral top forms. We show that the volume
is $1+O_G(\ell^{-2})$ by counting points of the special fiber.
For a connected smooth algebraic group over the finite field with
Frobenius $F$, the action $x\cdot y=xyF(x)^{-1}$ on geometric
points has open orbits. The orbit maps have invertible differential
because $dF=0$. Connectedness gives just one orbit. In particular
$x\mapsto x^{-1}F(x)$ is surjective. Choose a Borel subgroup with
a maximal torus over the algebraic closure. If its pair is sent
by $F$ to its conjugate by $c$, conjugate the pair by $x$ with
$x^{-1}F(x)=c^{-1}$. This gives a rational pair. If a rational flag is represented by $gB$ for this
Borel $B$, then $g^{-1}F(g)\in B$. Taking $b\in B$ with
$bF(b)^{-1}=g^{-1}F(g)$ makes $gb$ rational. Thus every rational
flag has exactly $|B(\F_\ell)|$ rational lifts.

Denote by $\sigma$
the permutation of simple roots by Frobenius after removing the field
factor. The normalized torus order is
$\det(1-\sigma/\ell)=1-\Tr(\sigma)/\ell+O_G(\ell^{-2})$ since the
simple roots span the rational character space. Indeed the kernel
of $t\mapsto F(t)t^{-1}$ on the torus is reduced, and its order is
the absolute determinant of the induced map on characters, with
$F^*$ equal to $\ell$ times a permutation on the simple roots.
The unipotent radical has $\ell^m$ points for $m$ positive roots.
To see this, filter it by root height. Each quotient is a vector
group of the corresponding dimension over the finite field and
rational points lift by the preceding surjectivity for the connected
kernel. Rational Bruhat cells
of the flag variety are indexed by fixed Weyl elements. A stable
cell of dimension $i$ has $\ell^i$ points by the same filtration on
its root subgroup parametrization. In detail, a fixed Weyl element
lifts to a rational normalizer element by surjectivity for the torus,
and its inversion roots form a Frobenius-stable set closed under
addition whenever the sum is a root. As $d=2m+\operatorname{rank}S_M$,
the longest cell contributes the leading term after division by $\ell^d$.
The $\Tr(\sigma)$ cells of codimension one are obtained from the longest
element by fixed simple reflections. They cancel the linear term.
For a uniform lower bound we add all primes below a fixed
constant to the bad set. At the other good primes the volumes are
at least $1-C_G/\ell^2\ge1/2$. The product is bounded below by
$\exp(-2C_G\sum_{\ell}\ell^{-2})>0$, independently of the subset
of good primes.

\step{Bad finite places}
At other primes put $a=2+\ord_\ell N$. The exponential of
$\ell^a\mathfrak s_{\Z_\ell}$ lies in $H(M)^\der(\Q_\ell)\cap K(N)_\ell$.
For $Y\in\ell^a\mathfrak s_{\Z_\ell}$, the invariant derivation
$D_Y f(g)=df_g(gY)$ preserves the defining ideal of the generic
fiber, since $gY$ is tangent to it. For each polynomial $f$ in
this ideal, the coefficient of $t^n$ in $f(\exp(tY))$ is
$(D_Y^n f)(1)/n!=0$. The exponential converges at $t=1$ even at
$\ell=2$, and $\exp(Y)$ is congruent to the identity modulo
$\ell^a$. Write
$d_{\pi}=|\ker\pi_M|$ for the geometric order. The obstruction to lifting
lies in $H^1(\Q_\ell,\ker\pi_M)$ and is multiplicative, hence killed by
$d_{\pi}$. Taking $d_{\pi}$-th powers puts the exponential of
$\ell^{a+\ord_\ell d_{\pi}}\mathfrak s_{\Z_\ell}$ in the image of $K_{M,\ell}$.
The matrix logarithm is inverse there. For $X\in\ell^a\mathfrak s_{\Z_\ell}$
the endomorphism $\ad X$ has entries divisible by $\ell^a$ on that
lattice by closure under brackets. The $n$-th nonconstant term in the
Jacobian series has valuation at least
$an-\ord_\ell((n+1)!)\ge(a-1)n\ge1$ for $n\ge1$, including at $\ell=2$.
The determinant is therefore a unit. The image ball has volume
$\ell^{-(a+\ord_\ell d_{\pi})d}$ for the chosen differential on the
derived group. Its entire inverse image is in $K_{M,\ell}$, and
each of its points has a rational local lift by the obstruction
calculation. The local change of variables for the pulled-back
differential counts every lift with weight one, because $\pi_M$ is
a local analytic isomorphism in characteristic zero. This gives a lower bound $\ell^{-(a+\ord_\ell d_{\pi})d}$ for the volume
of $K_{M,\ell}$. This argument uses no integral isogeny at a bad place.
If $\Sigma$ is the bad set, then
\[
 \sum_{\ell\in\Sigma}(a+\ord_\ell d_{\pi})\log\ell
 \le 2\sum_{\ell\in\Sigma}\log\ell+\log(Nd_{\pi})\ll1+U+R ,
\]
where $a$ has its local value. This gives the stated product bound.

\pfpart{ii} Finally, if $h_1,h_2\in B_M(\delta)$ project to the same point,
$\pi_M(h_1h_2^{-1})$ is an integral rational matrix. It is bounded
at infinity since the entries of the inverse are cofactors
in the fixed determinant-one representation. There are $O_G(1)$ possibilities and at
most $d_{\pi}$ rational lifts for each. Thus normalized Haar on the set
projects with density at most $O_G(1)/\operatorname{vol}B_M(\delta)$
relative to $m_M$, by summing the indicator over rational translates.
\end{proof}

\subsection{A spherical estimate}
We use $\pi_H$ also for the map from the simply connected cover of
$H^\der$ to $H$, in the rational group or the indicated local model.
At a target prime $p$ write in the fixed model
\[
 \beta_p=a_p=\lambda(p)^{m_0}=\pi_H(a_p^{\scv})z_p,\qquad
 c(p,M)\beta_p c(p,M)^{-1}=\pi_M(a_{p,M})z_{p,M},
\]
with central $z_p$ and its transport $z_{p,M}$, lifting the isomorphism
of derived groups to the simply connected covers. Treat these as adeles
supported at $p$. Write $R(a)u(x)=u(xa)$.

\begin{lem}[Uniform decay at a target prime]\label{spherical}
For $K_{M,p}$-invariant vectors $u,v\in L^2_0([S_M])$,
\begin{equation}\label{sph}
 |\langle R(a_{p,M})u,v\rangle|\ll p^{-1/2}\|u\|_2\|v\|_2 .
\end{equation}
\end{lem}
\begin{proof}
The simply connected group $S_M$ is a product of rational almost simple
factors $S_0$, each a restriction of scalars from a number field $F_0$
of an absolutely almost simple simply connected group. The quotient and
probability are products. At $p$ the orthogonal projection $P_K$ to $K_{M,p}$-fixed vectors is
the tensor product of the factor projections $P_i$, by
Lemma~\ref{compactlevel}. Writing $a_i$ for the components of $a_{p,M}$ gives
\[
 P_K R(a_{p,M})P_K=\bigotimes_i P_i R(a_i)P_i .
\]
Each factor preserves constants and their orthogonal complement.
In the resulting orthogonal decomposition the global mean-zero space
is the sum over nonempty subsets of factors taken mean-zero.
On such a summand we need a decay estimate on just one of the
indicated factors, since the other operators are contractions.
Lemma~\ref{oneplace} below selects one effective local factor in
each $S_0$. In local rank at least two apply Lemma~\ref{highrank}.
In rank one apply Lemma~\ref{rankone}. For either bound, translate
the input first at the other places above $p$. This preserves its norm,
its zero mean and its invariance at the chosen place. Taking the maximum
of the bounds on the nonempty summands gives \eqref{sph}.
\end{proof}

\begin{lem}[An effective place in every rational factor]\label{oneplace}
For each rational almost simple factor $S_0$ of $S_M$ write
$S_0=\Res_{F_0/\Q} S'$ with $S'$ absolutely almost simple and simply
connected.
\begin{parts}
\item There is a place $v_0\mid p$ with $F_{0,v_0}=\Q_p$ where the
local component $a$ of $a_{p,M}$ is given by a nonzero cocharacter
evaluated at $p$ in the split coordinates for $K=S'(\Z_p)$.
\item The group $S'(F_{0,v_0})$ has no nonzero invariant vector in
$L^2_0([S_0])$.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} For each $S_0$, Lemma~\ref{increase} and the choice of direction in
Section~\ref{escape} give a nonzero projection of the cocharacter on
at least one absolute factor belonging to $S_0$. To check this after
transport, choose any sample with marking $M$. Its frame identifies
$L$ in model coordinates with $L_x$, and differs from $c(p,M)$ on
the right by an element of the model $H$. Inner conjugation preserves
each absolute simple ideal. Thus the direction transported by $c(p,M)$
still has a nonzero projection on the specified factor. The central
part of $\beta_p$ does not contribute there. The argument picks
one place for each rational factor. Decay on one rational factor
alone would leave functions depending only on the other factors
uncontrolled.

The local Galois action on absolute factors is trivial since $S_M$
is split at $p$. The factors of a restriction of scalars are indexed
by embeddings of $F_0$ in $\overline{\Q}_p$, with orbit sizes
$[F_{0,v}:\Q_p]$ for $v\mid p$. All these degrees are one. Choose
the place $v_0$ corresponding to the nonzero projection.
The hyperspecial subgroup and the cocharacter are in the same
integral split coordinates.

\pfpart{ii} The local
group acts ergodically by the strong approximation theorem stated by
Rapinchuk \cite[Theorem~2.3]{Rap}
over $F_0$ omitting just $v_0$. In detail, lift a locally square
integrable invariant function to the adelic group. Right invariance
under this entire local factor gives, almost everywhere, a function
of the remaining coordinates. This follows by Fubini and invariance
under a countable dense subgroup, using continuity of translations
in local $L^2$. The function is left invariant by the projected rational
points. The group at the omitted place is noncompact, so those points
are dense in the remaining product by strong approximation. Translation
continuity now forces constancy.
\end{proof}

\begin{lem}[Higher rank by root subgroups]\label{highrank}
In the notation of Lemma~\ref{oneplace}, suppose $S'$ has rank
at least two. For the compact projection $P_K$ on $L^2_0([S_0])$,
$\|P_K R(a) P_K\|\ll p^{-1/2}$.
\end{lem}
\begin{proof}
Let $u,v$ be $K$-fixed vectors.
\step{Root groups} No nonzero vector in this mean-zero space is invariant by a root group.
In the rank-one image of $\SL_2$ use the relation
\[
 u_+((s-1)/t)u_-(t)u_+((s^{-1}-1)/t)
      =\begin{pmatrix}s&0\\ t&s^{-1}\end{pmatrix}
      \longrightarrow\diag(s,s^{-1})\quad(t\to0)
\]
for $s,t\in\Q_p^\times$ and the standard upper and lower
unipotents. On a vector fixed by $u_+$ the
displacement is bounded by that under $u_-(t)$. This gives invariance
under the coroot. Contraction in either direction gives invariance
under all root groups pairing nontrivially with this coroot. Iteration
and irreducibility give all root groups, hence the whole split simply
connected group. Lemma~\ref{oneplace}(ii) now applies.

\step{A two-dimensional additive group} Except in type $B_2=C_2$ choose a closed subsystem of type $A_2$.
In simply laced systems take adjacent simple roots, in $B_l,C_l$
for $l\ge3$ use the differences of three coordinate weights, and in
$F_4,G_2$ use long roots. For the simple roots $\alpha,\beta$
of this subsystem put $D_1=U_\beta U_{\alpha+\beta}$.
The two root groups commute, and their root coordinates identify
$D_1$ with $\Q_p^2$. Conjugation by $x_{\alpha}(t)$ and
$x_{-\alpha}(t)$ acts in these coordinates by the two elementary
shears
\[
 (x,y)\mapsto (x,y+c\,tx),\qquad
 (x,y)\mapsto (x+c'ty,y).
\]
Indeed the only root in the commutator of $U_\alpha$ and $U_\beta$
is $\alpha+\beta$, and in that of $U_{-\alpha}$ and
$U_{\alpha+\beta}$ it is $\beta$. The other two commutators are
trivial. The Chevalley constants $c,c'$ are nonzero integers and
are units at the chosen primes. The reductions of these shears
for $t\in\Z_p$ generate $\SL_2(\F_p)$. The two weights of $D_1$
differ by a root.

After conjugating $a$ by a Weyl representative in $K$ this difference
is nonzero on its cocharacter, since the Weyl orbit of a root spans.

Apply the spectral theorem to $D_1$. Identify the dual by the dot
product and a character of $\Q_p$ of conductor $\Z_p$. For the spectral
measure $\mathsf E$ and the matrix $A$ of conjugation by $a$, uniqueness of
the spectral resolution gives
$R(a)\mathsf E(B)R(a)^{-1}=\mathsf E(A^{-t}B)$ for Borel $B$.
Indeed the characters in the resolution of the translated vector
are precomposed with $A^{-1}$. The projection at zero frequency
vanishes. A nonzero frequency is good if both coordinates are nonzero
modulo $p$ after rescaling to be primitive. For a $K$-fixed vector
the spectral measure is invariant under the dual actions of the
integral shears above. On each valuation shell its primitive reduction
is therefore uniform on $\F_p^2\setminus\{0\}$ by transitivity. The
exceptional mass is $2(p-1)/(p^2-1)=2/(p+1)$ times the squared norm. The dual action of $a$ sends good
frequencies into the complement since the exponents differ.
In fact, if $E$ is the good spectral projection, $ER(a)E=0$.
Splitting off $1-E$ on the input and then the output bounds the
coefficient by
$\|(1-E)u\|\|v\|+\|u\|\|(1-E)v\|$, which gives the bound.

\step{The remaining root system} For $C_2$ use the Siegel unipotent radical of $\Sp_4$, the additive
group of symmetric two by two matrices identified with its dual by
trace pairing and the same character. Since $p$ is odd, the
off-diagonal factor of two in the pairing is a unit. A signed permutation makes
the two torus exponents distinct. Good primitive reductions have both
diagonal entries nonzero. Under congruence by $\GL_2(\Z_p)$ each
diagonal entry is the value of a nonzero binary quadratic form on a
uniform nonzero vector modulo $p$. Its zeros lie on at most two
lines through the origin in the affine vector space, so
the probability is at most $2/(p+1)$. Averaging over the integral
compact group gives exceptional spectral mass at most $4/(p+1)$
times the total mass. This works for singular nonzero reductions too and
uses no transitivity on binary forms. The zero frequency has no mass,
since this radical contains a root group. If the torus exponents are
$u_1\ne u_2$, the two diagonal entries of a good frequency have the
same valuation before the action and their valuations change by
$-2u_1$ and $-2u_2$ under the dual action. They cannot both be units
after a common rescaling, whatever the off-diagonal entry is. The
same projection argument applies.
\end{proof}

\subsection{The rank-one estimate}

Choose $v_0$ as in Lemma~\ref{oneplace}. A nonzero cocharacter
of the split diagonal torus of $\SL_2$ has exponents $(n,-n)$
with $n\ne0$. Conjugation by a Weyl representative in $\SL_2(\Z_p)$
allows $n>0$ without changing the compressed operator.

\begin{prop}[Transport to the quotient of absolute norm one]\label{normfiber}
In local rank one write $S'=\SL_1(D)$ for a quaternion algebra
$D/F_0$, and at $v_0$ use coordinates $K=\SL_2(\Z_p)$,
$a=\diag(p,p^{-1})^n$ with $n\ge1$.
Put $\mathcal D=D^\times$ and
\[
 X_D=\mathcal D(F_0)\backslash\mathcal D(\A_{F_0})^1,\qquad
 \mathcal D(\A_{F_0})^1=\ker|\nrd|_{\A_{F_0}}.
\]
We work with Haar probability on $X_D$. Denote the group of reduced
norm classes by
\[
 C_D=\nrd(\mathcal D(F_0))\backslash
             \nrd\big(\mathcal D(\A_{F_0})^1\big).
\]
\begin{parts}
\item There is a Borel section $b$ of the norm class map on the adelic
group giving product probability coordinates $[s b(c)]$ on $X_D$,
for $c\in C_D$, $[s]\in[S_0]$, with $b(c)_{v_0}$ diagonal integral
and invertible over $\Z_p$.
\item For any split place $w$, the local norm-one invariants are
exactly the functions of the norm class. Denote their orthogonal
complement by $\mathcal H$.
\item There is a linear isometry $\mathcal J:L^2_0([S_0])\to\mathcal H$
intertwining both compact averaging over $K$ and translation by $a$.
\end{parts}
\end{prop}
\begin{proof}
\pfpart{i} Since $S'$ is absolutely almost simple and split of rank
one at $v_0$, its geometric type is $A_1$. Over $\overline F_0$
it is $\SL_2$ by simple connectedness. Every automorphism of this
group is induced by conjugation in $\mathrm{PGL}_2$. Indeed after
conjugating we may keep the upper Borel and the diagonal torus
fixed. The positive root is then fixed, and the two root parameters
are multiplied by reciprocal scalars by their Lie bracket. A diagonal
conjugation realizes these scalars, and the root subgroups generate
the group. Thus the descent cocycle acts by conjugation on $M_2$
as well. Descent gives a central simple algebra $D$ of degree two,
and the determinant descends to the reduced norm. This identifies
$S'$ with $\SL_1(D)$, including the case $D=M_2(F_0)$.
Choose the identification at $v_0$ with $K=\SL_2(\Z_p)$ and
$a=a_0^n$, $a_0=\diag(p,p^{-1})$, $n\ge1$. This is possible since
automorphisms of split $\SL_2$ are inner by $\mathrm{PGL}_2$.

For the restriction of scalars of $\mathcal D$, the rational
characters are generated by $N_{F_0/\Q}\circ\nrd$. Indeed over an
algebraic closure one has one determinant for each embedding, and
the Galois-invariant tuples of exponents are constant. Thus the
adelic kernel of the absolute values of all rational characters is
exactly the group defining $X_D$. Its quotient by rational points
has finite volume by Borel \cite[Theorem~5.8]{Borel}. In the division case
this quotient is compact by the same theorem, since a unipotent
element minus one would be nilpotent in a division algebra.

Use the quotient topology from $\mathcal D(\A_{F_0})^1$. The kernel
of the map to $C_D$ is closed since the rational norms form a subgroup
of the closed discrete group of principal ideles. The pushforward of
the probability on $X_D$ is a translation invariant probability $dc$.
This description only uses the actual image of reduced norm.

Choose a Borel section $b(c)$ of the map to $C_D$. For completeness,
the quotient map is open. In a compatible metric on the source,
successively choose from a countable basis the first relatively
compact open set meeting the fiber, of diameter less than $2^{-j}$
and with closure in the preceding open set. These choices are
measurable by openness and the nested closures give a point of the
closed fiber. We may require
\[
 b(c)_{v_0}=\diag(u(c),1),\qquad u(c)\in\Z_p^\times.
\]
In fact left multiply by the first element in an enumeration of
$\mathcal D(F_0)$ bringing this component into $\GL_2(\Z_p)$.
Such an element exists by approximation in the open subset of the
quaternion algebra where the norm is nonzero. Left multiply next by
an element of $\SL_2(\Q_p)$ to obtain the required diagonal matrix
with the same determinant. Both changes preserve the class.

Identifying $S_0(\A)$ with the adelic group of reduced norm one,
we have a measure preserving parametrization
\[
 C_D\times[S_0]\longrightarrow X_D,\qquad
 (c,[s])\longmapsto[s b(c)] .
\]
Indeed if two representatives have the same norm class, rational left
multiplication can make their norms equal as ideles. The remaining
rational ambiguity has norm one. This proves bijectivity, with a
measurable inverse by the same countable selection of a rational
element. To check the measure, fix $g\in\mathcal D(\A_{F_0})^1$ and
let $c'=c\,\nrd(g)$ in $C_D$. Write
$b(c)g=r s_1 b(c')$ with $r\in\mathcal D(F_0)$ and $s_1\in S_0(\A)$.
The induced map between these two fibers is
$[s]\mapsto[(r^{-1}s r)s_1]$. Rational conjugation preserves the
normalized quotient probability, as does right translation. Thus
the product probability is invariant and gives Haar probability
on $X_D$.

\pfpart{ii} Let $\mathcal H$ be the orthogonal complement in $L^2(X_D)$ of the
functions of the norm class. It is invariant under right translation.
At every split place $w$ the subspace of $\SL_2(F_{0,w})$-invariants
is exactly the functions of the norm class. Indeed a local norm-one
element $t$ acts on the fiber at $c$ by right translation by
$b(c)t b(c)^{-1}$. These conjugates run over the full local norm-one
group. On almost every fiber an invariant function is invariant under
a countable dense subgroup of these translations and hence under the
whole local group by continuity. More precisely take a countable
dense subgroup before conjugating and discard the union of the
exceptional sets of fibers for its elements. On every remaining
fiber its conjugate by $b(c)$ is still dense. Since the group
at $w$ is split and noncompact, the proof of Lemma~\ref{oneplace}(ii)
applies with $w$ omitted, giving constancy on that fiber.

\pfpart{iii} For $u\in L^2_0([S_0])$ define
$(\mathcal J u)([s b(c)])=u([s])$. This is a linear isometry into
$\mathcal H$. Since $b(c)_{v_0}$ normalizes $K$ and centralizes $a$,
\[
 \mathcal J\big(L^2_0([S_0])^K\big)\subset\mathcal H^K,\qquad
 \langle R(a)\mathcal J u,\mathcal J v\rangle_{X_D}
   =\langle R(a)u,v\rangle_{[S_0]} .
\]
Indeed for $g\in\SL_2(\Q_p)$ the translated function on
$(c,[s])$ is $u([s\,b(c)g b(c)^{-1}])$. Averaging $g$ over
$K$ gives exactly the compact projection of $u$, since conjugation
by the diagonal unit preserves Haar probability on $K$. Taking $g=a$
gives $R(a)\mathcal J=\mathcal J R(a)$. These two operator identities
suffice. There is no claim that $\mathcal J$ intertwines the entire
local group or that one can restrict an $L^2$ class to a given fiber.
\end{proof}

\begin{lem}[The estimate for a quaternion group]\label{rankone}
In the rank-one situation of Proposition~\ref{normfiber},
$\|P_K R(a) P_K\|\ll p^{-1/2}$ on $L^2_0([S_0])$.
\end{lem}
\begin{proof}
It suffices by Proposition~\ref{normfiber}(iii) to prove the
compression estimate on $\mathcal H$. Put $a_0=\diag(p,p^{-1})$.

\step{The division case} Decompose by the compact center of module one modulo rational
scalars. The absolute norm has a positive real central section,
obtained by positive scalars at one archimedean place. Extending
trivially on this section realizes the summands as automorphic spaces
with unitary central character for the full adelic group.
In each such space,
convolution by a smooth compactly supported function has a
square-integrable kernel. Indeed the quotient modulo the center
is compact. On compact sets of representatives the kernel is a
sum over rational classes modulo scalars of integrals against
the fixed central character. Only finitely many classes occur by
discreteness in the projective group, and the central integrals
are uniformly bounded by compact support. Thus the operators are
compact and act nondegenerately by an approximate identity.

For detail, on any nonzero closed invariant subspace the norm
closure of this convolution algebra contains a nonzero finite rank
projection, by the spectral theorem applied to a nonzero positive
compact operator. Choose such a projection $e$ of least rank.
Compression of the algebra by $e$ is scalar on its range, since
otherwise a self-adjoint compression gives a smaller spectral
projection. A unit vector $v$ in the range generates an irreducible
closed subrepresentation. Indeed the cyclic space is the closure
of the convolution algebra applied to $v$, by translating the
approximate identity. Thus $e$ maps that space into $\C v$, and
any commuting orthogonal projection there must send $v$
to zero or to $v$. Taking a maximal orthogonal family therefore
gives a Hilbert direct sum. Multiplicities are finite since a
nonzero compact convolution cannot have identical nonzero blocks
on infinitely many orthogonal copies.

The local factor at $v_0$ can be separated directly in this argument.
On an irreducible summand let $T$ be a nonzero positive convolution
operator from the complementary places, made by convolving a test
function with its adjoint. Let $Q$ be a nonzero spectral projection
of $T$ for an interval $[\eta,\infty)$ with $\eta>0$. It commutes
with the local group. If $A$ is local compactly supported smooth
convolution, $AT$ is compact by the product argument above, so
$AQ=AT(T|_{Q})^{-1}Q$ is compact as well. On the range of $Q$ the
local convolution algebra therefore has an irreducible subspace
by the least-rank argument. Translates by the complementary places
give equivalent local subspaces spanning the summand, by global
irreducibility. Taking a maximal orthogonal family of these local
copies exhausts it. Otherwise projection of one translate to
the orthogonal complement gives another copy by Schur's lemma.
Thus the action at $v_0$ is a multiple of a single irreducible
local representation.

In a finite dimensional unitary representation of $\GL_2(F_{0,w})$
the root groups act trivially, by contraction and invariance of the
operator norm under unitary conjugation. They generate the local
norm-one group. A constituent with a finite dimensional component at
even one split place would therefore consist of functions of the norm
class. On $\mathcal H$ this is excluded at every split place.
Apply the global correspondence of Badulescu and Renard
\cite[Theorem~18.1(a)]{BR} to this discrete representation of
$\GL_1(D)$ over $F_0$. It gives a discrete automorphic representation
of $\GL_2$ with the same component at every split place, in particular
at $v_0$. The residual case is excluded by the classification
explained below, since a determinant character would be trivial
on the local norm-one group. Thus the transfer is cuspidal.

\step{The split case} Here use the \emph{full} quotient
$X=\GL_2(F_0)\backslash\GL_2(\A_{F_0})$. A central homomorphic
section $\sigma$ of $|\det|$ is obtained by a positive scalar at one
archimedean place $w$, namely the scalar $t^{1/(2[F_{0,w}:\R])}$
at $w$ and one elsewhere. Its determinant has adelic absolute value $t$. Multiplication by $\sigma(t)$ identifies $X$ with
$X_D\times\R_{>0}$, with Haar measure normalized to the product
of Haar probability and $dt/t$. Take $\psi$ of norm one for $dt/t$.
The map
\[
    f\longmapsto \big(x\sigma(t)\mapsto f(x)\psi(t)\big)
\]
embeds $L^2(X_D)$ isometrically and intertwines the $K$ and $a$
actions because their determinants are one. The subspace of local
$\SL_2(\Q_p)$-invariants on $X$ consists of functions of $(c,t)$.
Indeed pass to almost every $t$ by Fubini on a countable dense
subgroup, use continuity, and apply Proposition~\ref{normfiber}(ii).
The image of $\mathcal H$ is orthogonal to this entire subspace.

We use Langlands' spectral decomposition in the form stated
by Michel and Venkatesh
\cite[unnumbered theorem in \S2.2.1, p.~24]{MV}. It identifies
$L^2(X)$ isometrically with the direct integral of the unitary
inductions from the discrete spectrum of the Levi subgroups.
For the full Levi, the classification of M{\oe}glin and Waldspurger
\cite[theorem on p.~606, parts (i) and (ii)]{MW} leaves only the cuspidal
part and determinant characters. Indeed for degree two a proper
residual datum has two copies of one unitary $\GL_1$ character
$\chi$. The quotient of the normalized induction with exponents
$1/2,-1/2$ is $\chi\circ\det$, as follows by duality from the
constant functions in the induction with reversed exponents before
twisting. The corresponding spectral subspace consists
of local $\SL_2$-invariants since the local action there factors through
the determinant. The orthogonal projection onto this spectral
subspace vanishes on the embedded copy of $\mathcal H$. The remaining continuous part is obtained by normalized
induction of pairs of unitary characters, up to null parameters.

\step{The local compression}
On an irreducible summand or almost every spectral fiber we may
write the space as $\pi_{v_0}\otimes\pi^{v_0}$, with multiplicities
absorbed in the second space. For the division algebra we proved
this above. For a cuspidal representation of $\GL_2$ we use the
local factors in the automorphic tensor product, as in Michel and
Venkatesh \cite[last paragraph of \S2.1.8, p.~22]{MV} and Blomer
and Brumley \cite[local decomposition preceding Definition~1, pp.~581--582]{BB}.
Compact integration and
translation act only on the first, so the operator is
\[
  \big(P_{K,v_0}\pi_{v_0}(a)P_{K,v_0}\big)\otimes 1 .
\]
Here one may first factor the admissible module, then take its
unitary completion. To see that the local factor separates at the
Hilbert space level, fix a nonzero vector in the other factors and
restrict the invariant inner product to its tensor with the local
module. This gives a positive invariant local form. For any pair of
vectors in the other factors the induced local sesquilinear form is
a scalar multiple of this form. Indeed on vectors fixed by each
compact open subgroup it gives an operator by finite dimensionality,
and these operators are compatible because compact averaging is
self-adjoint for both forms. The resulting intertwiner is scalar by
Schur's lemma. The scalars form a positive definite inner product on
the multiplicity space. Completion gives the asserted tensor product.
For induced continuous fibers the same factorization follows directly
from the restricted tensor product of the unitary inductions.
This explains why one local fixed line suffices even with arbitrary
multiplicity. Write $\pi=\pi_{v_0}$ for the local factor.
The continuous factors are irreducible infinite dimensional principal
series almost everywhere. Finite dimensional local
factors contribute nothing to the embedded vectors. To justify this
in a direct integral, choose a countable dense sequence $(h_j)$ in
$\SL_2(\Q_p)$ and form the bounded positive operator
\[
   D_*=\sum_{j\ge1}2^{-j}
       (R(h_j)-1)^*(R(h_j)-1).
\]
The series converges in operator norm and its kernel is precisely
the space of local invariants by continuity. This operator acts
fiberwise. The orthogonal projection to its kernel acts fiberwise
as well, by taking the strong limit of $(1+nD_*)^{-1}$ and using
dominated convergence on the squared norms. On any finite dimensional
local factor every $h_j$ acts trivially by the root group argument
above. The projection is therefore the identity there, whereas it
annihilates the embedded vectors. Consequently it suffices to bound
the infinite dimensional factors almost everywhere.

\step{Reduction to two elementary local estimates}
For a cuspidal representation of $\GL_2(\A_{F_0})$, including the
transfer in the division case, apply Blomer and Brumley
\cite[Definition~1 and Theorem~1]{BB} at $v_0$. The field $F_0$
is a number field, the central character is unitary and the theorem
allows ramification at $v_0$. Put $\alpha=7/64$. Either $\pi$ is
tempered or it is a normalized induction from two characters
$\chi_1,\chi_2$ of $\Q_p^\times$ with
$\big|\log_p|\chi_i(p)|\big|\le\alpha$. Indeed in degree two the
only proper parabolic type is $(1,1)$, and the two tempered
factors in its Levi are unitary characters before the real twists.
The continuous spectrum is covered by the same induction with
real exponents zero.

In the induced model a $K$-fixed vector is smooth. The center acts
by a smooth character, and $K$ times sufficiently small scalar
units is open in $\GL_2(\Q_p)$ since the squares of such units
form an open subgroup of $\Z_p^\times$. Write $B$ for the upper
triangular group. We have $\GL_2(\Q_p)=B K$ by eliminating the
bottom row with an integral determinant-one matrix. Hence the fixed
space has dimension at most one. If it is nonzero, normalize the
fixed function $\varphi$ by $\varphi(1)=1$. For $b\in B$ with
diagonal entries $x,y$,
\[
   \varphi(bk)=|x/y|_p^{1/2}\chi_1(x)\chi_2(y),\qquad k\in K.
\]
In particular the characters agree on units, as follows by taking
$b\in B\cap K$. The compression on the line has scalar
$\int_K\varphi(ka)\,dk$, by evaluation at one. This computation
uses the action in the smooth model and is independent of the
choice of invariant Hilbert norm.

For the tempered case put $J=\SL_2(\Q_p)$ and let $\mu$ be
the convolution of Haar probability of $K$, the point mass at
$a$, and Haar probability of $K$, in this order. It is symmetric
because a Weyl element in $K$ conjugates $a$ to $a^{-1}$.
Temperedness, in its weak containment formulation, bounds
$\|\pi(\mu)\|$ by the norm in the right regular representation
of $\GL_2(\Q_p)$. Indeed a unit vector's diagonal coefficient can
be approximated uniformly on the compact set $KaK\cup\{1\}$
by sums of regular diagonal coefficients. Evaluation at $1$ shows
that the sum of the squared norms tends to one. Integrate over
$\mu$ and use self-adjointness. Writing elements as
$\diag(t,1)g$ with $g\in J$ disintegrates Haar measure over the
determinant into copies of Haar measure of $J$, so the required
regular norm is that on $L^2(J)$.

This last compression acts on $\ell^2(J/K)$ by a symmetric
nonnegative matrix $A$ and vanishes off the right $K$-invariants.
Use the positive function $u(bk)=|x/y|_p^{1/2}$ on $J/K$, with
$b\in B\cap J$. It is well defined because the modulus is trivial
on $B\cap K$. The formula $Au=\lambda u$ follows by pulling the
left triangular factor out of the integral, where
$\lambda=\int_K u(ka)\,dk$. For a finitely supported $f$,
\[
 2|f(v)f(w)|\le |f(v)|^2\frac{u(w)}{u(v)}
                 +|f(w)|^2\frac{u(v)}{u(w)}.
\]
Multiplication by $A_{vw}$ and summation give
$|\langle Af,f\rangle|\le\lambda\|f\|^2$, hence $\|A\|\le\lambda$.
Thus we only need the same integral with trivial characters.

\step{The bottom row integral}
For bottom row $(c,d)$ of $k$, set $j=\min(\ord_p d,2n)$.
The bottom diagonal valuation in Iwasawa decomposition is $j-n$ by
the minimum of the valuations in $(cp^n,dp^{-n})$. The top valuation
is $n-j$. The half modulus contributes $p^{j-n}$ and the characters
at most $p^{2\alpha n}$. The row is uniform on primitive pairs,
so $\Prob\{\min(\ord_p d,2n)=j\}\le p^{-j}/(1-p^{-2})$ for
$0\le j\le2n$, by imposing $p^j\mid d$ before conditioning on
primitivity. This also covers the last, truncated value. Thus the
integral is bounded in absolute value by
\[
 O((2n+1)p^{-n(1-2\alpha)})\ll p^{-1/2}.
\]
Let $E_0$ be the projection onto the local $\SL_2(\Q_p)$-invariants,
given by the kernel of $D_*$ above. It commutes with $P_K$ and
$R(a)$, since $K$ and $a$ lie in that local group. The operator
to which we apply the essential supremum is
\[
             (1-E_0)P_K R(a)P_K(1-E_0).
\]
On a finite dimensional local factor this operator is zero. In fact
$P_KR(a)P_K$ alone acts as the identity on determinant characters.
On an infinite dimensional irreducible local factor $E_0=0$ because
the local norm-one group is normal and an irreducible unitary
representation factoring through the determinant is one dimensional.
Here the preceding calculation bounds the norm of the compressed
operator, including the case in which the fixed space is zero.
The bound is uniform in the local factor and $n\ge1$, since
$1-2\alpha>1/2$. Taking the essential supremum gives $O(p^{-1/2})$. The image of $\mathcal H$ lies in $\ker E_0$
in both realizations. Pulling the estimate back by the isometry
defined by $\psi$ in the split case, then by $\mathcal J$ in both
cases, proves the assertion.
\end{proof}

\section{An average over subsets of split primes}\label{moment}
Put
\[
 r=\lfloor\log_2(W/16)\rfloor,\qquad \eps=\sqrt{r/\Xi}.
\]
For distinct target primes
$\bp=(p_1,\ldots,p_r)$ and $I\subseteq\{1,\ldots,r\}$ write
\[
 \beta_I=\prod_{i\in I}\beta_{p_i},\qquad
 a_{I,M}=\prod_{i\in I}a_{p_i,M},\qquad
 z_{I,M}=\prod_{i\in I}z_{p_i,M}.
\]
The center of $H(M)$ may act nontrivially on the ambient quotient.
We allow the centered functions to vary with $I$.

\begin{lem}[A joint moment on the simply connected cover]\label{mgf}
Let $\phi_I$ be real functions of mean zero on $[S_M]$ bounded by
one in absolute value and right invariant by $K_M$. For $0<t\le1$,
\[
 \log\int_{[S_M]}\exp\left(t\left|\sum_I\phi_I(sa_{I,M})\right|\right)
 dm_M(s)\le\log 2+2^r(t^2/2+O(P_*^{-1/3})).
\]
\end{lem}
\begin{proof}
Let $B_i(t)$ be the supremum of the logarithm of the moment without
absolute values over all such families indexed by subsets of
$\{1,\ldots,i\}$. Then $B_0(t)\le\log\cosh t\le t^2/2$. Indeed for $-1\le x\le1$
convexity gives $e^{tx}\le\cosh t+x\sinh t$, so integrating kills
the linear term. Integrating $\tanh u\le u$ from $0$ to $t$ gives
the second inequality. For $i\ge1$, set $[i-1]=\{1,\ldots,i-1\}$ and write
\[
 A(s)=\exp\Big(t\!\sum_{J\subseteq[i-1]}\phi_J(sa_{J,M})\Big),
 \qquad
 B(s)=\exp\Big(t\!\sum_{J\subseteq[i-1]}\phi_{J\cup\{i\}}(sa_{J,M})\Big).
\]
The integrand is $A(s)B(sa_{p_i,M})$. Both unshifted functions are
$K_{M,p_i}$-invariant since all other translations commute with that
group. Their means are at least one by Jensen and translation invariance.
Their centered $L^2$ norms are bounded by $e^{t2^{i-1}}$ since
centering is an orthogonal projection. Apply \eqref{sph} to the two
centered functions. The moment is at most
\[
 \int A\,dm_M\int B\,dm_M+O(P_*^{-1/2}e^{t2^i})
 \le(1+O(P_*^{-1/3}))\int A\,dm_M\int B\,dm_M
\]
since $P_*^{-1/2}e^{t2^i}\le P_*^{-1/2}e^{W/16}=P_*^{-7/16}$.
Taking the logarithm and using $\log(1+u)\le u$ for $u\ge0$
gives $B_i(t)\le 2B_{i-1}(t)+O(P_*^{-1/3})$, uniformly over the families.
There are $2^r-1$ error terms after iteration. Now use
$e^{|y|}\le e^y+e^{-y}$ and the same bound for the negated family.
\end{proof}

\subsection{A common local coordinate for all subsets}
Set $h=2b_*+2$. For a target prime $p$ use the split maximal torus
of the model $H$ containing $\beta_p$. Let $A_h$ be its adjoint torus
modulo $p^h$ as in Section~\ref{finitegroups}. Write $C_p=K_h(p)/A_h$
for its coset space, with uniform probability $v_p$.

\begin{lem}[Matching the local translates]\label{matching}\leavevmode
\begin{parts}
\item For each retained marking $M$ and target $p$ there is a map
$\Psi_{p,M}:C_p\to G(\Q_p)/K(N)_p$ such that
\[
 \Psi_{p,M}(F_p(x)A_h)=g_p(x)\beta_p K(N)_p
       \qquad(M_x=M,\ j(x)\le R).
\]
\item If $s_p$ is Haar uniform on $K_{M,p}$, its adjoint reduction in
model coordinates, followed by the quotient to $C_p$, has law $v_p$.
\item The image of that coordinate by $\Psi_{p,M}$ is
$\pi_M(s_p a_{p,M})z_{p,M}K(N)_p$ for every $s_p$.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} Write $c=c(p,M)$. For any $F\in K_h(p)$ choose $\widetilde k$ in the integral simply
connected cover whose adjoint image belongs to $F A_h$ modulo $p^h$.
This is possible by Lemma~\ref{finiteimage}(ii) and smooth lifting,
using the integral model of Lemma~\ref{compactlevel}.
Transport $\widetilde k$ by $c$ to $s_p\in K_{M,p}$. We claim that
\[
 F A_h\longmapsto \pi_M(s_p a_{p,M})z_{p,M}K(N)_p
\]
is well defined on the coset space and that for $F=F_p(x)$ it gives
\begin{equation}\label{frame}
 g_p(x)\beta_p K(N)_p=\pi_M(s_p a_{p,M}) z_{p,M} K(N)_p .
\end{equation}
Indeed take $k=c^{-1}g_p(x)$ for an actual frame, or the image in
the model $H$ of another choice of lift for the same coset.
In either case $k^{-1}\pi_H(\widetilde k)$ lies in the chosen
maximal torus of the split model of $H$ modulo $p^h$, since that
torus is the schematic preimage of the adjoint torus. This follows
also by lifting points of the adjoint torus locally for the faithfully
flat topology and using that the center lies in the maximal torus.
By smoothness write the ratio as a torus unit commuting
with $\beta_p$ times an element congruent to one modulo $p^h$.
Conjugation by $\beta_p$ loses at most $2b_*$ powers of $p$ in matrix
entries. More explicitly, by the transport of $a_{p,M}$ and $z_{p,M}$,
\[
 (ck\beta_p)^{-1}\pi_M(s_p a_{p,M})z_{p,M}
   =\big(\beta_p^{-1}k^{-1}\pi_H(\widetilde k)\beta_p\big)c^{-1}
   \in G(\Z_p)=K(N)_p .
\]
This proves both assertions, including for cosets that need not
occur under $\mu$. No surjectivity of the simply connected cover
onto the whole adjoint group of the finite ring is used.

\pfpart{ii} The pushforward of $u_p$ to $K_h(p)/A_h$ is the uniform law there.
The adjoint reduction of Haar probability on $K_{M,p}$ in the model
is uniform on $I_h(p)$. Its image in the same coset space is also
uniform by transitivity. Explicitly, for every $F$ the nonempty
intersection $I_h(p)\cap F A_h$ is a translate of
$I_h(p)\cap A_h$. It has constant cardinality.

For instance in type $A_1$ over $\Z/25\Z$ the adjoint group has
$5^3|\mathrm{PGL}_2(\F_5)|=15000$ elements and the simply connected
image has index two by the determinant square class at level one.
The diagonal torus has $20$ elements, of which $10$ are in that image.
Each of the $750$ torus cosets receives mass
$20/15000=10/7500$ under the respective laws. This illustrates
why bounded density after averaging over $I_h(p)$ in
Proposition~\ref{reduction} is sufficient.

\pfpart{iii} Given $s_p\in K_{M,p}$, take its transport back to the
model via $c^{-1}$ as the lift $\widetilde k$ in (i). By construction
its adjoint reduction belongs to the coset attached to $s_p$. The
defining formula for $\Psi_{p,M}$ with this lift is exactly the
displayed class, independently of which lift was originally chosen.
\end{proof}

\subsection{The centers of the individual terms}

Take $f$ real and rescale to $\|f\|_\infty\le1/2$. Use $\mu$ with
all primes of Section~\ref{entropy} retained. For each $x$ with
$M=M_x$ set
\[
 m_{x,I}(f)=\int_{[S_M]} f(\pi_M(s)g(x)\beta_I)\,dm_M(s).
\]
The definition uses the corresponding simply connected group also
outside $j\le R$, where no estimate is required.

\begin{lem}[Two means before truncation]\label{means}
For every subset $I$ of the selected indices,
\begin{parts}
\item $\displaystyle\int m_{x,I}(f)\,d\mu(x)=\nu_{L'}(f)$,
\item $\displaystyle\int f(g(x)\beta_I)\,d\mu(x)=\nu_L(f)$.
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} The marking
takes countably many values since it comes from $G(\Q)$. Thus these
integrals, computed separately on each marking, are measurable.

For $I=\varnothing$ write $x=[\pi_L(h)t b]$ as in
\eqref{law} with the simultaneous finite lift. Conjugation by
$\delta_x$ identifies the simply connected covers and preserves
their normalized quotient probabilities. Since $(L')^\der=H^\der$ by Lemma~\ref{heightgap}(ii), the cover
in the next average is exactly $H^\scv$. The map $L^\scv\to H^\der$
lifts to $H^\scv$ by simple connectedness. In fact the identity
component of the pullback is a connected central cover of $L^\scv$
and the projection is an isomorphism. Thus, denoting the
original cover map by $\pi_H$,
\[
 \begin{aligned}
 m_{x,\varnothing}(f)
 &=\int_{[H^\scv]}f\big(\pi_H(s)\pi_L(h)t b\big)\,ds\\
 &=\int_{[H^\scv]}f\big(\pi_H(s)t b_\infty\big)\,ds .
 \end{aligned}
\]
The second equality uses right translation by the lift of $h$,
followed by removal of $b_f\in K(N)$. Integrating over $t$ gives
$\nu_{L'}(f)$ since $(L')^\der=H^\der$.

For a general $I$, put $y=x\beta_I$. By successive applications of
\eqref{transport} we have $g(y)=\gamma g(x)\beta_I$ and
$H_y=\gamma H_x\gamma^{-1}$ with the same rational $\gamma$.
Conjugating the variable in the integral for $m_{y,\varnothing}$
and removing $\gamma$ on the left yields $m_{y,\varnothing}=m_{x,I}$.
Since the law $\mu$ is invariant under these translations,
integrating gives (i) for any $I$.

\pfpart{ii} For the same $y$, rational left invariance gives
$f(g(y))=f(g(x)\beta_I)$. Invariance of $\mu$ and \eqref{law} now
give (ii) after removal of the finite level element. The centers
$m_{x,I}(f)$ can depend on $I$ at a fixed $x$. Both identities
use the full law before cutting off the cusp.
\end{proof}

\begin{lem}[One real label for every tuple]\label{grid}
There is a partition chosen before the target primes, with
one discarded label for $j>R$, and with a real representative $g_b$
and marking $M_b$ on every retained cell $b$, with these properties.
\begin{parts}
\item The marking is constant on $b$ and the total number of labels
is at most $\exp(W/\Xi)$. Replacing $g_\infty(x)$ by $g_b$ changes
each of $f(g(x)\beta_I)$ and $m_{x,I}(f)$ by at most $\eps$.
\item For every tuple $\bp$ there is a function
$D_{\bp}(b,z)\in[0,1]$ on the label and the product of torus cosets
$z\in\prod_i C_{p_i}$, zero on the discarded label. On a retained
sample it equals the absolute value of the average of the differences
$f(g(x)\beta_I)-m_{x,I}(f)$ after the replacement in (i).
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} Before sampling the tuple $\bp$, partition $j\le R$ by $M_x$ and a
real matrix grid. For each nonempty
cell $b$ choose a representative $g_b$ at infinity and marking $M_b$.
Use mesh $c_f\eps 2^{-R}$ with $c_f$ small. In the fixed matrix space of dimension
$d_1$ the number of boxes meeting the norm ball of radius $2^R$
is at most $(1+C_f 2^{2R}/\eps)^{d_1}$. For $g_\infty(x)$ and
$g_b$ in the same box the ratio $g_b^{-1}g_\infty(x)$ is within
$O(c_f\eps)$ of the identity. It multiplies on the right, also
inside the integral defining the center. The change in both
$f(g(x)\beta_I)$ and $m_{x,I}(f)$ is at most $\eps$ since
$\|g_b^{-1}\|\le2^R$ and right derivatives of $f$ are bounded.
The number of cells including one discarded label for $j>R$ is at most
\[
 \exp(O_f(U+R+1+\log(1/\eps)))\le\exp(W/\Xi)
\]
by Lemma~\ref{coarse}(i). Indeed $R=O(U)$,
$\log(1/\eps)\le\frac12\log\Xi$ and $W/\Xi\gg U^2$ for large $X$.
The same partition is used for every
tuple of primes.

\pfpart{ii} For a retained cell put $M=M_b$ and define on $[S_M]$
\[
 f_I(s)=f(\pi_M(s)z_{I,M}(g_b,1)),\qquad
 \phi_I=f_I-\int f_I\,dm_M .
\]
Since $z_{I,M}$ commutes with $\pi_M(S_M)$ and
$\pi_M(K_M)\subset K(N)$, each $f_I$ is right $K_M$-invariant.
The functions $\phi_I$ have mean zero and $|\phi_I|\le1$.
Given $z=(F_iA_h)_i\in\prod_i C_{p_i}$, choose the lifts in
Lemma~\ref{matching} once for each coordinate. Denote by $s(z)\in K_M$ their product,
trivial at all other places including infinity. Set
\[
 D_{\bp}(b,z)=
 \left|2^{-r}\sum_I\phi_I\big(s(z)a_{I,M}\big)\right|,
\]
and set $D_{\bp}=0$ on the discarded label. This is independent of
the lift choices. Indeed at a prime indexed by $i\in I$ the
class modulo right multiplication by $K(N)_{p_i}$ is given by $\Psi_{p_i,M}$, and at $i\notin I$
it is trivial since $s_{p_i}$ maps into $K(N)_{p_i}$.
For an actual sample with $g_\infty(x)$ replaced
by $g_b$, the uncentered value in the $I$-term is precisely
$f_I(s(z)a_{I,M})$ by \eqref{frame}. Furthermore the corresponding
center is
\[
 \int_{[S_M]} f_I\big(s\,s(z)a_{I,M}\big)\,dm_M(s)
      =\int_{[S_M]} f_I\,dm_M ,
\]
by right invariance of the probability. The central factor
$z_{I,M}$ remains inside $f_I$ in both expressions. This is essential
because it is central in $H(M)$ and need not be central in $G$.
\end{proof}

\begin{lem}[A uniform moment on the finite cosets]\label{jointmoment}
Let $v=\bigotimes_i v_{p_i}$ and $0<t\le1$. On each cell of
Lemma~\ref{grid} the function constructed in \textup{(ii)} satisfies
\begin{equation}\label{momentbound}
 \log\int e^{t2^rD_{\bp}(b,z)}\,dv(z)
 \le t2^r\eps+O_f(U+\Lambda)+2^r(t^2/2+O(P_*^{-1/3})).
\end{equation}
\end{lem}
\begin{proof}
For a retained cell use $M=M_b$, $s(z)$ and $\phi_I$ as in
the proof of Lemma~\ref{grid}. Construct both random vectors on one probability
space. Take $s_f$ Haar uniform in $K_M$ and denote its coordinates
from Lemma~\ref{matching} by $z(s_f)$. The law of $z(s_f)$ is $v$
because $K_M$ is the product of the local compact subgroups. For
every $I$, simultaneously,
\[
 \pi_M(s(z(s_f))a_{I,M})z_{I,M}K(N)
   =\pi_M(s_f a_{I,M})z_{I,M}K(N)
 \qquad\text{in } G(\A_f)/K(N).
\]
Check this at $i\in I$ by $\Psi_{p_i,M}$ and at the other places by
integrality at the prescribed level. Hence with $s_\infty=1$ the
vectors $(\phi_I(s(z(s_f))a_{I,M}))_I$ and
$(\phi_I(sa_{I,M}))_I$ agree pointwise. This use of equality modulo right multiplication by the level
in $G$ applies to the particular pullbacks $f_I$. In particular this gives a single pushforward identity on a
space with $2^r$ coordinates. For every bounded Borel $F$ on that
space,
\[
 \int F\big((\phi_I(s(z)a_{I,M}))_I\big)\,dv(z)
  =\int_{K_M} F\big((\phi_I(s_f a_{I,M}))_I\big)\,ds_f .
\]
This identity uses the particular pullbacks above and one common
$s_f$ for all terms. There is no assertion of independence across
subsets.

Now move $s_\infty$ in the real neighborhood of Lemma~\ref{volume}
with $\delta=c_f'\eps 2^{-2R}$. Each summand changes by at most $\eps$,
since the real right displacement is
$g_b^{-1}\pi_M(s_\infty)g_b$ and its distance in matrix norm from one
is at most $2^{2R}\delta$. Normalized Haar on $B_M(\delta)$ projects
with density at most $\exp(O_f(U+\Lambda))$ by Lemma~\ref{volume}.
Consequently the exponential moment is bounded above by
\[
 e^{t2^r\eps+O_f(U+\Lambda)}
 \int_{[S_M]}\exp\left(t\left|\sum_I\phi_I(sa_{I,M})\right|\right)dm_M(s).
\]
Apply Lemma~\ref{mgf}, absorbing $\log 2$ in the uniform cost.
This proves \eqref{momentbound}, trivially valid on the discarded label.
\end{proof}

\subsection{From the finite laws to the comparison}

\begin{lem}[Entropy of the tuple]\label{chaincost}
Sample $\bp$ uniformly without replacement. Write $\mu_{\bp}$
for the joint law of cell and frames at these primes for a fixed tuple,
$\bar\mu_{\bp}$ for the joint law of cell and torus cosets,
$\mu_{\rm cell}$ for the cell marginal, $u=\bigotimes_i u_{p_i}$
and $v=\bigotimes_i v_{p_i}$. Then
\begin{parts}
\item for each tuple,
\begin{equation}\label{quotient-kl}
 \KL(\bar\mu_{\bp}\Vert\mu_{\rm cell}\otimes v)
 \le \KL(\mu_{\bp}\Vert\mu_{\rm cell}\otimes u),
\end{equation}
\item on averaging,
\[
 \E_{\bp}\KL(\mu_{\bp}\Vert\mu_{\rm cell}\otimes u)\ll_{h,A,K} rW/\Xi .
\]
\end{parts}
\end{lem}
\begin{proof}
\pfpart{i} The coordinate projection from frames to torus cosets sends
$\mu_{\rm cell}\otimes u$ to $\mu_{\rm cell}\otimes v$.
On each fiber sum the masses $a_j,b_j$ of the two laws.
Convexity of $u\log u$ gives
$\sum a_j\log(a_j/b_j)\ge(\sum a_j)\log(\sum a_j/\sum b_j)$,
with zero terms interpreted by continuity. Summing gives (i).
The projection is also defined on the discarded label, where
$D_{\bp}=0$.

\pfpart{ii} At stage $i$ put the cell and the first $i-1$ frames in
$\cB_0$. This is permissible since
$r\le6\log U\le3\Lambda/\eta\le\Lambda$ for large $X$.
For a fixed tuple let $B_{i-1}$ record the cell and the first
$i-1$ frames. The chain rule gives the exact identity
\[
 \KL(\mu_{\bp}\Vert\mu_{\rm cell}\otimes u)
   =\sum_{i=1}^r\KL\big(\mu_{B_{i-1},F_{p_i}}
                 \,\big\Vert\,\mu_{B_{i-1}}\otimes u_{p_i}\big).
\]
Each summand depends only on the prefix through $p_i$. Given the
preceding primes, $p_i$ is uniform on the remaining set, and
$B_{i-1}$ is fixed as a label function before sampling $p_i$.
Theorem~\ref{information} therefore bounds the expectation of each
summand by $O_{h,A,K}(W/\Xi)$.
Summing these expectations gives (ii).
\end{proof}

\subsection{Proof of the comparison estimate}\label{comparisonproof}

\begin{proof}[Proof of Proposition~\ref{step}]
\pfpart{i} By Lemma~\ref{increase}(ii), $X_{L'}\le\exp(O(U+R))$
where $R=C_1\Lambda$. Since $\log U\le\Lambda/(2\eta)$,
$U+R=o(e^\Lambda)=o(\log X)$. Thus $L'\ne L$. The connected
inclusion in Lemma~\ref{heightgap}(ii) is strict in dimension.

\pfpart{ii} First take $f$ real with $\|f\|_\infty\le 1/2$ and the notation
of Lemma~\ref{chaincost}. For every $\bp$, apply Lemma~\ref{means} first, then the triangle
inequality and Lemma~\ref{grid}. This gives
\[
\begin{aligned}
 |\nu_L(f)-\nu_{L'}(f)|&
 \le\int\left|2^{-r}\sum_I
     \big(f(g(x)\beta_I)-m_{x,I}(f)\big)\right|\,d\mu(x)\\
 &\le \int D_{\bp}\,d\bar\mu_{\bp}+2\eps+\tau_R .
\end{aligned}
\]
Each of the two terms in a centered summand costs at most $\eps$
on retained cells, and the centered difference is bounded by one
on the discarded cell. For $0<t\le1$, apply the variational inequality
at each fixed tuple to $\bar\mu_{\bp}$ and $\mu_{\rm cell}\otimes v$,
use \eqref{quotient-kl}, then average over tuples. This gives
\[
 \begin{aligned}
 t2^r\E_{\bp}\int D_{\bp}\,d\bar\mu_{\bp}
 &\le \E_{\bp}\KL(\mu_{\bp}\Vert\mu_{\rm cell}\otimes u)\\
 &\quad+\E_{\bp}\log\int e^{t2^rD_{\bp}}\,d(\mu_{\rm cell}\otimes v).
 \end{aligned}
\]
The right side of \eqref{momentbound} is independent of the cell,
so it also bounds the logarithm after mixing the cells. Using Lemma~\ref{chaincost}(ii), we obtain
\[
 |\nu_L(f)-\nu_{L'}(f)|\le 3\eps+\tau_R+t/2+
 O_f\left(\frac{rW/\Xi+U+\Lambda}{t2^r}+\frac{P_*^{-1/3}}{t}\right).
\]
Take $t=\eps$. We have $W/32<2^r\le W/16$ and $U+\Lambda\ll W/\Xi$
since $W=(\Lambda+U)^3$ and $\Xi\le\Lambda/2$. Thus the entropy cost
after division is $O_f(r/(\Xi\eps))=O_f(\eps)$.
The remaining terms are $O_f(\eps)$ by Lemma~\ref{cusp} and
$\eps^2\ge1/\Xi$. Finally,
\[
 \eps\asymp \left(\frac{\log(\Lambda+U)}{\Xi}\right)^{1/2}
       \ll\eta^{-1/2},
\]
since $r\asymp\log(\Lambda+U)$, $U\ge\Lambda$ and $\Xi=\eta\log U$.

For a complex-valued $f\ne0$ apply the result to its real and imaginary
parts divided by $2\|f\|_\infty$, then multiply back and use the triangle
inequality. The zero function satisfies the estimate directly.

\step{Uniformity of the comparison} We collect the order of the choices to make explicit what is held
fixed as the packet varies. Start with the finite list of models,
the level $N$, the power $m$ and the bounded directions. Choose
$m_0$ and $b_*$ for both matrix representations, then fix the
frame depths $h=h_{\rm aux}=2b_*+2$. Choose the constant in the cusp
cutoff after these choices. The degree $e$ in the detection lemma
fixes the finite list of column dimensions $n$. The expansion
exponent at depth $h$ and coset exponent $1/(6n)$ determine
the required number of blocks of length $n$ in
Proposition~\ref{reduction}, hence a common $K$. Choose $A$ last
to meet both the height bound of Lemma~\ref{product} and the
preceding-label bound in Section~\ref{entropy}. The positive saving
in Lemma~\ref{product} need not set the number of blocks.

At every proper step the inequalities
\[
 \Lambda\le U,\quad
 \log W\le3\log(2U),\quad
 \Xi=\eta\log U\le\Lambda/2,\quad \eta\longrightarrow\infty
\]
give $W\Lambda=o(e^{\Xi/5})$ and $e^{\Xi/2}=P_*^{o(1)}$,
uniformly in the gap index. Thus the fixed proportional loss of
scales in grouping the auxiliary primes is harmless. In applying
Lemma~\ref{split} to the pair in Section~\ref{escape} we have
$Y=O(\log X)$, so $8\log(CY)=O(1+\Lambda)$. Both $W$ and
$e^{\Xi/5}$ dominate this last quantity. The cusp uses the larger
exponent $128$ to control the endpoint probabilities. Finally $2^r\asymp W$,
$r=O(\log U)=o(\Xi)$ and $U+\Lambda\ll W/\Xi$. These are the
bounds that permit the loss from the small real neighborhood
and the information cost of all $r$ frames simultaneously.
There are only finitely many possible depths and at most $d_G$
proper steps. Taking the largest of their fixed thresholds and using
$X_L\ge 2+\Delta$ makes the argument uniform in the initial
packet and in its power coset.
\end{proof}

\section{Toral packets and point orbits}\label{proofs}
\subsection{The toral packet estimate}\label{prooftorus}

\begin{proof}[Proof of Theorem~\ref{torus}]
Apply Proposition~\ref{step} successively with the data of
Section~\ref{descent}. The induction condition holds at $T$ and
is preserved by Lemma~\ref{heightgap}(ii). Each step strictly increases
dimension until $G$ is reached, by Lemma~\ref{increase}.
Lemma~\ref{lawheight} identifies the endpoint measure with $m_G$
and gives $X_L\ge 2+\Delta$ at every proper step.
The threshold in Proposition~\ref{step} is uniform. For
$t>e$ the function $\log t/t$ has derivative $(1-\log t)/t^2<0$.
By \eqref{scales}, $\eta^{-1/2}=\sqrt{2}\,(2\log\Lambda/\Lambda)^{1/(2\nS)}$.
Thus each step contributes at most a constant times the right
side of \eqref{discrep}. Add the at most $d_G$ errors by the triangle
inequality. The use of Proposition~\ref{step} is legitimate at every stage. Indeed,
if $X_0$ is the maximum of the fixed thresholds, then
$2+\Delta\ge X_0$ ensures $X_L\ge X_0$ at every proper stage, even
though the successive $X_L$ can decrease. The induction terminates
since a connected closed subgroup of $G$ of dimension $d_G$ equals
$G$. All steps use the same exponent $m$ and coset $D$.
\end{proof}

\subsection{From the packet estimate to individual orbits}\label{proofmain}

\begin{prop}[Discrepancy on the orbit]\label{orbitbound}
Suppose $\nS>0$. Uniformly in $K$ satisfying \eqref{allowed}, for
every $f\in C_c^\infty(S(\C))$ and all special points $z$ with
$\Delta_k(z)$ sufficiently large, we have
\[
 |\mu_{z,K}(f)-m_S(f)|\ll_f
 \left(\frac{\log\log\log(2+\Delta_k(z))}
 {\log\log(2+\Delta_k(z))}\right)^{1/(2\nS)} .
\]
\end{prop}
\begin{proof}
Use the partition in Proposition~\ref{partition} with the exponent from Lemma~\ref{comm}.
The pullback of $f$ by $\Phi$ is smooth and compactly supported by
Proposition~\ref{uniformization}. The torus for each part satisfies
the hypotheses of Theorem~\ref{torus} by Lemmas~\ref{adtorus}
and~\ref{recip}. Both the finite list of geometric types and the power $m_\star$ are independent of the part and of $K$. Apply \eqref{discrep} separately to
each part, using $\Phi_*m_G=m_S$. Its $\Delta$ is at least the
infimum $\Delta_k(z)$ since $\cO_K(z)\subseteq\cO_k(z)$, and $\log t/t$ is decreasing for $t>e$.
The weights in the displayed measure identity sum to one. The triangle
inequality thus gives the claimed bound without a factor for the
number of parts.
\end{proof}

\begin{cor}[Point sequences over varying fields]\label{pointconsequence}
For $K_i$ satisfying \eqref{allowed}, the measures $\mu_{z_i,K_i}$
tend weakly to $m_S$ if and only if the special points $z_i$ are strict.
\end{cor}
\begin{proof}
If $\dim S=0$, the connected component consists of a single
point defined over $k$ and the measures are equal. In positive dimension assume first that the sequence is strict.
Proposition~\ref{orbitbound} gives an estimate for every smooth compactly
supported test and Lemma~\ref{strict} makes its error tend to zero.
For a continuous compactly supported function, use a partition of unity
in relatively compact uniformizing charts. Approximate by smooth functions
there and average over the finite stabilizers. Uniform approximation
preserves convergence because the two measures have mass one.
Given $\epsilon>0$, choose a continuous compactly supported cutoff
$0\le\psi\le1$ with $m_S(\psi)>1-\epsilon$. Eventually
$\mu_{z_i,K_i}(1-\psi)<2\epsilon$. Applying compactly supported convergence
to $\psi f$ for any bounded continuous $f$ leaves an error bounded
by $3\epsilon\|f\|_\infty$. Let $\epsilon$ tend to zero.

If infinitely many $z_i$ lie in a fixed proper special subvariety
$Z$, their entire orbits lie in the union of its $k$-conjugates.
This is a finite union of proper closed subvarieties since $Z$ is
defined over a number field. In domain charts they have smaller
complex dimension, hence zero invariant volume. The closed-set
inequality for weak convergence would give $1\le0$ along that
subsequence. This also deals with the converse in dimension zero,
where there is no nonempty proper subvariety.
\end{proof}

\part{Special subvarieties and weak limits}\label{part:cycles}

\section{From points to special subvarieties}\label{cycles}
This section and the next use only the point estimate and its
qualitative consequence from Section~\ref{proofs}, together with the
geometric results of Section~\ref{Hodge}. In particular the comparison
constants for a varying collection of subdata will never need to be
bounded.

\subsection{The generic height of a special subvariety}
We recall the geometric facts that enter the argument.

\begin{lem}[A finite presentation]\label{finitepresentation}
Each special $Z\subseteq S$ admits a finite surjection
$p_Z:S_Z\to Z\subseteq S$ from a connected component of a pure
Shimura variety over a number field. It sends special subvarieties
to special subvarieties, and proper ones to proper ones in $Z$.
Every lift of a special point is special. The canonical measure
satisfies
\begin{equation}\label{push}
               (p_Z)_*m_{S_Z}=m_Z .
\end{equation}
Moreover special points are Zariski dense in $Z$.
\end{lem}
\begin{proof}
Take a defining subdatum $(H,X_H)\hookrightarrow(\PP,\XX)$ and
a finite adelic translate $t$. With a definition using the image
of a general Shimura morphism one first passes to its image datum,
as in Orr \cite[proof of Corollary~5.3]{OrrGalois}. A Hecke correspondence
at a fixed level is obtained by a finite change of level followed by
translation and projection. Use the target level
$\KK^t=t\KK t^{-1}$ and the source level
$K_H=H(\A_f)\cap\KK^t$. By Deligne \cite[nos.~1.7--1.8]{Deligne71}
the varieties at finite level are quasi-projective, with finitely
many components, and the transition maps are finite surjections.
Thus we may further decrease $K_H$ and take the components above
the chosen one. To work with smooth source charts take a level
whose adjoint action at an odd prime $\ell$ is congruent to the
identity modulo $\ell$ on a fixed lattice. This excludes all
nontrivial finite stabilizers in the effective group, since the
matrix logarithm is injective on this congruence subgroup and
takes powers to integer multiples. Conjugating the lattice also
handles each finite coordinate of the source.

The inclusion of data induces the algebraic morphism of towers
of Deligne \cite[no.~1.14 and Proposition~1.15]{Deligne71}.
It descends over the
compositum of the reflex fields by Deligne
\cite[Corollary~5.4]{Deligne71}. At finite level the map factors
through the source quotient because $K_H\subset\KK^t$.
Right translation by $t$ is defined over the target reflex field
by the equivariance of the canonical model
\cite[no.~2.2.5]{Deligne79}. We prove finiteness on each component
directly, allowing arbitrary target level.

\step{Properness on fixed auxiliary levels}
Let $p:S'\to S$ be the resulting map on a source component above
the given subvariety. A component of dimension zero is already
compact. Otherwise put $G_H=(H^\der)^\scv$. With the finite
coordinate of $S'$ fixed, choose one rational conjugation in $\PP$
putting its translated presentation in $(\XX^+,a)$. The resulting
map $G_H\to\PP^\der$ lifts to a rational homomorphism
$\iota_H:G_H\to G$ by simple connectedness. Its differential is
injective, since the cover of $H^\der$ has finite kernel and the
subdatum map is an inclusion. Fix a source base point with image
$\iota(b)h_0$ for some $b\in G(\R)$. The real representative of
the target at $u\in G_H(\R)$ is then $\iota_H(u)b$.

Keep the target auxiliary level $K(N)$ fixed. Choose a faithful
representation and lattice for $G_H$ as in Section~\ref{packetintro}
and a principal level $K_H(M)$ small enough for the source
uniformization and for $\iota_H(K_H(M))\subseteq K(N)$. The latter
condition is possible by continuity at the finite places. Write
$\Gamma_H(M)=G_H(\Q)\cap K_H(M)$. Proposition~\ref{uniformization}(iii)
gives proper surjections $q_H$ and $q_G$ from the respective real
quotients to $S'(\C)$ and $S(\C)$, with
\[
 \begin{aligned}
 F:\Gamma_H(M)\backslash G_H(\R)&\longrightarrow
                         \Gamma(N)\backslash G(\R),\\
 [u]&\longmapsto[\iota_H(u)b],\qquad q_G\circ F=p\circ q_H .
 \end{aligned}
\]
The level inclusion makes $F$ well defined.

Let $\mathfrak g_{H,\Z}$ be the source Lie lattice. Take an integer
$D\ge1$ with $D\,d\iota_H(\mathfrak g_{H,\Z})\subseteq\lieg_\Z$.
Write $\lambda_{1,H}$ and $\lambda_{1,G}$ for the first minima in
the two fixed Cartan metrics as in Proposition~\ref{realrep}(ii).
For each $u$ choose $0\ne v\in\mathfrak g_{H,\Z}$ attaining
$\lambda_{1,H}([u])$ after applying $\Ad(u^{-1})$. The vector
$D\,d\iota_H(v)$ is a nonzero target lattice vector. Consequently
\[
 \begin{aligned}
 \lambda_{1,G}(F([u]))
 &\le D\big\|\Ad(b^{-1})\,d\iota_H\big(\Ad(u^{-1})v\big)\big\|\\
 &\le D\big\|\Ad(b^{-1})\circ d\iota_H\big\|_{\rm op}\,
                                         \lambda_{1,H}([u]).
 \end{aligned}
\]
The first inequality uses equivariance of the differential. The
multiplier in the second is independent of $u$.

Both minima are positive continuous functions on their auxiliary
quotients. Indeed the congruence subgroups preserve the respective
lattices, and locally only finitely many lattice vectors can attain
the minimum, since the inverse operators are locally bounded.
For a nonempty compact set $C\subset S(\C)$, the target minimum
has a positive lower bound on the compact set $q_G^{-1}(C)$.
The displayed inequality gives a positive lower bound for
$\lambda_{1,H}$ on $q_H^{-1}(p^{-1}(C))$. By the reduction bound
\eqref{cuspheight} for $G_H$, every such coset has a representative
in one fixed compact subset of $G_H(\R)$. This bound holds for
every real coset. Thus $p^{-1}(C)$ is closed and is contained in
the image of that compact set, proving properness.

\step{Finiteness and special points}
In domain charts the map is an embedding followed by a quotient
by a finite group. Its fibers are locally discrete and, by
properness, compact. They are therefore finite. To pass to
algebraic finiteness, embed $S'$ as a locally closed subvariety
of a projective space. Its graph in $\mathbb P^r\times S$ is
analytically closed by properness. Indeed a convergent sequence
in the graph has target coordinates in a compact set, so the
source points have a convergent subsequence in $S'(\C)$.
The graph is locally closed algebraically and hence analytically
dense in its Zariski closure. It is therefore Zariski closed.

For any target point choose a hyperplane missing the finite fiber.
The image of the intersection of the graph with this hyperplane
is closed by projectivity. Over an affine neighborhood of the point
disjoint from that image the graph lies in the complementary affine
chart. In homogeneous coordinates with hyperplane $X_0=0$, the
homogeneous ideal $I$ of the graph over this neighborhood satisfies
$X_i^{m_i}\in I+(X_0)$ for some $m_i\ge1$ for each $i>0$, since
there are no points at infinity. Setting $X_0=1$ expresses each
such power in terms of monomials of smaller total degree. Induction
on degree shows that monomials with each exponent below $m_i$
generate the coordinate ring as a module over the base. This proves
finiteness locally and hence globally.

The finitely many source components above the original component
have closed irreducible images whose union is $Z$. One of them,
denoted $S_Z$, therefore maps onto $Z$. Enlarge the number field
so that this component and the restricted map $p_Z$ are defined
over it. Finiteness descends under extension of the ground field.
Composition of subdata and translations preserves specialness,
and finiteness preserves dimension, so proper special subvarieties
have proper images in $Z$. For a lift of a special point, the
source homomorphism lands in the inverse image of a Mumford--Tate
torus under the conjugated inclusion. The identity component of
that inverse image is a torus and contains the connected image
of the Deligne torus. Thus the lift is special.

\step{The measure on the image}
Restrict the invariant target metric on the domain to the subdomain.
Its volume form is a fixed positive multiple of the invariant source
form by transitivity. Over a dense smooth open $Z^0$ of $Z$ the map
$p_Z$ is \'etale of some degree $d$. We check that all sheets induce
the same form on $Z^0$, even if $Z$ lies entirely in the singular
locus of $S$. In an ambient chart $U/D_0$ with $D_0$ a finite group
of isometries, two local sheets lift by the domain embeddings to
holomorphic maps $f_1,f_2:W\to U$ on a small connected open
$W\subset Z^0$. Their projections agree. The closed analytic sets
$\{y\in W:f_2(y)=\delta f_1(y)\}$ for $\delta\in D_0$ cover $W$.
Since $W$ is a connected complex manifold, one of these sets is
all of $W$. The two lifted metrics therefore agree. The pushforward
of the source volume on $Z^0$ is the common volume form multiplied
by $d$ and a fixed metric factor. Both constants cancel on
normalization. The discarded sets and their inverse images have
lower dimension and zero volume. This proves \eqref{push} and
independence of the presentation. The measure has full support
on $Z(\C)$ and gives zero mass to proper closed algebraic subsets.
For a point, \eqref{push} is the equality of point masses.

To prove density, fix any $h\in X_H$ in the chosen component of
the domain. Put the real torus given by its image in a maximal
real torus $T_0\subset H_\R$, and choose a regular element
$X\in(\Lie T_0)(\R)$ by avoiding the finitely many root hyperplanes.
The map
\[
 H(\R)^\circ\times(\Lie T_0)(\R)\longrightarrow(\Lie H)(\R),
 \qquad (g,X_1)\longmapsto\Ad(g)X_1
\]
is a submersion at $(1,X)$, since
$[(\Lie H)(\R),X]+(\Lie T_0)(\R)=(\Lie H)(\R)$ by the root decomposition.
Rational elements are dense in the real vector space $(\Lie H)(\R)$.
Consequently we can take $g$ arbitrarily close to $1$ and $X_1$
regular arbitrarily close to $X$ with $\Ad(g)X_1$ rational. Its
connected centralizer is a torus over $\Q$ whose real base change
is $gT_0g^{-1}$. It contains $ghg^{-1}$, which is therefore
pre-special. Keeping the finite coordinate fixed gives analytic
density on the source. Taking images gives Zariski density on $Z$.
\end{proof}

Call a sequence of special points of $Y$ \emph{generic in $Y$} if
it eventually avoids each proper closed subvariety defined over
$\Qb$. Such a sequence exists. Enumerate the countably many such
subvarieties and at stage $j$ choose a special point outside the
first $j$, using irreducibility and Lemma~\ref{finitepresentation}.
One may repeat the unique point when $\dim Y=0$.

\begin{prop}[The height on a dense set]\label{genericheight}
Assume $\nS>0$. For every finite $B\ge0$,
\begin{equation}\label{levelcycle}
     \Delta_k(Y)\le B \quad\Longleftrightarrow\quad Y\subseteq E_B .
\end{equation}
If $Y\ne S$, its height is finite and is attained at every special
point of a nonempty Zariski open subset of $Y$. For $Y=S$ the height
is infinite. In every case a generic sequence $x_j$ in $Y$ satisfies
$\Delta_k(x_j)\to\Delta_k(Y)$. Finally a sequence of special
subvarieties is strict exactly when its heights tend to infinity.
\end{prop}
\begin{proof}
Use \eqref{levelset}, density of special points and closedness of
$E_B$ for \eqref{levelcycle}. For a proper special $Y$ the exterior
generator used in Lemma~\ref{strict}(ii) bounds $\Delta_k(x)$ on
all special $x\in Y$. The positive integers $d_0\Delta_k(x)^2$
therefore have a maximum $a$. Put $B=\sqrt{(a-1)/d_0}$.
Then $Y\setminus E_B$ is nonempty, and every special point in it
has height $\sqrt{a/d_0}$. For $Y=S$, every $E_B$ is proper by
Lemma~\ref{bounded}. The generic sequence assertion follows in both
cases since the components of $E_B$ are defined over number fields.

If infinitely many heights are bounded by $B$, each corresponding
$Y_i$ is contained in a component of $E_B$ by irreducibility. There
are only finitely many such components. Conversely infinitely many
terms contained in a fixed proper special $Z$ have heights bounded by
$\Delta_k(Z)$, by monotonicity of the supremum.
\end{proof}

\subsection{Point sequences inside one subvariety}
We need a weaker notion of genericity. A sequence of special points
$x_i\in Y$ is \emph{strict in $Y$} if every special subvariety of $S$
properly contained in $Y$ contains just finitely many of the $x_i$.
This includes a constant sequence on a point.

\begin{prop}[Relative convergence for varying fields]\label{relative}
Fix a special $Y\subseteq S$. If $x_i$ is strict in $Y$ and the fields
$K_i$ satisfy \eqref{allowed}, then for every bounded continuous $f$
on $S(\C)$,
\begin{equation}\label{relativeconv}
        \mu_{x_i,K_i}(f)-\mbar_{Y,K_i}(f)\longrightarrow0 .
\end{equation}
\end{prop}
\begin{proof}
There are only finitely many $k$-conjugates $Z$ of $Y$. Choose
a finite Galois extension $F/k$ over which each $Z$, its presentation
in Lemma~\ref{finitepresentation} and its source component are
defined. Include the reflex fields of all these sources in $F$.
Put $A_i=\im(\Ga{K_i}\to\Gal(F/k))$. The kernel is
$\Ga{K_i F}$. For each $\sigma\in A_i$ choose a representative
$\widetilde\sigma_i\in\Ga{K_i}$. We have two identities,
\begin{equation}\label{twosums}
 \mu_{x_i,K_i}=\frac1{|A_i|}\sum_{\sigma\in A_i}
       \mu_{\widetilde\sigma_i x_i,K_i F},\qquad
 \mbar_{Y,K_i}=\frac1{|A_i|}\sum_{\sigma\in A_i}m_{\sigma Y}.
\end{equation}
For the first, partition normalized Haar measure on $\Ga{K_i}$
into cosets of its open normal subgroup and push forward by evaluation
at $x_i$. For the second, each subvariety in the finite orbit occurs
equally often. The notation $\sigma Y$ is independent of the lift.

Every subsequence has a further subsequence on which $A_i$ is
a single subgroup $A$ of the finite group $\Gal(F/k)$. Fix
$\sigma\in A$ on this subsequence and put $Z=\sigma Y$. For any
special $W\subsetneq Z$ the subvarieties $\widetilde\sigma_i^{-1}W$
belong to the finite set of $k$-conjugates of $W$ and are special by
Orr \cite[Corollary~5.3]{OrrGalois}. Each is properly contained in $Y$.
Consequently $\widetilde\sigma_i x_i$ is strict in $Z$, even though
the representatives may vary with $i$.

Choose any lifts $y_i\in S_Z$ of these points. They are special and
strict on $S_Z$, since the image of each proper special subvariety
of $S_Z$ is special and proper in $Z$. The field condition persists
over $F$. Indeed $\gamma\in\Ga{F\Uc}$ gives
$\gamma^{b_0}\in\Ga{K_i}\cap\Ga{F}=\Ga{K_i F}$. Apply
Corollary~\ref{pointconsequence} to this one source with base $F$.
Equivariance over $F$ gives a surjection of finite transitive
$\Ga{K_iF}$-sets from the orbit of $y_i$ to that of its image.
All fibers therefore have equal cardinality, even if the finite
morphism ramifies at the point. Weak convergence commutes with this
continuous pushforward by testing against $f\circ p_Z$. Thus
\eqref{push} gives
\[
 \mu_{\widetilde\sigma_i x_i,K_iF}
   =(p_Z)_*\mu_{y_i,K_iF}\ \Longrightarrow\ (p_Z)_*m_{S_Z}=m_Z .
\]
Summing over the fixed finite set $A$ proves \eqref{relativeconv}
on the extracted subsequence. The subsequence criterion proves the
claim for the original sequence. In this proof the continuous maps
on complex points are the finite presentations. Galois actions were
used only on the algebraic data and finite orbits.
\end{proof}

\subsection{The uniform ambient estimate}\label{proofcycles}
\begin{proof}[Proof of Theorem~\ref{main}]
\pfpart{i} When $\nS=0$, $S$ is one point and (i) is immediate.
For $\nS>0$ the assertion about strictness and heights is
Proposition~\ref{genericheight}. Given strict $Y_i$, choose a
generic sequence inside each $Y_i$. By Proposition~\ref{relative}
at the individual field $K_i$ the point measures of this sequence
converge to $\mbar_{Y_i,K_i}$. By Proposition~\ref{genericheight}
its point heights converge to $\Delta_k(Y_i)$, possibly infinite.
We can therefore choose one special point $x_i\in Y_i$ satisfying
both
\[
 d(\mu_{x_i,K_i},\mbar_{Y_i,K_i})<1/i,\qquad
 \Delta_k(x_i)\ge\min\{i,\Delta_k(Y_i)/2\},
\]
where $d$ is a metric inducing weak convergence. Such a metric
exists since $S(\C)$ is locally compact, metrizable and second
countable. The lower bound tends to infinity, so
Lemma~\ref{strict} makes $(x_i)$ strict.
Corollary~\ref{pointconsequence} and the triangle inequality give
$\mbar_{Y_i,K_i}\Longrightarrow m_S$.

Conversely, if a proper special $Z$ contains infinitely many
$Y_i$, their measures are supported along that subsequence on the
fixed finite union of the $k$-conjugates of $Z$. This closed set has
$m_S$-measure zero, in contradiction to weak convergence.

\pfpart{ii} Suppose $\nS>0$ and fix $(Y,K)$. There is nothing
to prove when $Y=S$. Otherwise choose $x_j$ generic in $Y$.
Proposition~\ref{genericheight} gives $\Delta_k(x_j)=\Delta_k(Y)$
for all sufficiently large $j$. By Proposition~\ref{relative} for
the constant field $K$, and Proposition~\ref{orbitbound} on $S$,
\[
 \begin{aligned}
  |\mbar_{Y,K}(f)-m_S(f)|
   &=\lim_{j\to\infty}|\mu_{x_j,K}(f)-m_S(f)|\\
   &\le C_{S,k,b_0,f}\,\eff(\Lambda_Y)
 \end{aligned}
\]
whenever the height exceeds the ambient threshold. The fixed
integral data are suppressed in $C_{S,k,b_0,f}$. All estimates
with a constant here were made on $S$, so neither a source-dependent
threshold nor a degree of a finite map occurs in (ii).

\end{proof}

\subsection{Fields permuting connected components}\label{disconnected}
Let $\mathcal X_0$ now denote the entire finite-level Shimura
variety, with reflex field contained in a fixed number field $k_0$.
In the next corollary $\cO_K$ and \eqref{avgdef} are taken in
$\mathcal X_0$. Write $S_i$ for the component containing $Y_i$.
A sequence is \emph{strict on components} if each proper special
subvariety of any one component contains only finitely many $Y_i$.

\begin{cor}[The exact component criterion]\label{components}
Suppose $k_0\subseteq K_i$ and \eqref{allowed} holds with $k_0$
in place of $k$ and with one $b_0$. Write
$\mathcal C_i=\Ga{K_i}S_i$. The sequence is strict on components if and only if, for every bounded
continuous test $f$,
\begin{equation}\label{componentavg}
 \mbar_{Y_i,K_i}(f)-
 \frac{1}{|\mathcal C_i|}\sum_{S'\in\mathcal C_i}m_{S'}(f)
 \longrightarrow0 .
\end{equation}
In particular convergence to the equal average on all components
is equivalent to strictness on components together with eventual
transitivity of $\Ga{K_i}$ on the components.
\end{cor}
\begin{proof}
Take a finite Galois extension $F/k_0$ over which all components are
defined. As in \eqref{twosums}, for $A_i=\im(\Ga{K_i}\to\Gal(F/k_0))$
the first term is the average of
$\mbar_{\widetilde\sigma_i Y_i,K_i F}(f)$ over $\sigma\in A_i$.
The second is the average of $m_{\sigma S_i}(f)$ over that same set.
After extraction we may fix $S_i$ and $A_i$. Strictness on each
conjugate component follows by taking inverse conjugates of a fixed
proper special subvariety, a finite list over $k_0$. Condition
\eqref{allowed} passes to $(F,K_i F)$. Apply Theorem~\ref{main}
to each summand and then use the subsequence criterion.

If strictness fails, pass to terms in one proper special subvariety
of a component and fix $\mathcal C_i$ on a subsequence. The finite
union of its $k_0$-conjugates has mass one for the first measure
and mass zero for the fixed second measure. This contradicts
\eqref{componentavg}. Finally the vector of component masses is
uniform on $\mathcal C_i$ and takes only finitely many values.
Indicators of components are continuous, so convergence to full
uniform component masses forces those vectors eventually to be
uniform on the entire set. The converse follows from
\eqref{componentavg}.
\end{proof}

\section{Weak closure and eventual containment}\label{closure}
Write $\mathscr M$ for the right side of \eqref{alllimits}.
Every support in this set is the complex locus of the finite union
of conjugates defining the measure, by Lemma~\ref{finitepresentation}.
The space $S(\C)$ is locally compact, second countable and metrizable,
so its space of probabilities with the topology of convergence
against bounded continuous functions is metrizable. Fix a compatible
metric $d$ on this space.

\begin{proof}[Proof of Theorem~\ref{limits}]
\step{Limits of point measures}
Every $\mbar_{Y,K}$ is a limit of $\mu_{x_j,K}$ by taking a
generic sequence in $Y$ and applying Proposition~\ref{relative}.
Conversely take any sequence $\mu_{x_i,K_i}$ with $K_i\in\mathscr F$.
Choose a special $Y$ of least dimension among those containing
infinitely many of the $x_i$. This is possible because $S$ qualifies.
Restrict to those indices with $x_i\in Y$. The sequence is strict
in $Y$ by minimality. Among the finitely many subsets of $\cO_k(Y)$
we can make $\cO_{K_i}(Y)$ constant on a further subsequence.
For any index $i_0$ of this subsequence,
\[
          \mu_{x_i,K_i}\Longrightarrow \mbar_{Y,K_{i_0}}
                      \in\mathscr M
\]
by Proposition~\ref{relative}. In particular the limiting support
contains $Y$. This works even if $\mathscr F$ is not closed under
taking composita or limits. To conclude \eqref{alllimits}, approximate any point of the closure
by a sequence in the point set using metrizability. The extracted
subsequence has the original limit by uniqueness, so that limit
belongs to $\mathscr M$.

\step{Compactness}
For any $\lambda_i\in\mathscr M$ write
$\lambda_i=\mbar_{Y_i,K_i}$. Choose $x_i\in Y_i$ special with
$d(\mu_{x_i,K_i},\lambda_i)<1/i$ by the first step.
The subsequence just constructed gives a limit in $\mathscr M$
for a subsequence of $\lambda_i$. Sequential compactness gives
compactness in the chosen metric.

\step{Containment of supports}
Suppose $\lambda_i\Longrightarrow\lambda$ and let $C$ be the
support of $\lambda$. By compactness and the Hausdorff property
$\lambda\in\mathscr M$, so $C$ is a finite union of special
subvarieties over $\Qb$ by Lemma~\ref{finitepresentation}. If containment fails infinitely often, take that
subsequence. On it choose a conjugate $Z_i\in\cO_{K_i}(Y_i)$
not contained in $C$. Replacing $Y_i$ by $Z_i$ leaves $\lambda_i$
unchanged since $\Ga{K_i} Z_i=\Ga{K_i}Y_i$. One cannot assume
that $C$ is stable under all the varying groups $\Ga{K_i}$. Since $Z_i\cap C$ is a proper closed subset, the same
generic approximation can now be made with $x_i\in Z_i\setminus C$.
Then $\mu_{x_i,K_i}\Longrightarrow\lambda$. The first step yields
a special $Y$ containing infinitely many of these points with
$Y\subseteq C$, a contradiction. This choice of a conjugate allows
the fields to vary.

\step{Singularity at a fixed field}
For a fixed $K$, two orbits of special subvarieties are either
equal or disjoint as sets of irreducible varieties. In the latter
case the support of the measure of smaller dimension has zero
mass for the measure of larger dimension. In equal dimensions,
distinct components intersect in lower dimension, giving the same
conclusion. This proves mutual singularity.
\end{proof}

\begin{cor}[No new finite mixtures at one field]\label{mixtures}
Fix $K$ as in \eqref{allowed}. A convex combination with positive
coefficients of two distinct limits in \eqref{alllimits} for
$\mathscr F=\{K\}$ is never a limit of single $K$-orbit measures.
\end{cor}
\begin{proof}
The combination is different from both summands and is not
singular with respect to either, contradicting Theorem~\ref{limits}
if it belongs to that closure.
\end{proof}

\subsection{The modular curve and the limits of the field condition}\label{examples}
Take $S=Y(1)$ and $k=\Q$. Let $\mathcal O$ be an order of an
imaginary quadratic field $E_1$ and put $C=\operatorname{Pic}(\mathcal O)$.
We explain why the $\Qcm$-orbits of points with this endomorphism
ring are the cosets of $C^2$.

First the lattices with multiplier ring $\mathcal O$, up to homothety,
are precisely the invertible ideal classes. Indeed scale a lattice
to $I=\Z+\Z\tau$ with $\tau$ in the upper half-plane. The existence
of a nonreal multiplier forces $\tau$ to be quadratic. Write
$A\tau^2+B\tau+C_0=0$ with coprime integral coefficients and $A>0$.
Multiplying $1,\tau$ by $u+v\tau$ shows that its multiplier ring
is $\Z+\Z A\tau$. Moreover
$I\overline I=\Z\tau+A^{-1}\Z=A^{-1}\mathcal O$, by the
coprimality of $A,B,C_0$. This proves invertibility. Conversely
an invertible ideal has multiplier ring $\mathcal O$ by multiplying
by its inverse. A homothety between fractional ideals is given by
an element of $E_1^\times$.

For the principal lattice the torus of the special datum is
$\Res_{E_1/\Q}\Gm$ acting by multiplication on $E_1$. Its
cocharacter is $(1,0)$ in the two embeddings, up to their ordering
and the reciprocal convention. Its two conjugates are a lattice
basis, so the reflex norm is an isomorphism. The special point
reciprocity law of Deligne \cite[nos.~2.2.3--2.2.5]{Deligne79}
therefore gives all translations by
\[
 E_1^\times\backslash\A_{E_1,f}^{\times}/\widehat{\mathcal O}^{\times}
       \simeq C
\]
over $E_1$. Indeed the idele $t$ gives the lattice
$E_1\cap t\widehat{\mathcal O}$. Every invertible ideal arises
this way by taking local generators, and changing generators or
scaling gives exactly the displayed equivalence. Commutativity
makes the action a translation on all classes simultaneously.
Complex conjugation acts by inversion by the formula for
$I\overline I$.

For clarity let $N_c$ be the closed subgroup generated by
$[g,\kappa]=g\kappa g^{-1}\kappa^{-1}$ for all $g\in\Ga{\Q}$.
It is normal, since $t[g,\kappa]t^{-1}=[tg,\kappa][t,\kappa]^{-1}$.
Complex conjugation is central on $\Qcm$, so $N_c\subseteq\Ga{\Qcm}$.
Conversely any finite Galois subfield of the field fixed by $N_c$
has central conjugation. If conjugation is trivial, the field is
totally real and becomes CM on adjoining $\sqrt{-1}$. Otherwise
its fixed field under conjugation is totally real by centrality,
and the original field is a totally imaginary quadratic extension
of it. Taking the union proves $N_c=\Ga{\Qcm}$. In the permutation
group on $C$, every element acts by a translation possibly followed
by inversion. Its commutator with inversion is translation by the
square of the translating class. This proves the orbit description.

For comparison, for fundamental discriminant $-D$, Harcos and
Michel \cite[Theorem~2, equation~(1.4)]{HM} give equidistribution
for cosets of subgroups of index $o(D^{1/23042})$ as $D\to\infty$.

An unrestricted field version would fail already on this curve.
Take the special points $z_j$ represented by $\sqrt{-1}\,j$ for
integers $j\ge2$. These are distinct in the standard fundamental
domain, hence strict, and leave every compact set in the cusp.
With $K_j=\Q(z_j)$ (the field of the algebraic modular point),
each orbit consists of one point. Compactly supported tests of
positive invariant integral disprove convergence to $m_S$.
Also, at a fixed field the constant sequence of one proper special
subvariety shows why strictness is needed.

\step{Why the finite coordinate is fixed}
Keep $\PP=\GL_2$, $\KK=\GL_2(\Zhat)$, $h_0=i$ and the standard
lattice in the defining representation of $G=\SL_2$. Fix the
rational modular point $z=[i,1]$. For primes $p\equiv3\bmod4$ put
$r=\diag(p,1)$ and use the presentation coordinate $a=r_f$, allowing
$N$ to vary through multiples of $p$. With this choice
$\Delta_\Q(z)\asymp p$.

Indeed the upper half-plane presentations of $z$ at $a$ have
$h=ru\,i$ with $u\in\SL_2(\Z)$. The rational matrix taking $i$ to
$h$ has finite component in $r_f\KK$, which gives the assertion by
integrality and the positive determinant. Write $(c,d)$ for the
bottom row of $u$ and $J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
The degree-one fixed line is spanned by the integral vector
$p\Ad(ru)J$. It is primitive away from $p$ by invertibility, and
primitive at $p$ because its lower left entry is $-(c^2+d^2)$,
a unit since $-1$ is a nonsquare and $(c,d)$ is primitive.
Transport by $b_\infty^{-1}$ for $b_\infty=p^{-1/2}ru$ gives
$pJ$. The bracket from $\bigwedge^2\mathfrak{sl}_2$ to
$\mathfrak{sl}_2$ is integral, equivariant and an isomorphism over
$\Q$, so degree two also has minimum $\gg p$ on its fixed line.
Degree three is fixed by $G$. This proves the claimed growth.
The orbit measure remains $\delta_z$. Thus one cannot allow both
$a$ and the auxiliary level to vary in the uniform height criterion.

\subsection{A family beyond bounded powers over the CM compositum}\label{largeexample}
Take $k=\Q$. For $r\ge5$ let $M_r$ be the splitting field
over $\Q$ of $X^r-X-1$. Then
\begin{equation}\label{symfamily}
  M_r\subseteq\Uc,\qquad
  \Gal(M_r\Qcm/\Qcm)\simeq A_r .
\end{equation}
\step{The symmetric group}
We give the argument for $f=X^r-X-1$. For a monic integral
polynomial $a$ with constant term $\pm1$ put
$a^*(X)=a(0)X^{\deg a}a(X^{-1})$. If $f=ab$ is a nontrivial monic
integral factorization, $g=a^*b$ has the same absolute value as
$f$ on the unit circle. Integrating the squared absolute values
shows that the sum of the squares of the coefficients of $g$ is
three. Its leading and constant coefficients are $1,-1$, so
$g=X^r+\varepsilon X^j-1$ with $\varepsilon=\pm1$ and $0<j<r$.
Compare the positive powers below $r$ in
$g(X)g(X^{-1})=f(X)f(X^{-1})$. They give
\[
       \varepsilon(X^{r-j}-X^j)=X-X^{r-1}.
\]
Thus $g=f$ or $g=f^*$, forcing $a=a^*$ or $b=b^*$, respectively.
Either gives a common root $z$ of $f$ and $f^*=X^r+X^{r-1}-1$.
Subtraction gives $z^{r-2}=-1$, while $|z|=1$ and $|1+z|=1$
make $z$ a primitive cube root of unity. This is impossible.
Gauss's lemma now gives irreducibility over $\Q$.

For a prime $p$, a common root of $f$ and $f'$ modulo $p$ is
nonzero and satisfies $rX^{r-1}=1$ and $(r-1)X=-r$.
Consequently $p\nmid r(r-1)$, there is at most one such root,
and $f''$ is nonzero there. As $p$ is odd in this case, this is
a double root. Inertia at a prime of $M_r$ above $p$ can permute
only roots with identical reductions. Thus it is trivial or
generated by a transposition.

The subgroup generated by all finite inertia groups is normal
and its fixed field is unramified at every finite prime. We show
that this forces the fixed field to be $\Q$. For a number field
$F$ of degree $d$ with $s$
complex pairs, the ring of integers in its real and complex
coordinates has covolume $2^{-s}\sqrt{|d_F|}$ by the discriminant
determinant. The region $\sum |x_i|+2\sum |z_j|\le R$ has volume
$2^{d-2s}(\pi/2)^s R^d/d!$, by polar coordinates and integration
over a simplex. If its half-sized copy has larger volume than the
covolume, two points there differ by a nonzero lattice vector,
by integration over a fundamental parallelepiped. The vector is in
the original region. Its absolute norm lies between $1$ and
$(R/d)^d$. Letting $R$ decrease to the volume threshold gives
\[
       \sqrt{|d_F|}\ge (\pi/4)^s d^d/d!>1\quad(d>1).
\]
The strict inequality follows from $d!\le((d+1)/2)^d$ and
$s\le d/2$. Since the prime divisors of the discriminant are
precisely the ramified primes, this excludes $d>1$ for the fixed field.
It follows that the Galois group is generated by transpositions.
Its action is transitive by irreducibility, so the graph whose
edges are these transpositions is connected. Along a path,
conjugation supplies the transposition of its endpoints. Thus
the group is $S_r$.

\step{Intersection with the CM compositum}
The polynomial has at most three real roots by Rolle's theorem.
Thus complex conjugation acts nontrivially on $M_r$. If
$M_r\subseteq\Qcm$, that action would be central in $S_r$,
which has trivial center. On the other hand the quadratic subfield
of $M_r$ lies in $\Qcm$. Every imaginary quadratic field is CM
and a real quadratic field becomes CM after adjoining $\sqrt{-1}$.
The subgroup of $S_r$ fixing $M_r\cap\Qcm$ is therefore a nontrivial
normal subgroup contained in $A_r$. By simplicity it is $A_r$.
Restriction identifies this group with $\Gal(M_r\Qcm/\Qcm)$.
Since $A_r$ is nonabelian simple, the extension $M_r\Qcm/\Qcm$
is among those defining $\Uc$, proving \eqref{symfamily}.

Hence \eqref{allowed} holds with $b_0=1$ for the whole family
$(M_r)$, even for the single field generated by all $M_r$ and
$\Qcm$. No common integer $b$ makes $\gamma^b$ fix all $M_r$
for every $\gamma\in\Ga{\Qcm}$. For each odd prime $\ell\ge5$,
$A_\ell$ contains an $\ell$-cycle, so such a $b$ would be divisible
by every one of these primes. Thus the extension of the field
condition is strict. The identity \eqref{abelidentity} and this
example are independent of any analytic estimate.

\appendix
\section{Completely split primes}\label{splitprimes}
\subsection{The zero-free region}
\begin{lem}[A strip for the nontrivial zeros]\label{critical}
Let $F$ be a number field. Every zero $\rho=\beta+i\gamma$ of
$\zeta_F$ with $0<\beta<1$ satisfies $1/8\le\beta\le7/8$.
\end{lem}
\begin{proof}
Let $\mathbf{1}$ be the trivial character of
$F^\times\backslash\A_F^\times$. With all finite factors retained,
\[
 L_F(s,\mathbf{1})=\prod_{\mathfrak p}
 (1-(N\mathfrak p)^{-s})^{-1}=\zeta_F(s)\qquad(\Re s>1),
\]
so the meromorphic continuations agree. This character is continuous
and unitary. In Hu \cite[Theorem~1.2, p.~2, proved on p.~54]{Hu}
it is the norm character $N_F^{it}$ with $t=0$. The pole clause
therefore gives a simple pole at $s=1$ and no zeros in $\Re s>7/8$.

Alternatively, $\mathbf{1}$ has order one, so Liu
\cite[Theorem~17.1, p.~126]{Liu} applies over the same arbitrary
number field $F$. Its Dedekind zeta assertion gives nonvanishing
away from the pole at $1$ throughout $\Re s>B_\flat$, where
$B_\flat=0.874886647\ldots<7/8$ by \cite[equation~(14.1), p.~108]{Liu}.
The boundary is independent of $F$. We use only the resulting bound
$\beta\le 7/8$ from either theorem.

The gamma factors of the completion are finite and nonzero for
$0<\Re s<1$. Its functional equation
\cite[equations~(2.1)--(2.3)]{Grenie} thus makes $1-\rho$ a zero
whenever $\rho$ is a zero in this strip. Applying the same upper
bound to $1-\rho$ gives $1-\beta\le 7/8$, as required.
\end{proof}

\subsection{A uniform smoothed formula}
For $1\le u\le 2$ put $w(u)=630(u-1)^4(2-u)^4$ and extend it by zero.
Write $W(s)=\int_0^\infty w(u)u^{s-1}\,du$ in this appendix. The beta
integral gives $W(1)=1$ and $0\le w\le630/256<3$. The first three
derivatives vanish at the endpoints. Four integrations by parts on
$[1,2]$ give $W(2+it)\ll(1+|t|)^{-4}$.

\begin{lem}[Uniform prime ideal sum]\label{analytic}
For any number field of degree $n$, set $y=\log|d_F|$, where $d_F$
is the field discriminant. For $P\ge2$ put
\[
 \Psi_F(P)=\sum_{\mathfrak p}\sum_{j\ge1}
   (\log N\mathfrak p)\,w\big((N\mathfrak p)^j/P\big).
\]
Then
\begin{equation}\label{smoothed}
 |\Psi_F(P)-P|\le1280(3+y)P^{7/8}+2n.
\end{equation}
\end{lem}
\begin{proof}
\step{The zero sum}
Let $(r_1,r_2)$ be the signature. Write
$\Gamma_{\R}(s)=\pi^{-s/2}\Gamma(s/2)$ and
$\Gamma_{\C}(s)=2(2\pi)^{-s}\Gamma(s)$. Use the classical completion
\[
 \xi_F(s)=s(s-1)|d_F|^{s/2}
         \Gamma_{\R}(s)^{r_1}\Gamma_{\C}(s)^{r_2}\zeta_F(s).
\]
It is entire of order one, satisfies $\xi_F(1-s)=\xi_F(s)$ and
is nonzero at $0,1$. Its zeros are the nontrivial zeros of $\zeta_F$. For these facts and the product used below
we use the unconditional identities of Greni\'e and Molteni
\cite[equations~(2.1)--(2.5)]{Grenie}. The constant multiplying
the completion is immaterial for its logarithmic derivative.
To recall the boundary argument,
for $\sigma>1$ the Euler product and $3+4\cos v+\cos(2v)\ge0$
give
\[
   \zeta_F(\sigma)^3|\zeta_F(\sigma+it)|^4
                         |\zeta_F(\sigma+2it)|\ge1 .
\]
For $t\ne0$ a zero at $1+it$ contradicts the simple pole at $1$
by letting $\sigma\downarrow1$. The functional equation then
excludes zeros of the completion on the other boundary.

Write $\rho=\beta+i\gamma$, repeating each zero according to
multiplicity. Hadamard factorization gives
\[
 \frac{\xi'_F}{\xi_F}(s)=b_F+
       \sum_\rho\left(\frac{1}{s-\rho}+\frac{1}{\rho}\right),
       \qquad \sum_\rho|\rho|^{-2}<\infty.
\]
At $s=2,-1$ the real parts of the two fractions are separately
absolutely summable, as their numerators after rationalization are
bounded and the denominators grow quadratically in $|\gamma|$.
Adding the real parts of the two logarithmic derivatives gives zero
by the functional equation. In the sum at $-1$ replace each $\rho$
by $1-\rho$, with its multiplicity. The terms with denominators
$2-\rho$ and $-1-(1-\rho)$ cancel. Thus
$\Re b_F+\sum_\rho\Re(1/\rho)=0$, and
\begin{equation}\label{zerosweight}
 \sum_\rho\frac{2-\beta}{(2-\beta)^2+\gamma^2}
     =\frac{\xi'_F}{\xi_F}(2)\le \frac32+\frac y2 .
\end{equation}
Indeed $\zeta'_F/\zeta_F(2)<0$ by the Euler product and both gamma
logarithmic derivatives are negative at $2$ by
$\psi(1)=-\gamma_{\rm E}$ and $\psi(2)=1-\gamma_{\rm E}$,
where $\psi=\Gamma'/\Gamma$. For $1\le a\le2$ one has
$(1+\gamma^2)^{-1}\le a^2/(a^2+\gamma^2)$. Taking $a=2-\beta$
gives
\[
 \sum_\rho (1+\gamma^2)^{-1}\le
       2\left(\frac32+\frac y2\right).
\]

\step{Mellin inversion without a contour through zeros}
For a function $g$ on the vertical line define
\[
  I(g)=\frac{1}{2\pi i}\int_{(2)}g(s)P^sW(s)\,ds .
\]
We have $I(1)=w(1/P)=0$. For $\Re a<2$,
\begin{equation}\label{resolvent}
  I\big((s-a)^{-1}\big)
   =\int_0^1 t^{-a}w(1/(Pt))\,\frac{dt}{t}
   =P^a W(a).
\end{equation}
Indeed use $(s-a)^{-1}=\int_0^1 t^{s-a}\,dt/t$, interchange absolutely
convergent integrals, and substitute $u=1/(Pt)$. The support of $w$
lies above $1/P$. Euler expansion on this line gives
$I(-\zeta'_F/\zeta_F)=\Psi_F(P)$.

We may integrate the paired Hadamard terms individually. On $\Re s=2$
we have $|s-\rho|\ge1$ and
\[
 \left|\frac{1}{s-\rho}+\frac{1}{\rho}\right|
 \le |s|(1+|s|)|\rho|^{-2}.
\]
For the gamma terms, the beta integral gives, for $\Re z>0$,
\[
 \frac{N!\,N^z}{z(z+1)\cdots(z+N)}
     =\int_0^N (1-u/N)^Nu^{z-1}\,du\longrightarrow\Gamma(z).
\]
The bound $(1-u/N)^N\le e^{-u}$ makes convergence locally uniform.
Taking logarithmic derivatives and using
$\lim_{N\to\infty}(\sum_{j=1}^N j^{-1}-\log N)=\gamma_{\rm E}$
gives the expansion
$\psi(z)=-\gamma_{\rm E}+\sum_{j\ge0}((j+1)^{-1}-(j+z)^{-1})$
at $z=s/2,s$. Each difference is bounded by
$(1+|s|)/(j+1)^2$. These majorants are integrable after multiplication
by $|W(2+it)|$ and summation. Each constant term integrates to zero
within its pair. In particular the real gamma factor contributes
$\tfrac12\psi(s/2)$ up to a constant, hence poles with coefficients
$-1$ at $s=-2j$. The complex factor contributes $\psi(s)$ up to
a constant, hence coefficients $-1$ at $s=-j$. The term
$1/s+1/(s-1)$ from the completion contributes $W(0)+P$. Applying \eqref{resolvent} to the other terms gives
\begin{equation}\label{directformula}
\begin{aligned}
 \Psi_F(P)={}& P-\sum_\rho P^\rho W(\rho)+(1-r_1-r_2)W(0)\\
      &-r_1\sum_{j\ge1}P^{-2j}W(-2j)
       -r_2\sum_{j\ge1}P^{-j}W(-j).
\end{aligned}
\end{equation}
In particular the constant from the discriminant has vanished.
The last three terms have total absolute value at most $2n$ since
$|W(-j)|\le1$ for every $j\ge0$ and $P\ge2$.

\step{Bounding the zero contribution}
Put $x=u-1$ on the support. There
$w'=2520x^3(1-x)^3(1-2x)$, of absolute value at most $2520/64<40$.
The two interior stationary points of $w'$ have $x(1-x)=3/14$.
By symmetry and the zero values at the endpoints and midpoint,
$\int_1^2 |w''(u)|\,du\le160$. For any zero in the strip,
two integrations by parts give
\[
 W(\rho)=\frac{\int_1^2w''(u)u^{\rho+1}\,du}{\rho(\rho+1)} .
\]
For $|\gamma|\ge1$ its modulus is at most $640/\gamma^2$.
For $|\gamma|\le1$ the defining integral gives $|W(\rho)|\le1$.
Together these give $|W(\rho)|\le1280/(1+\gamma^2)$.
Lemma~\ref{critical} now gives $|P^\rho|\le P^{7/8}$, so the
zero sum in \eqref{directformula} has modulus at most
$1280(3+y)P^{7/8}$. Combining this with the bound for the
last three terms of \eqref{directformula} proves \eqref{smoothed}.
\end{proof}

\subsection{From prime ideals to completely split primes}
\begin{lem}[Completely split primes]\label{split}
Let $F/\Q$ be Galois of degree $n$ and let $Y\ge\log|d_F|$.
Put $B=n+Y$. For real $P$ one has
\begin{equation}\tag{SP}\label{SP}
 \#\{p\in(P,2P):p\text{ splits completely in }F\}
           \ge \frac{P}{12n\log P}
\end{equation}
if $P^{1/8}\ge8192B$. For $n\le D$ this holds whenever $P\ge Y^{128}$ and $Y$ is
sufficiently large in terms of $D$.
\end{lem}
\begin{proof}
We use $\pi(x)\le7x/\log x$ for $x\ge2$.
Indeed for $\vartheta(x)=\sum_{p\le x}\log p$ and integers $m\ge1$,
\[
 \vartheta(2m)-\vartheta(m)\le\log\binom{2m}{m}\le2m\log2 .
\]
Sum over powers of two through the first power at least $x$
to obtain $\vartheta(x)\le4x\log2$.
Then $\pi(x)\le\sqrt x+2\vartheta(x)/\log x$ gives the bound
since $\log x\le\sqrt x$.

Apply Lemma~\ref{analytic}. Write $N\mathfrak p=p^f$.
All terms with $fj\ge2$ lie above $p\le\sqrt{2P}$. For each
prime ideal the sum of $\log N\mathfrak p$ over powers of norm
at most $2P$ is at most $\log(2P)$. There are at most $n$ prime
ideals over $p$, so these terms cost at most
\[
     3n\pi(\sqrt{2P})\log(2P)\le42\sqrt2\,n\sqrt P<60n\sqrt P .
\]
Of the terms with $f=j=1$, those above ramified primes cost at most
$3n\sum_{p\mid d_F}\log p\le3nY$. Every remaining term lies over
a completely split prime, since in a Galois extension all residue
degrees above an unramified prime coincide.

By \eqref{smoothed}, the total
error and discarded weight divided by $P$ are bounded by
\[
 \frac{3840 B}{P^{1/8}}+\frac{62B}{\sqrt P}+\frac{3B^2}{P}
 \ \le\ \frac{3840}{8192}+
         \frac{62}{8192^4}+\frac{3}{8192^8}<\frac12
\]
under the stated hypothesis on $P$. Here $3+Y\le3B$ and $B\ge1$.
Each surviving prime contributes at most $3n\log(2P)\le6n\log P$.
The weight vanishes at both endpoints, proving \eqref{SP}.
\end{proof}

\step{Use in the comparison}
If $n$ is bounded and the exceptional integer has logarithm
$O(Y)$, it removes at most $O(Y/\log P)$ primes in this interval.
Thus the threshold for \eqref{SP} suffices even after
exclusions. For the cusp the chosen scale grows as a fixed constant
times $(1+\log X+J)^{128}$, whereas the eighth-power threshold is
$O((1+\log X+J)^8)$. For the auxiliary and target primes
$Y=O(\log X)$, so it suffices that $\log P$ dominate
$8\log(CY)=O(1+\Lambda)$. In the auxiliary intervals this follows
from $\log P\ge e^{\Xi/5}$ and $\Xi/\log\Lambda\to\infty$. In
the target interval it follows from $W\ge\Lambda^3$.


\begin{thebibliography}{99}
\itemsep=3pt plus .5pt
\parskip=0pt
\raggedright

\bibitem{BR}
A.~I.~Badulescu and D.~Renard,
\href{https://imag.umontpellier.fr/~ioan-badulescu/Files/br_jl.pdf\#page=44}{\emph{Unitary dual of $\GL(n)$ at archimedean places and global Jacquet--Langlands correspondence}},
Compos. Math. \textbf{146} (2010), 1115--1164.

\bibitem{BB}
V.~Blomer and F.~Brumley,
\href{https://annals.math.princeton.edu/wp-content/uploads/annals-v174-n1-p18-p.pdf}{\emph{On the Ramanujan conjecture over number fields}},
Ann. of Math. (2) \textbf{174} (2011), 581--605.

\bibitem{Borel}
A.~Borel,
\href{https://www.numdam.org/item/PMIHES_1963__16__5_0/}{\emph{Some finiteness properties of adele groups over number fields}},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{16} (1963), 5--30.

\bibitem{BGGT}
E.~Breuillard, B.~Green, R.~Guralnick and T.~Tao,
\emph{Expansion in finite simple groups of Lie type},
J. Eur. Math. Soc. \textbf{17} (2015), 1367--1434.
\href{https://arxiv.org/pdf/1309.1975v2}{arXiv:1309.1975v2}.

\bibitem{CDK}
E.~Cattani, P.~Deligne and A.~Kaplan,
\emph{On the locus of Hodge classes},
J. Amer. Math. Soc. \textbf{8} (1995), 483--506.
\href{https://arxiv.org/pdf/alg-geom/9402009}{arXiv:alg-geom/9402009}.

\bibitem{Deligne71}
P.~Deligne,
\href{https://www.numdam.org/item/SB_1970-1971__13__123_0/}{\emph{Travaux de Shimura}},
S\'eminaire Bourbaki \textbf{13} (1970/71), Exp.~389, 123--165.

\bibitem{Deligne79}
P.~Deligne,
\href{https://publications.ias.edu/book/export/html/380}{\emph{Vari\'et\'es de Shimura: interpr\'etation modulaire, et techniques de construction de mod\`eles canoniques}},
Proc. Sympos. Pure Math. \textbf{33}, Part~2 (1979), 247--289.

\bibitem{Grenie}
L.~Greni\'e and G.~Molteni,
\emph{Explicit versions of the prime ideal theorem for Dedekind zeta functions under GRH},
Math. Comp. \textbf{85} (2016), 889--906.
\href{https://arxiv.org/pdf/1312.4463v4}{arXiv:1312.4463v4}.

\bibitem{HM}
G.~Harcos and P.~Michel,
\href{https://users.renyi.hu/~gharcos/rankinselberg.pdf}{\emph{The subconvexity problem for Rankin--Selberg $L$-functions and equidistribution of Heegner points. II}},
Invent. Math. \textbf{163} (2006), 581--655.

\bibitem{Hu}
B.~Hu, \emph{A seven-eighths zero-free half-plane for unitary Weil $L$-functions},
preprint (2026),
\href{https://hexagonmath.org/pdf/2610.00216v2\#page=2}{hexagon:2610.00216v2}.

\bibitem{Liu}
B.~Liu, \emph{Zero-free half-planes for Hecke $L$-functions over
number fields and Quasi-Riemann Hypothesis},
preprint (2026),
\href{https://arxiv.org/pdf/2610.26835v2\#page=126}{arXiv:2610.26835v2}.

\bibitem{MV}
P.~Michel and A.~Venkatesh, \emph{The subconvexity problem for $\GL_2$},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{111} (2010), 171--280.
\href{https://arxiv.org/pdf/0903.3591v2}{arXiv:0903.3591v2}.

\bibitem{MW}
C.~M{\oe}glin and J.-L.~Waldspurger,
\href{https://www.numdam.org/item/10.24033/asens.1595.pdf\#page=3}{\emph{Le spectre r\'esiduel de $\GL(n)$}},
Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{22} (1989), 605--674.

\bibitem{OrrReduction}
M.~Orr, \emph{Height bounds and the Siegel property},
Algebra Number Theory \textbf{12} (2018), 455--478.
\href{https://arxiv.org/pdf/1609.01315v6}{arXiv:1609.01315v6}.

\bibitem{OrrGalois}
M.~Orr, \emph{Galois conjugates of special points and special subvarieties in Shimura varieties},
J. Inst. Math. Jussieu \textbf{20} (2021), 1075--1089.
\href{https://arxiv.org/pdf/1812.06819v2}{arXiv:1812.06819v2}.

\bibitem{Rap}
A.~S.~Rapinchuk,
\href{https://library.slmath.org/books/Book61/files/70rapi.pdf\#page=13}{\emph{Strong approximation for algebraic groups}},
Math. Sci. Res. Inst. Publ. \textbf{61} (2013), 269--298.

\bibitem{Scharlau}
R.~Scharlau,
\href{https://doi.org/10.1090/conm/493/09678}{\emph{Martin Kneser's work on quadratic forms and algebraic groups}},
Contemp. Math. \textbf{493} (2009), 339--357.

\bibitem{Ullmo}
E.~Ullmo,
\href{https://doi.org/10.1007/978-1-4020-5404-4_7}{\emph{Manin--Mumford, Andr\'e--Oort, the equidistribution point of view}},
in \emph{Equidistribution in Number Theory, An Introduction}
(A.~Granville and Z.~Rudnick, eds.), NATO Sci. Ser. II
\textbf{237}, Springer, Dordrecht, 2007, 103--138.
Numbering and page references follow the author's version
(\href{https://ullmo.ihes.fr/publications/coursMontrealfinal.pdf\#page=17}{p.~17}
and \href{https://ullmo.ihes.fr/publications/coursMontrealfinal.pdf\#page=26}{p.~26}).

\bibitem{UY}
E.~Ullmo and A.~Yafaev,
\emph{Galois orbits and equidistribution of special subvarieties: towards the Andr\'e--Oort conjecture},
Ann. of Math. (2) \textbf{180} (2014), 823--865.
\href{https://arxiv.org/pdf/1209.0934v2}{arXiv:1209.0934v2}.

\bibitem{Zhang}
S.-W.~Zhang,
\href{https://web.math.princeton.edu/~shouwu/publications/imrn05.pdf}{\emph{Equidistribution of CM-points on quaternion Shimura varieties}},
Int. Math. Res. Not. (2005), no.~59, 3657--3689.

\end{thebibliography}
\end{document}